\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=linkred,
    urlcolor=urlgreen,
    pdftitle={Commuting families of Hadamard matrices 2: dimension bounds},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Commuting families of Hadamard matrices\\2: dimension bounds}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}
\postdisplaypenalty=10000

\maketitle

\begin{abstract}
How many parameters can a commuting family of complex Hadamard matrices have? A symmetric matrix of phases of size $m$ gives $m(m+1)/2$ parameters in order $m^2$. We prove that this is the smooth maximum in order $16$, and in every square order for families passing through a Hermitian Hadamard matrix with positive diagonal. We also obtain this bound when the coordinates split into $m$ groups and each common eigenvector in a fixed orthonormal basis is supported on at most $2$ groups. Equality then forces the eigenvalues to be $m$ free phases and $\binom m2$ opposite pairs. We prove that the known bound for affine families holds for smooth families through order $14$. In every order $N\ge2$ a common eigenbasis without zero entries gives the bound $\lfloor N/2\rfloor$. For arbitrary eigenbases a trace estimate gives a bound strictly below $3N/4$ at nonsquare orders and within an additive constant in general. At nonsquare orders $N\ge13$ we also obtain the bound $N-7$. Finally we fix all but $12$ eigenvalues whose eigenvectors have more than $\sqrt N$ nonzero coordinates. At most $6$ of these eigenvalues can vary independently. At nonsquare orders the same proportion holds through $14$ eigenvalues.
\end{abstract}

\begingroup
\color{linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take a symmetric $m$ by $m$ matrix of complex numbers of modulus $1$. Its entries on and above the diagonal give $m(m+1)/2$ independent parameters. There is a simple way of putting all these parameters into a Hadamard matrix of order $m^2$, in such a way that any $2$ of the resulting matrices commute. Can one do better by allowing the entries to depend on the parameters in an arbitrary smooth way?

We take up the smooth dimension problem raised at the end of our first paper \cite{comm1}. A complex Hadamard matrix of order $N$ has unimodular entries and satisfies $HH^*=NI$. Thus $U=H/\sqrt N$ is a unitary with all entries of the same modulus. We call such a unitary flat. Write $d(N)$ for the largest real dimension of a $C^1$ submanifold of such matrices commuting pairwise under multiplication. We include the scalar direction. Normalization leaves the dimension unchanged. In an affine family each entry is a fixed phase times the exponential of $i$ times a real linear function of the parameters. The upper bound for these families from \cite{comm1} is
$$A(N)=\begin{cases}
\frac{N+\sqrt N}{2}& N\text{ a square},\\
\left\lfloor\frac{N}{2}\right\rfloor&\text{otherwise}.
\end{cases}$$
For $N=m^2$ the construction in \cite{comm1} gives $d(N)\ge A(N)$. Indeed, with $w=e^{2\pi i/m}$ and $Q$ any symmetric table of phases, its normalized form is
$$(U_Q)_{ia,jb}=\frac1m w^{aj-ib}Q_{ij},\qquad \xi_{st}(i,a)=\frac{1}{\sqrt m}\mathbf{1}_{\{i=s\}}w^{at}.$$
Here $\xi_{st}$ is the $t$th Fourier vector in block $s$. We have $U_Q\xi_{st}=Q_{ts}\xi_{ts}$. Thus for $s<t$ the restriction of $U_Q$ to the plane spanned by $\xi_{st},\xi_{ts}$ is
$$Q_{st}\begin{pmatrix}0&1\\1&0\end{pmatrix}.$$
On the remaining lines we have $U_Q\xi_{ss}=Q_{ss}\xi_{ss}$. This proves commutation and gives all the eigenvalues. We obtain $mU_Q$ from the right Di\c t\u a product $F_m\otimes_Q F_m$ \cite{dit} by taking its column $(-b,j)$ as the new column $(j,b)$.

For instance, when $m=4$ we have $10$ parameters in order $16$. A simultaneous diagonalization gives a first upper bound of $16$, since each eigenvalue can move on the circle. The problem is to account for the loss of $6$ parameters. At the matrix corresponding to $Q=\mathbb I$, the trace and the second variation of the diagonal entries already give the answer. Getting the same answer for a family passing through an arbitrary point takes more work.

\begin{samepage}
\begin{theoremA}
For pairwise commuting families, counting the scalar, one has
$$\begin{gathered}
d(8)=4,\qquad d(9)=6,\qquad d(16)=10,\\
d(N)\le A(N)\quad(1\le N\le14\text{ or }N=16),\\
d(N)\le N-6\quad(N\ge11),\qquad d(N)\le N-7\quad(N\ge13\text{ nonsquare}).
\end{gathered}$$
Moreover, the lower bound
$$d(m^2r)\ge m\,d(r)+r\binom m2$$
holds for all positive integers $m,r$.
\end{theoremA}
\end{samepage}
The first open case of the affine upper bound is $N=15$. We obtain $d(15)\le8$, while $A(15)=7$. The construction giving the last inequality propagates any excess at a square order to every square multiple.

Where can we find these restrictions on the eigenvalues? Write $V$ for a common unitary eigenbasis. The diagonalization $U=V\operatorname{diag}(z_a)V^*$ gives
$$U_{ij}=\sum_a V_{ia}\overline{V_{ja}}z_a,\qquad |U_{ij}|=\frac1{\sqrt N}.$$
In particular $z_a$ occurs in row $i$ precisely when $V_{ia}\ne0$. Thus the position of the zeros of $V$ matters, even though $U$ itself has no zeros.

\begin{samepage}
\begin{theoremB}
Fix a unitary eigenbasis $V$ of a commuting family of order $N\ge2$. For the dimension $k$ of a $C^1$ submanifold one has
$$k\le\left\lfloor\frac{N}{2}\right\rfloor\quad\text{if every entry of $V$ is nonzero}.$$
We have $k\le A(N)$ whenever the rows of $V$ can be ordered so that at most $4$ columns have their first nonzero entry in any one row. The same bound holds if $N=m^2$ and the rows split into $m$ nonempty groups, with each column supported on at most $2$ groups. In this last case equality puts the family in an affine torus with $m$ free eigenvalues and one opposite pair for each pair of groups.
\end{theoremB}
\end{samepage}
For instance, in the first case every eigenvalue occurs in every row of $U$. If we further assume that every minor of $V$ is nonzero, Hopkins and Nicoara \cite{hn} give finiteness up to scalars, hence a dimension bound of $1$. In the symmetric example the sums and differences of Fourier vectors give the last case of the theorem.

For comparison, in the general problem we have the following estimate.
\begin{samepage}
\begin{theoremC}
Let $g$ count the columns of a common unitary eigenbasis with exactly $\sqrt N$ nonzero entries. The dimension $k$ of a commuting $C^1$ family satisfies
$$k\le\frac{320}{427}N+\frac{3060593}{1967616}\mathbf{1}_{\{g>0\}}.$$
In particular $d(N)<3N/4+8/5$ for all $N$, and $d(N)<3N/4$ at every nonsquare order.
\end{theoremC}
\end{samepage}

A shorter proof gives $d(N)\le16N/21+6/7$. Here is the idea behind both estimates. Changing an eigenvalue $z_a$ by $\delta$ changes $U$ by $\delta v_av_a^*$, where $v_a$ is column $a$ of $V$. On the other hand, some entries of $U$ have the form $c_{ij}z_a$, with fixed coefficients. Changing just these entries gives another matrix increment. If there are many parameters, the differences between the $2$ prescriptions span a small space. We use a trace estimate to compare them one row at a time.

We can also fix all but $M$ eigenvalues and ask how many of the remaining ones can vary independently. Our convention is to count algebraically independent phases. For instance, $z,-z$ count as one when $z$ is free. More precisely, we take the field generated over $\mathbb Q$ by $V$, its conjugate and the fixed eigenvalues, and let $d$ be the largest size of a sublist satisfying no nonzero polynomial relation over this field. This is the conditional transcendence degree. A uniform bound on $d$ bounds the number of smooth parameters, as we explain in Section 3.

Every common eigenvector has at least $\sqrt N$ nonzero coordinates. At equality its eigenvalue can vary by itself. We call these columns minimal and ask about the others.
\begin{samepage}
\begin{theoremD}
Fix all eigenvalues except those corresponding to $M$ nonminimal columns. In any order the number of parameters lost satisfies
$$M-d\ge\min\left\{\left\lceil\frac{M}{2}\right\rceil,6\right\}.$$
In particular at most half the phases are independent for $M\le12$. For nonsquare $N$ we can replace $6$ by $7$, giving the same conclusion through $M=14$.
\end{theoremD}
\end{samepage}
The first possible failure in a square order concerns $13$ phases. The restrictions on such a failure occupy the last part of the paper. These finer estimates are independent of the proof of the $3/4$ bound.

The paper is organized as follows. Sections 1-2 concern constructions and local obstructions. Sections 3-4 give the first global bounds and settle order $16$. Sections 5-7 study conditional dimensions and the $3/4$ bound. In Sections 8-10 we examine the first possible failures of the half bound. Section 11 relates this question to the algebraic varieties of spectral phases. Section 12 describes the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{The symmetric construction}

Let us begin with the example behind the question. We write $U=H/\sqrt N$, so that $U$ is unitary with all entries of modulus $1/\sqrt N$. We call such a unitary flat. We count the dimension of the family itself, including the circle obtained by multiplying all entries by the same scalar of modulus $1$.

Take $N=m^2$, with $i,j,a,b\in\mathbb Z_m$ and $w=e^{2\pi i/m}$. In the standard basis the matrices in question have entries
$$(U_Q)_{ia,jb}=\frac1m w^{aj-ib}Q_{ij},\qquad Q_{ij}=Q_{ji}\in\mathbb T.$$
Pass to the Fourier basis on each of the $m$ blocks. More precisely, for $\xi_{st}(i,a)=m^{-1/2}\mathbf{1}_{\{i=s\}}w^{at}$, summing over $b$ gives
$$U_Q\xi_{st}=Q_{ts}\xi_{ts},\qquad U_QU_R\xi_{st}=Q_{ts}R_{st}\xi_{st}.$$
This proves unitarity and commutation. Each diagonal mode carries $Q_{ss}$ and each unordered pair carries the $2$ eigenvalues $Q_{st},-Q_{st}$, on the sum and difference of the $2$ modes. Reading the entries with $a=b=0$ recovers $Q$. This gives the lower bound in \cite{comm1}.

Let us write out the case $m=2$. With the indices in the order $00,01,10,11$, the construction reads
$$Q=\begin{pmatrix}x&y\\y&z\end{pmatrix},\qquad
2U_Q=\begin{pmatrix}
x&x&y&y\\
x&x&-y&-y\\
y&-y&z&-z\\
y&-y&-z&z
\end{pmatrix}.$$
There are $4$ eigenvalues $x,z,y,-y$ of $U_Q$. Thus one parameter has been lost, because the $2$ orientations of the edge carry the same phase. In general we lose one parameter for each of the $\binom m2$ edges, leaving
$$m^2-\binom m2=\frac{m(m+1)}2.$$
We will meet this way of counting again when we examine the supports of common eigenvectors. There the pairs will have to be found from the matrices themselves.

What prevents a larger family from passing through the ordinary interchange $Q=\mathbb I$? The answer is particularly simple. At this point the eigenvalues are signs, with one more positive than negative direction for each diagonal mode. The velocities of the positive eigenvalues determine the entire tangent vector.
\begin{samepage}
\begin{proposition}\label{prop:herm}
Suppose a $C^1$ commuting manifold of normalized flat unitaries contains, up to a scalar, a Hermitian matrix $U_0$ whose diagonal is $1/\sqrt N$. Its dimension is at most $(N+\sqrt N)/2$. This includes all simultaneous eigenbases. For every square order the estimate is attained through such a point.
\end{proposition}
\end{samepage}
\begin{proof}
After scalar multiplication, write $U_0=V\operatorname{diag}(\varepsilon_a)V^*$ with $\varepsilon_a\in\{1,-1\}$. The trace is $\sqrt N$, so the positive multiplicity is $(N+\sqrt N)/2$. The diagonal entry $U_{ii}$ is a weighted average of the eigenvalues, with weights $|V_{ia}|^2$. Along a curve put $z_a(t)=\varepsilon_a e^{i(tx_a+o(t))}$. Put $p_{ia}=|V_{ia}|^2$. Since $\cos(tu+o(t))=1-t^2u^2/2+o(t^2)$, comparison of the $2$nd-order terms in the squared modulus of each diagonal entry gives
$$\left(\sum_a\varepsilon_a p_{ia}x_a\right)^2 =\frac{1}{\sqrt N}\sum_a\varepsilon_a p_{ia}x_a^2 .$$
If the coordinates of $x$ indexed by the positive signs vanish, summing over the rows gives a left side which is at least zero and $-\sum_{\varepsilon_a=-1}x_a^2/\sqrt N$ on the right. Hence $x=0$. Projection of the tangent space onto the positive coordinates is injective. The construction above at $Q=\mathbb I$ gives the required point of a family attaining the bound.
\end{proof}

For instance, at order $16$ the multiplicities are $10$ and $6$. Even if the simultaneous eigenvectors move from one choice of family to another, their choice cannot affect this argument. Notice also that the tangent calculation uses only $C^1$ regularity.
\subsection*{A construction at square multiples}

The signed interchange also permits an independent matrix on each oriented pair of labels. The $2$ directions of an off-diagonal pair can carry different matrices. This gives a lower bound that does not require the smaller order to be a square.

\begin{samepage}
\begin{theorem}\label{thm:blocklift}
Write $d(r)$ for the maximum real dimension of a commuting $C^1$ submanifold at order $r$, including the scalar. For all $m,r\ge1$,
$$d(m^2r)\ge m\,d(r)+r\binom m2 .$$
The same inequality holds for smooth families and for affine families with their respective maxima. In particular, the affine upper bound is sharp at every order $2m^2$, and $d(8)=4$.
\end{theorem}
\end{samepage}
\begin{proof}
Let $w=e^{2\pi i/m}$. On indices $(i,a,x)$ with $i,a\in\mathbb Z_m$ and $1\le x\le r$, define a normalized matrix by
$$U_{iax,jby}=\frac1m w^{aj-ib}(C_{ij})_{xy}.$$
All $C_{ij}$ will be flat unitaries of size $r$. In the Fourier basis $\xi_{st}$ above, tensored with the internal space $\mathbb C^r$, summation over $b$ gives
$$U(\xi_{st}\otimes v)=\xi_{ts}\otimes C_{ts}v .$$
This proves unitarity. Every entry has modulus $1/(m\sqrt r)$. The diagonal spaces may carry independent copies of any commuting family of flat unitaries at order $r$. For each pair $i<j$ choose a fixed flat unitary $B$ and an independent diagonal unitary $Z$, and put
$$C_{ij}=ZB,\qquad C_{ji}=B^* Z .$$
For $2$ parameter values $Z,Z'$ the product on the $2$ spaces of this pair has diagonal blocks $ZZ'$ and $B^*ZZ'B$, unchanged when the values are interchanged. Thus the whole family commutes. Every internal matrix can be read back from the indicated physical block by fixing $a=b=0$, so the parameters give an embedded product with the stated dimension. The construction preserves affine dependence of the entry arguments.

Taking $r=2$, we can use just the scalar circle. Hence the construction has $m^2$ affine parameters in order $2m^2$, attaining the affine bound of \cite{comm1}. This gives the lower bound $d(8)\ge4$. We prove the matching upper bound in the small orders argument below. The program \texttt{lift.py} verifies the $2$ matrix identities by exact cyclotomic division in $8$ examples.
\end{proof}

For square $r$, the expression $A(m^2r)$ equals $mA(r)+r\binom m2$. Consequently a smooth excess of $\delta>0$ above the affine bound at a single square order would imply an excess of at least $m\delta$ at every square multiple $m^2r$. Thus if the proposed bound in \cite{comm1} fails at one square order, it fails at infinitely many.

\section{Tangent spaces and actual deformations}\label{sec:tests25}

A common eigenbasis $V$ identifies our problem with the intersection of $2$ tori in a space of matrices. On one side we have the matrices $V\operatorname{diag}(z_a)V^*$ with $|z_a|=1$, and on the other the matrices with entries of modulus $1/\sqrt N$. The intersection of their tangent spaces gives an upper bound which can be quite far from the dimension of a manifold in the intersection.

Deformation theory at a single complex Hadamard matrix motivates our local tests \cite{higher,defect}. For the first order Fourier equations see \cite{first}, and for separate analytic deformations with independent derivatives see Nicoara and White \cite{nw}. Pairwise commutation adds the requirement of one simultaneous eigenbasis for the whole family. A bound in one such basis at a point with repeated eigenvalues need not control families through that point in other bases. Our global bounds apply to every basis. The general reductions will also be useful in the next paper, devoted to the higher orders.
\subsection*{A search for counterexamples at a real point}

The defect of Tadej and \.Zyczkowski \cite{defect} counts the first order deformations of a Hadamard matrix. Barros e S\'a and Bengtsson \cite{higher} studied compatibility at higher orders near Fourier matrices. Here we fix the common eigenbasis. If the eigenbasis and the initial matrix are real, the derivative of every entry is purely imaginary. Thus the derivative of every squared modulus vanishes, whatever the $N$ phase velocities. To get a restriction we must keep the quadratic terms. We shall combine the $N^2$ equations into a single quadratic form by weighting row $i$ by $H_i$ and column $j$ by $H_j$.

\begin{samepage}
\begin{proposition}\label{prop:jets}
Let $V$ be real orthogonal and $U_0=V\operatorname{diag}(\varepsilon)V^t$ flat, where $\varepsilon_a=\pm1$. Fix $H\in\mathbb R^N$. Define a real symmetric matrix $B$ by
$$B_{ab}=\varepsilon_a\varepsilon_b\left(\sum_i H_iV_{ia}V_{ib}\right)^2 \quad(a\ne b),\qquad B_{aa}=-\sum_{b\ne a} B_{ab}.$$
A commuting $C^1$ manifold through $U_0$ diagonal in $V$ has dimension at most $N-\lceil\operatorname{rank}(B)/2\rceil$.
\end{proposition}
\end{samepage}
\begin{proof}
Along a curve write $z_a(t)=\varepsilon_a e^{i(tx_a+o(t))}$. For each cell put $c_a=\varepsilon_a V_{ia}V_{ja}$. Expanding the cosines in the squared modulus through order $2$ gives
$$\left(\sum_a c_ax_a\right)^2-\left(\sum_a c_a\right)\sum_a c_ax_a^2=0.$$
Multiply by $H_iH_j$ and sum over $i,j$ to obtain $x^tBx=0$. Let $L$ be the tangent space in phase coordinates. Applying the same identity to $x+y$ gives $x^tBy=0$ for all $x,y\in L$. Thus $BL\subset L^\perp$ for the ordinary Euclidean scalar product. It follows that
$$\dim L-\dim\ker B\le\dim BL\le N-\dim L.$$
Rearranging and taking integer parts proves the bound.
\end{proof}

For a finite test at $N=16$, index the coordinates by $(i,a)\in(\mathbb F_2^2)^2$. Let $\xi_{ij}$ be the unit vector on block $i$ with entries $(-1)^{\langle a,j\rangle}/2$. The swap $\xi_{ij}\to\xi_{ji}$ is a real flat unitary, since each physical block has entries $\pm1/4$. Use the $4$ diagonal modes, the $6$ normalized sums and the $6$ normalized differences of swapped pairs, with signs $+,+,-$ respectively. In each list in lexicographic order choose disjoint pairs, leaving all others unchanged. Replace a pair $u,v$ in that order by
$$\frac{au+bv}{\sqrt{a^2+b^2}},\qquad \frac{-bu+av}{\sqrt{a^2+b^2}},\qquad (a,b)\in\{(1,1),(3,4)\}.$$
These operations preserve $U_0$. The number of choices on $n$ modes satisfies $m_n=m_{n-1}+2(n-1)m_{n-2}$, $m_0=m_1=1$. We used
$$H=(7,89,34,2,131,61,47,3,19,233,17,73,37,5,29,157).$$
The entries of $B$ are rational because the normalizing square roots disappear on squaring. All squared norms of the integer representatives are invertible modulo the prime $1009$. Thus every nonvanishing minor modulo $1009$ certifies a lower bound on the real rank. The $2$ implementations \texttt{jet\_scan.cu} and \texttt{jet\_verify.cpp} give the same counts.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Rank modulo $1009$ & 12 & 13 & 14 & 15\\
\midrule
Choices & $51$ & $300$ & $8853$ & $2729821$\\
\bottomrule
\end{tabular}
\end{center}
All $25\cdot331^2=2739025$ choices are excluded as sources of an $11$-dimensional family through this point. The unrotated basis diagonalizes the $10$-dimensional signed family obtained with the Walsh matrix. The search only concerns these bases at the specified point. The general proof at order $16$ is independent of the search.

\subsection*{Fourier bases on permutation cycles}

There is a different way for the linearized problem to suggest a false counterexample. Take an odd prime $p$, put $N=p^2$, and use the block Fourier basis $\xi_{ik}(j,a)=p^{-1/2}\mathbf{1}_{\{j=i\}}w^{ak}$, with $w=e^{2\pi i/p}$ and $(i,k)\in\mathbb F_p^2$. For each $b\in\mathbb F_p$ choose an affine bijection $\sigma_b$ of $\mathbb F_p$. Define a unitary $U$ by the permutation
$$P(i,k)=(k,\sigma_k(i))$$
in this basis. Each block $(b,i)$ in the original matrix has a single nonzero Fourier coefficient, mapping mode $b$ to mode $\sigma_b(i)$. Thus $U$ is flat. Fix the eigenbasis obtained by Fourier transformation on each permutation cycle separately, even at repeated eigenvalues. Let $c(P)$ be the cycle count and $D(P)$ the real nullity of the linearized flatness equations in this fixed spectral torus.

\begin{samepage}
\begin{proposition}\label{prop:cycle}
One has $D(P)\ge c(P)$. For the ordinary swap, with every $\sigma_b$ the identity,
$$D(P)=\frac{p(p+1)}2+\frac{p-1}2.$$
The maximum dimension of a commuting manifold through this swap is $p(p+1)/2$.
\end{proposition}
\end{samepage}
\begin{proof}
A tangent vector to the torus has the form $\mathrm i PX$, where $X$ is Hermitian, circulant within each cycle and zero between cycles. Write $X_{v,u}=x_{C,d}$ if $u$ belongs to cycle $C$ and $v=P^d u$, with displacement taken modulo its length. Constants on the diagonal of each cycle independently give actual phases preserving flatness, proving the first assertion.

In physical block $b,i$, divide the perturbation without the factor $\mathrm i$ entrywise by the original unitary. The quotient must be real. For $u=(i,k)$ and $v=(a,b)$ the frequency relative to the original mode is $(\sigma_b(a)-\sigma_b(i),b-k)$. Negating both components corresponds to $v'=(2i-a,b)$ and $u'=(i,2b-k)$ by affinity. Comparing opposite Fourier coefficients and using Hermiticity gives exactly
$$X_{v,u}=\overline{X_{v',u'}}=X_{u',v'}.$$
Thus the test uses only identifications of the $p^2$ displacement variables and prescribed zeros. The resulting equivalence classes not forced to zero count real dimensions. In fact Hermitian conjugation permutes these classes by reversing the displacements, so each fixed class gives one real variable and each exchanged pair gives $2$.

For the swap, all cycles have length $1$ or $2$. The nonzero displacements correspond to unordered pairs $\{i,k\}$ with $i\ne k$. The displayed identification takes such a pair to $\{2i-k,i\}$. Repeated shifts run through every starting point at the fixed nonzero step since $p$ is prime. No other equalities occur, since the displayed transformation permutes the ordered pairs of sites and preserves the set of entries within cycles. This gives one extra real variable per nonzero step up to sign. The manifold assertion follows from Proposition~\ref{prop:herm} and the symmetric construction of \cite{comm1}.
\end{proof}

For $p=5$ we tested all $20^5=3200000$ choices. The nullity exceeds the cycle count in $128013$ cases. Only the ordinary swap has nullity at least $16$, with $(c,D)=(15,17)$. The next largest nullity is $13$. Thus the $2$ excess directions at the swap cannot increase the maximum manifold dimension. The computation tests just the indicated choices of eigenbasis and base point. The programs \texttt{cycles25.cu} and \texttt{cycles\_verify.cpp} respectively count the classes and check the same nullities by binary elimination. The unrestricted argument for order $25$ in the next paper is independent of this search.

\subsection*{The quadratic obstruction for cyclic blocks}

The preceding calculation also allows composite side length $n$ and arbitrary permutations $\sigma_j$ of $\mathbb Z_n$. In the reflected pair replace $2i-a$ by
$$\sigma_b^{-1}(2\sigma_b(i)-\sigma_b(a)).$$
This is the mode giving the negative relative output frequency. For the ordinary swap the same argument gives
$$D(P)-c(P)= \sum_{\substack{l\mid n\\l>2}}\frac{n\varphi(l)}{2l} +\mathbf{1}_{2\mid n}\frac n2 .$$
Indeed there are $\varphi(l)$ steps of order $l$, and each has $n/l$ cosets. A nonzero step and its negative coincide exactly at order $2$. Here $\varphi$ is Euler's totient.

\begin{samepage}
\begin{proposition}[Computer-assisted]\label{prop:36blocks}
Take $n=6$ and independently choose $\sigma_j(i)=\pm i+b_j$ on $\mathbb Z_6$. Any $C^1$ manifold of flat unitaries diagonal in this fixed cycle Fourier basis and containing the permutation point has dimension at most $21$. This bound is sharp over the indicated class. For $n=5$ with exactly one $\sigma_j$ nonaffine, the linearized dimension in the cycle Fourier basis is at most $15$.
\end{proposition}
\end{samepage}
\begin{proof}
We enumerate the permutations for both values of $n$ and use a quadratic test in the $68$ exceptional cases for $n=6$. For $n=5$, a common translation of both mode indices conjugates the permutations and brings the exceptional block to zero. This change is monomial in physical coordinates, as translation in the inner Fourier index multiplies by a character. It preserves flatness and the cycle eigenspaces with their prescribed basis, up to phases. There are $100\cdot20^4$ choices in this normalization. For $n=6$ there are $12^6$ choices. The $2$ computations of the linear equations of Proposition~\ref{prop:cycle} give
$$\begin{array}{c|r|r|r|r}
n&\text{tested}&D>c&\max D&D>\frac{n(n+1)}2\\
\hline 5&16000000&640010&15&0\\
6&2985984&1326596&27&68
\end{array}$$
For each permutation the CUDA program \texttt{cycle\_blocks.cu} identifies the displacement variables required to agree. The independent \texttt{blocks\_check.cpp} compares opposite Fourier coefficients by binary elimination, including the self-opposite frequencies when $n$ is even. Both compute the same histogram for $(c,D)$ and first index of every bin.

\smallskip\noindent\emph{Second variation.}
For the remaining $68$ cases, work on a curve $P e^{iX_t}$ with $X_t=tH+o(t)$ Hermitian and circulant in each cycle. Here we use the ordinary matrix exponential. For a matrix $Z$ in this algebra let $A(Z)$ be the physical matrix of $PZ$ divided entrywise by the physical matrix of $P$. On any block the relative Fourier coefficients of $A(Z)$ are displacement entries of $Z$ or forced zeros. For a frequency $\nu$ denote by $u$ its displacement index, and by $v$ the negative displacement index for $-\nu$, with a common zero symbol when necessary. Write $x_u$ for the corresponding entry of $X_t$. The squared modulus equation gives
$$2\mathrm i(x_u-x_v)=t^2 R_\nu(H)+o(t^2),\qquad R_\nu(H)=(H^2)_u+(H^2)_v-2\,\widehat{A(H)^2}(\nu).$$
Here the hat denotes coefficients in the character expansion of the chosen block and $A(H)^2$ denotes the pointwise square. Indeed the expansion of the relative entry is $1+\mathrm i A(X)-A(X^2)/2+O(\|X\|^3)$, and $A(H)$ is real by the linear equations. Matrix squaring on each cycle and the pointwise square on the block both give cyclic convolutions of their respective coefficients.

Regard each comparison as an edge $u,v$ of a graph including the zero symbol. After imposing the first-order equalities there are $D$ unforced variables. For any tangent $H$ the edge values $R_\nu(H)$ are differences of vertex potentials. To see this sum the equations with signs along each circuit, cancel the linear term exactly and divide by $t^2$. Thus no $2$nd derivative of the curve is required. Assign zero potential at one root of each component and propagate the differences along a spanning forest. On subtracting these differences from the edge values we obtain quadratic forms vanishing on the entire tangent space.

The program \texttt{blocks\_quadratic.py} uses the sum of these residual forms with weights $2^j$ modulo $1009$, using the explicit edge order in the program starting at zero. The same integer weights define a form over $\mathbb C$. The rank $r$ of its polar matrix modulo $1009$ is a lower bound in characteristic zero. The displacement variables with Hermitian symmetry form a real form of the free complex space, since the conjugate-linear involution reverses displacements. Complexifying the real tangent space therefore preserves its dimension. Its complexification is totally isotropic for this form by polarization. Quotienting by the radical gives the bound $D-\lceil r/2\rceil$. The complete counts are
$$\begin{array}{rr|rr|r}
c&D&r&D-\left\lceil\frac{r}{2}\right\rceil&\text{multiplicity}\\
\hline 9&23&13&16&1\\
11&22&5&19&3\\
15&22&10&17&6\\
15&23&4&21&3\\
17&22&6&19&12\\
18&22&6&19&12\\
18&22&8&18&6\\
18&24&8&20&6\\
19&22&6&19&12\\
19&23&8&19&6\\
21&27&12&21&1
\end{array}$$
All upper bounds are at most $21$. The ordinary swap attains $21$ by independent cycle phases, as in \cite{comm1}.
\end{proof}
\smallskip\noindent\emph{Independent check in physical coordinates.}
All cycles in the $68$ exceptional permutations have length dividing $60$. Use $w=e^{2\pi i/60}$. For a cycle $u_0,\ldots,u_{l-1}$ in forward order, take the eigenvectors
$$v_j=\frac{1}{\sqrt l}\sum_{b=0}^{l-1}w^{\frac{60jb}{l}}\xi_{u_b}, \qquad z_j=w^{-\frac{60j}{l}}.$$
Concatenate these lists. For each physical cell $e=(i,k)$ put $A_{ej}=z_j (v_j v_j^*)_{ik}/U_{ik}$ and $B_{ej}=\overline{A_{ej}}$. The relative flatness equation in the spectral angles $\theta$ has left side
$$\left(\sum_j A_{ej}e^{\mathrm i\theta_j}\right) \left(\sum_j B_{ej}e^{-\mathrm i\theta_j}\right)-1 =\mathrm i J_e\theta-\frac12\theta^{\mathsf t}H_e\theta+ O(\|\theta\|^3)$$
with $J=A-B$ and $H_e=\operatorname{diag}(A_e+B_e)-A_e^{\mathsf t}B_e-B_e^{\mathsf t}A_e$. For any $y$ with $y^{\mathsf t}J=0$, every tangent direction annihilates the form $\sum_e y_e H_e$ on $\ker J$. This follows even for $C^1$ curves by cancellation of the entire linear term before taking the limit.

The program \texttt{physical\_check.cpp} reduces the cyclotomic coefficients by sending $w$ to $154$ of order $60$ modulo $601$. Formal conjugation is applied before reduction. In all cases the rank of $J$ equals the known characteristic-zero rank $36-D$ from the displacement count. Starting with the weights $7^e$, with cells numbered from zero in row order, adjust them on pivot rows to annihilate $J$. Compute the rank of the resulting form on a nullspace basis. The pivot minor remains invertible in the localization at the chosen prime, so both the weight correction and the nullspace basis lift, and each modular rank is a lower bound for the lifted rank. These ranks reproduce the preceding $68$ bounds independently. The calculations and reference output are in \texttt{physical\_check.cpp} and \texttt{physical.txt}.

The following bound uses a different property of the common eigenbasis. It involves the span of the actual family, so that linear relations among the eigenvalue functions can improve it.

\begin{samepage}
\begin{proposition}\label{prop:schur}
On a $C^2$ patch of real dimension $k$, let $D$ be the dimension of the complex linear span of the spectral vectors. At a point of the patch, take the real tangent space $L$ in the arguments of all coordinates
$$(z_1,\ldots,z_N,(\sqrt N U_{ij})_{i,j}).$$
Write $L^2$ for the real span of entrywise products of pairs of vectors of $L$. With $h=\dim_{\mathbb R}\{w:wL^2\subset L^2\}$, where multiplication is entrywise, one has
$$3k\le 2D+h.$$
In particular if the only multipliers of $L^2$ are constant, $k\le\lfloor(2N+1)/3\rfloor$.
\end{proposition}
\end{samepage}
\begin{proof}
Write $F$ for the displayed vector of phases. Its complex span has dimension $D$ since the entry coordinates are fixed linear combinations of the spectral coordinates. Divide this span coordinatewise by $F$ at the chosen point, obtaining a complex subspace $W$. Differentiating $F$ shows that $W$ contains the complexification of $L$. For a tangent vector $x\in L$, differentiating twice along a curve gives $-x^2+iy\in W$ with $y$ real. Taking real parts removes the unknown acceleration $y$. Applying this to $x,x^\prime,x+x^\prime$ puts the entrywise product $xx^\prime$ in $W+\overline W$. This sum has dimension at most $2D-k$, since $W$ and $\overline W$ contain the same complexified tangent space of dimension $k$. The coordinatewise product inequality of Mirandola and Z\'emor \cite{mz} over $\mathbb R$ gives $\dim L^2\ge2k-h$. Combining the $2$ inequalities proves the claim.
\end{proof}

The multiplier condition is substantive. For an affine family with independent phases on disjoint supports, the tangent space in these coordinates consists of functions constant on the corresponding blocks. It is already an algebra, and the multiplier dimension can be large.

\section{Smooth families and simultaneous eigenvectors}\label{sec:smooth}
We leave the local problem here. We now seek an estimate valid wherever a family lies. In an affine family we can compare the exponential functions of the parameters. For a $C^1$ manifold we have no such expansion. We instead separate the eigenvalues by their orders of magnitude in auxiliary complex solutions. This gives a dimension bound that depends on which coordinates occur in the common eigenvectors.

Let $V$ be a simultaneous unitary eigenbasis, write $v_a$ for its columns and put $P_a=v_av_a^*$. The normalized matrices in the family have the form
$$U=\sum_{a=1}^N z_aP_a,\qquad |z_a|=1.$$
The key observation is that the complex conjugates can be eliminated from the flatness equations. At a genuine solution the inverse is the adjoint, so that each entry of the inverse is determined by one entry of the original matrix. This leaves the following algebraic equations
$$U_{ij}(U^{-1})_{ji}=\frac1N,\qquad U^{-1}=\sum_{a=1}^N z_a^{-1}P_a.$$
For example, if in an auxiliary solution an entry grows like $n^3$, the opposite entry of the inverse must decay like $n^{-3}$. Thus fast growth in one matrix and fast growth in the other cannot occur on opposite cells. We shall arrange distinct growth rates for independent eigenvalues and count the corresponding cells. For the auxiliary solutions we only require $z_a\in\mathbb C^\times$ and the reciprocal identities.

For a first picture take the preceding order $4$ example, with $x=n^2$, $y=n$ and $z=1$. The inverse is obtained by inverting the $3$ parameters, since the $2$ orientations of each edge carry the same parameter. The upper left square grows like $n^2$, the $2$ rectangles like $n$ and the lower right square stays bounded. Thus the $4$ eigenvalues split into levels of sizes $1,2,1$ and the $16$ entries into levels of sizes $4,8,4$. A row in the upper half has $2$ cells at each of the first $2$ levels, and none at the last. This separation into levels is a form of tropical degeneration. For a related use of initial forms in the cyclic $n$-roots problem see Adrovic and Verschelde \cite{av}. Here the reciprocal identities also count the cells at each level.

In what follows a spectral index $a$ simply numbers a column of $V$, and a cell $(i,j)$ is an entry of $U$. The levels group quantities of comparable magnitude in the auxiliary matrices. If $B$ is a group of column indices, the number $\sum_{a\in B}|V_{ia}|^2$ is the squared norm of the projection of $e_i$ onto the corresponding eigendirections. The remarkable point is that multiplying this number by $N$ counts entries in an ordinary row of the matrix.

\begin{samepage}
\begin{lemma}\label{lem:ordered-levels}
Suppose a $C^1$ submanifold of pairwise commuting complex Hadamard matrices has real dimension $k$. There is an ordered partition $B_1,\ldots,B_s$ of the spectral indices, with $s\geq k$, and a corresponding ordered partition $E_1,\ldots,E_s$ of the matrix cells. Set $p_i(r)=\sum_{a\in B_r}|V_{ia}|^2$. Then
$$|E_r(i,\cdot)|=|E_r(\cdot,i)|=Np_i(r),\qquad |E_r|=N|B_r|.$$
For each $r$ there is a matrix $X_r$ in the span of the $P_a$ for $a\in B_1\cup\ldots\cup B_r$, supported on $E_1\cup\ldots\cup E_r$, whose coefficients on $B_r$ are all nonzero. There is also a matrix with the same properties for the reverse ordering.
\end{lemma}
\end{samepage}

\begin{proof}
Choose $k$ spectral coordinates whose arguments have independent differentials at some point of the manifold. This is possible because $U\to(z_a)_a$ is injective and linear on the simultaneous diagonal algebra. The projection onto these coordinates contains a relatively open subset of $\mathbb T^k$ by the inverse function theorem. Let $K$ be the algebraic closure in $\mathbb C$ of the countable field generated over $\mathbb Q$ by the entries of $V$ and their conjugates. In the open subset we can choose a point algebraically independent over $K$, by taking each coordinate in an open arc and avoiding the countably many numbers algebraic over the field generated so far. Fix a full spectral vector above it.

We may send the selected coordinates to any other algebraically independent point of $\mathbb C^k$ over $K$ by a field embedding of $K(z_1,\ldots,z_N)$ into $\mathbb C$ fixing $K$. Indeed extend the selected coordinates to a transcendence basis using the remaining coordinates, choose additional independent images, and extend across the finite algebraic extension by taking roots in $\mathbb C$. For each integer $n\geq2$, choose independent images with the $j$th selected modulus between $n^{2j}$ and $2n^{2j}$. This gives a sequence satisfying the reciprocal identities. The embeddings need not preserve complex conjugation.

Pass to a subsequence along which all ratios among the finitely many nonzero sequences $z_a,U_{ij}$ converge in the Riemann sphere. Put $2$ sequences at the same level if their ratio has finite nonzero limit, and order the levels by decreasing magnitude. There are at least $k$ spectral levels. To include the entries, fix any level with representative sequence $r_n$. On the span of all sequences $z_a,U_{ij}$ of this or smaller magnitude, the map $f\to\lim_n f_n/r_n$ is linear. Extend it linearly to the whole span, choosing arbitrary values on a complementary basis. Apply it to $U$ entrywise to obtain $X$. In the same way use the representative $1/r_n$ for the sequences $z_a^{-1},(U^{-1})_{ji}$ to obtain $Y$ from $U^{-1}$.

By orthogonality of the $P_a$ and the $2$ reciprocal scale choices,
$$XY=YX=\sum_{a\text{ at this level}}P_a,\qquad X_{ij}Y_{ji}=\frac1N\,\mathbf{1}_{\{U_{ij}\text{ at this level}\}}.$$
Indeed a pair of reciprocal sequences at the selected scale has the prescribed product of limits. At every other scale at least one factor has limit zero in its defining map. Comparing the diagonals of both products proves the row and column formulas. Taking the trace gives the cardinality assertion and shows that spectral and entry levels coincide. The definitions give the stated triangular properties for $X$ and, in the reverse order, for $Y^*$.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:smooth-cuts}
For any initial segment of the levels, write $B,E$ for the unions of its spectral and entry parts and $p_i=\sum_{a\in B}|V_{ia}|^2$. For every $i$,
$$|\{r:B_r\subset B,\ p_i(r)>0\}| \leq \sum_{j:(i,j)\in E}p_j\leq Np_i\max_j p_j.$$
The same inequalities hold for a final segment with its own $B,E,p_i$.
\end{proposition}
\end{samepage}
\begin{proof}
For each counted level $r$, the conjugate transpose of row $i$ of $X_r$ is supported on $\{j:(i,j)\in E\}$ and belongs to the span of the $v_a$ with $a\in B$. These vectors are linearly independent by triangularity, because the component on the current spectral level is nonzero. The dimension of the intersection of $2$ subspaces is at most the trace of the product of their orthogonal projections. Here this trace is the stated sum. The last bound follows from the row counts. The reverse ordering gives the other assertion.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:smooth-dense}
For $N\geq2$, suppose a commuting family of complex Hadamard matrices admits a common unitary eigenbasis with no zero entry. Every $C^1$ submanifold in the family has real dimension at most $\lfloor N/2\rfloor$, including the scalar direction.
\end{theorem}
\end{samepage}
\begin{proof}
All levels occur in every row. For a cut between levels let $a=\min_i p_i$ and $b=\max_i p_i$ on the initial segment. Applying Proposition~\ref{prop:smooth-cuts} at a minimizing row, and then at a maximizing row for the complementary segment, gives
$$k\leq s\leq N\big(ab+(1-a)(1-b)\big) =\frac N2\big(1+(2a-1)(2b-1)\big).$$
This suffices if $a\leq 1/2\leq b$. If no cut has this property, a single level separates a strict initial segment and a strict final segment on each of which all row masses are less than $1/2$. The masses are multiples of $1/N$ by Lemma~\ref{lem:ordered-levels}. With $u=\lfloor(N-1)/2\rfloor$, each of these segments has at most $u^2/N$ levels by Proposition~\ref{prop:smooth-cuts}. Hence $k\leq s\leq 1+2u^2/N$. For $N=2j$ the last bound is $j-1+1/j$ and for $N=2j+1$ it is $j+(j+1)/(2j+1)$. Taking integer parts concludes the proof.
\end{proof}

This applies to smooth families of circulant complex Hadamard matrices. Their common Fourier eigenbasis has no zero entries. In general a joint eigenspace may have dimension greater than $1$. If every joint eigenspace meets the complement of every coordinate hyperplane, one can choose a common eigenbasis with no zero entries by a generic unitary change within each eigenspace.

\subsection*{An ordered row bound for sparse eigenbases}
A common eigenbasis with zeros need not allow the same row to detect every level. We can instead successively expose the eigenvalues seen by each row and count the new independent parameters conditionally.

Fix an ordering of the rows of $V$. For the row in position $i$, let $J_i$ be the set of indices of the columns which have a nonzero entry in that row and vanish on all earlier rows. We use the row position as the row label and put $r_i=|J_i|$. Call a spectral column \emph{minimal} if its support has size $\sqrt N$ and all its nonzero entries have the same modulus. Let $g$ be the number of minimal columns, so $g=0$ when $N$ is not a square.

\begin{samepage}
\begin{lemma}\label{lem:minimal-column}
Each column $v$ of $V$ has support of size at least $\sqrt N$. If equality holds the column is minimal. Distinct minimal columns have disjoint supports and $g\leq\sqrt N$. Moreover, if a column has the unique largest or unique smallest spectral magnitude level among the columns meeting a given row, it is minimal.
\end{lemma}
\end{samepage}

\begin{proof}
For any normalized member of the original family, $Uv=zv$ and $|z|=1$. If $T$ is the support of $v$ and $h=|T|$, then
$$|v_i|\leq \frac{1}{\sqrt N}\sum_{j\in T}|v_j|\leq\sqrt{\frac{h}{N}}.$$
Summing the squares proves the lower bound on $h$. Equality in the last inequality at even one coordinate forces constant modulus on $T$, and equality throughout at that coordinate forces $h^2=N$. For a minimal column both inequalities are equalities on all of $T$. Equality in the triangle inequality then gives $U_{ij}=zv_i\overline{v_j}$ on $T\times T$. If $2$ minimal supports intersect, comparison along a row in the intersection makes the columns proportional on their intersection, contradicting orthogonality.

For a locally unique largest level at row $i$, the leading row of the auxiliary $U$ is a nonzero multiple of $v^*$. Thus exactly $h$ entries in that row have this level. By Lemma~\ref{lem:ordered-levels}, $N|v_i|^2=h$. This gives equality in the preceding estimate. For a locally unique smallest level, use column $i$ of the auxiliary inverse $U^{-1}$.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:fresh-row}
For any ordering of the rows, let $D$ be the set of positions with $r_i\geq5$ for which the columns in $J_i$ do not all have identical coordinatewise moduli. Then every $C^1$ submanifold as in Lemma~\ref{lem:ordered-levels} satisfies
$$2k\leq N+g+\sum_{i\in D}(r_i-4).$$
In particular, whenever $D$ is empty, the affine bounds of \cite{comm1} hold without the affine assumption.
\end{theorem}
\end{samepage}

\begin{proof}
Fix a spectral vector $z$ with transcendence degree at least $k$ over $K$ as in Lemma~\ref{lem:ordered-levels}. Write $K_i$ for the field obtained by adjoining the spectral coordinates from $J_1,\ldots,J_i$ to $K=K_0$, and $k_i$ for the transcendence degree of $K_i$ over $K_{i-1}$. Then $k\leq\sum_i k_i$. At step $i$, select $k_i$ independent coordinates in $J_i$ over $K_{i-1}$. The scale construction of Lemma~\ref{lem:ordered-levels} works with $K_{i-1}$ fixed. In particular earlier spectral coordinates are constant, and the selected coordinates can be placed at distinct prescribed nonzero integer powers of $n$, up to factors between $1$ and $2$.

Suppose $k_i\geq r_i-1$ and $2$ of the selected columns are not minimal. Send the $2$ corresponding coordinates to opposite extremes, one tending to infinity and one to zero, with all other selected coordinates strictly between their levels. At most one unselected coordinate in $J_i$ can interfere, so at least one extreme is locally unique among the columns meeting row $i$. This contradicts Lemma~\ref{lem:minimal-column}. As the row meets at most one minimal column, $k_i\leq r_i-2$ for $r_i\geq4$. For $r_i=3$ we have $k_i\leq2$, with equality requiring a minimal column. For $r_i=2$ full independence would allow a nonminimal column to be placed at a unique extreme, so $k_i\leq1$. For $r_i=1$, $k_i=1$ again requires a minimal column.

It remains to improve this estimate for $r=r_i\geq5$ when $|V_{ja}|^2=q_j/r$ for all $a\in J_i$ and every $j$, where $\sum_j q_j=r$. Use distinct positive powers of $n$ for the selected coordinates and include the constant scale $1$ in the ordered list if necessary. In the construction of $X$ and $Y$ at any selected scale, we may arrange that both linear functionals kill the constant sequence. Indeed, when the constant is smaller in magnitude than the representative this already holds. When it is larger, it is independent of the span of all sequences of the representative scale or smaller magnitude. The spectral support of the resulting row $i$ of $X$, or of $Y^*$, therefore uses only columns in $J_i$.

Cut the ordered levels of the $r$ fresh spectral coordinates at the median. If a gap splits them into equal halves, let $L,H$ be the $2$ segments. Otherwise omit the median level, so that each of the $2$ strict segments contains at most $\lfloor(r-1)/2\rfloor$ fresh spectral columns. Extend the cut to all levels in the same order, keeping the omitted level separate. Write $r_L,r_H$ for the fresh column counts, and $E_L(i),E_H(i)$ for the sets of physical column labels in the corresponding segments of row $i$. Apply the row-intersection argument of Proposition~\ref{prop:smooth-cuts} to the selected levels in the $2$ segments. It gives
$$|\{\text{selected levels in }L\cup H\}| \leq\frac{r_L}{r}\sum_{j\in E_L(i)}q_j+ \frac{r_H}{r}\sum_{j\in E_H(i)}q_j \leq\max(r_L,r_H).$$
With a gap this proves $k_i\leq r/2$. Otherwise at most one selected level has been omitted. For even $r$ the strict segments have at most $r/2-1$ columns each. For odd $r$ an omitted selected level has at least one physical entry in row $i$ by the row counts. At such an entry $j$ we have $q_j>0$, since the selected level is nonconstant and a cell involving only earlier columns would have constant magnitude. Thus the displayed bound is strictly smaller than $(r-1)/2$ if the omitted level was selected. Integrality gives $k_i\leq\lfloor r/2\rfloor$ in every case.

Summing the resulting bounds on $2k_i$ proves the theorem, since the possible extra unit at $r_i=1$ or $3$ is charged to a different minimal column at each step.
\end{proof}

\subsection*{Removing the minimum supports}

The simultaneous eigenvectors of smallest possible support can be removed before counting the remaining parameters. For example a minimal column in order $9$ accounts for a $3\times 3$ square on which the entire matrix is $z_a v_av_a^*$. Subtracting this term makes the square zero and leaves all other entries unchanged. This observation gives an unconditional answer at the next square order after $4$.

\begin{samepage}
\begin{lemma}\label{lem:remove}
Delete the $g$ minimal columns and their spectral terms, and let $I$ be the set of remaining spectral indices. For $N>1$ every physical row meets at least $2$ columns from $I$. For a spectral vector chosen as in Lemma~\ref{lem:ordered-levels}, set
$$d=\operatorname{trdeg}_{K} K(z_a:a\in I).$$
Then $k\le g+d$. If a row meets $r$ columns of $I$, those $r$ coordinates have transcendence degree at most $r-2$ for $r\ge3$, and at most one for $r=2$. More generally, after adjoining any set of coordinates in $I$ to the base field, a row meeting $r$ still unadjoined columns satisfies the same bounds on their conditional transcendence degree, with bound zero if $r=1$.
\end{lemma}
\end{samepage}

\begin{proof}
For each deleted vector $v_a$ with support $T_a$ we have $U_{ij}=z_a(P_a)_{ij}$ throughout $T_a^2$, by Lemma~\ref{lem:minimal-column}. The corresponding identity holds for $U^{-1}$ as well. Hence the residual sums over $I$ vanish on these squares, and on every other cell they satisfy the reciprocal identities. These identities involve only the remaining variables, so they persist under embeddings of their field alone. The ordered-level argument applies literally on the remaining cells. In the diagonal product calculation both factors vanish on the deleted squares. Each remaining spectral index thus contributes its usual mass to the row counts. No row is empty since the deleted mass there is at most $1/\sqrt N<1$.

A unique locally largest or smallest spectral coordinate in the residual matrix would again be minimal. Indeed its leading row or inverse column has its full support, and its cardinality is $N|V_{ia}|^2$ by the row counts. This contradicts the original flat-matrix estimate in Lemma~\ref{lem:minimal-column}. In particular no row can meet just one residual column. Now fix any already adjoined coordinates. When $r\ge3$, if at least $r-1$ of the remaining coordinates in the row were independent, assign $2$ of these to opposite extremes with all other selected values and all constants strictly between them in magnitude. At most one further coordinate can interfere. One extreme is unique, a contradiction. For $r=1,2$, full independence would give a unique largest coordinate by the same argument. Finally adjoining the deleted $g$ eigenvalues increases transcendence degree by at most $g$.
\end{proof}

\subsection*{2 opposed extreme levels}

We can make the loss of dimension in Lemma~\ref{lem:remove} independent of the ambient order even after fixing an arbitrary part of the spectrum. The conditioning here fixes every coordinate outside the tested set. This differs from adjoining just the preceding rows in Theorem~\ref{thm:fresh-row}.

For example, consider the $2$ eigenvalues $y,-y$ of our matrix of order $4$. If we keep both and fix $x,z$, one phase is free. If we keep only $y$ and fix the other $3$ eigenvalues, the value of $-y$ determines $y$. Thus a single eigenvalue can have degree $1$ by itself and degree $0$ after conditioning.

\begin{samepage}
\begin{lemma}\label{lem:paired}
Let $J$ consist of $M$ residual columns. The conditional degree $d$ of their phases satisfies
$$M-d\ \ge\ \min\left\{\left\lceil\frac{M}{2}\right\rceil,4\right\}$$
over the field obtained by adjoining all the other residual coordinates to $K$.
\end{lemma}
\end{samepage}

\begin{proof}
Call $M-d$ the deficit. When we adjoin coordinates in successive batches, the deficits add by the tower rule. If a batch consists of all the remaining columns meeting a given row, Lemma~\ref{lem:remove} gives a deficit of at least one for $1$ or $2$ columns and at least $2$ for $3$ or more. This proves the claim up to $M=4$ by adjoining rows successively.

We give a geometric observation used twice below. Suppose that in an ordered degeneration, with all coordinates outside $J$ held constant, the largest and smallest levels are strictly above and below the constants. Suppose that one consists of $2$ columns and the other of $2$ or $3$, and that both levels meet every row of the union $T$ of the supports in $J$. We show that $M\le5$, and $M\le4$ if both levels have size $2$.

Use the leading matrix $X$ for the $2$-column level and the opposite leading matrix $Y^*$ for the other, reversing the roles of the matrix and its inverse adjoint if necessary. Both are normal linear combinations of their spectral projections with all coefficients nonzero. Their supports are disjoint by reciprocity, and both have nonzero rows and columns at every index in $T$. Each support has size $N$ times the corresponding rank, with row counts given by Lemma~\ref{lem:ordered-levels}. In fact for the largest level the support is exactly the set of entries with nonzero leading coefficient, and similarly at the other end. The same statements hold after deleting the minimal squares, as in Lemma~\ref{lem:remove}.

Partition $T$ into classes according to the complex line spanned by the row $(V_{ia},V_{ib})$, where $a,b$ are the $2$ spectral indices of $X$. There are at least $2$ classes by linear independence. In a row class $A$ the zero columns of $X$ within $T$ form exactly one class $f(A)$. Indeed the $2$ nonzero spectral coefficients define an invertible diagonal form, and the orthogonal line for this form is unique. There must be such a zero because the corresponding row of $Y^*$ is nonzero. Distinct classes have distinct orthogonal lines, so $f$ permutes the classes. Hence $Y^*$ is confined to the disjoint rectangles $A\times f(A)$. Each rectangle has positive rank and their ranks add, so there are at most $3$ classes.

If every rectangle has rank $1$, each is completely filled because none of its rows or columns vanishes. The $2$ supports then fill $T^2$ and $|T|^2=N(2+\operatorname{rank}Y^*)$. On the other hand
$$M\le\|U_{T,T}\|_{\mathrm{HS}}^2=\frac{|T|^2}{N},$$
since the compression of the original flat unitary acts isometrically on the $M$ orthonormal eigenvectors supported in $T$. This proves the assertion in this case.

The only remaining possibility has $2$ classes of sizes $u,v$, with rectangles of ranks $1$ and $2$. If $f$ exchanges the classes then $X$ fills the $2$ diagonal squares, so $u^2+v^2=2N$ and $(u+v)^2\le4N$. Otherwise $X$ fills the $2$ off-diagonal rectangles and $uv=N$. Now $Y^*$ is block diagonal and normal. Its rank-one block fills a square, and that square has size $N$ by summing the row counts on the block. Indeed the projection onto the range of $Y^*$ restricts there to a projection of trace $1$. Thus $u=v=\sqrt N$ and again $(u+v)^2=4N$. The compression estimate finishes the observation.

Suppose $M\ge5$ and the deficit is at most $2$. Every row meeting $J$ meets all its columns. Otherwise adjoining that row first either exhausts both units and leaves a nonempty remainder, or leaves at least $3$ columns and at most one unit. Send $2$ independent coordinates to opposite extremes, with all other basis coordinates strictly between them and all fixed coordinates at constant magnitude. The absence of a locally unique extreme requires at least one further coordinate at or beyond each chosen end. With at most $2$ coordinates outside the basis there must be one at each end, tied with the chosen coordinate. Both extreme pairs meet all rows in $T$. The observation gives $M\le4$, a contradiction.

Suppose next $M\ge7$ and the deficit is at most $3$. Every row meeting $J$ now meets at least $M-2$ of its columns. Indeed adding $1$ or $2$ leaves at least $5$ columns with deficit at most $2$, which we just excluded. Adding $3$ or more leaves deficit at most one. Also any $2$ coordinates in $J$ are algebraically independent over the fixed field, since adjoining a dependent pair first would leave at least $5$ with deficit at most $2$.

No row can miss exactly $2$ columns of $J$ while meeting the rest. If it did, the remaining pair would have conditional deficit at most one. Their supports would have to agree, for a row meeting only one would use up that unit and leave the other unseen. No third column could have the same support. Send this independent pair to opposite extremes, extending it first to a transcendence basis. Of at most $3$ nonbasis coordinates, at least one is needed at or beyond each end. On one side there is just one, necessarily tied to the chosen coordinate. The resulting extreme pair must have identical supports by local uniqueness, contradicting that there is no third column with that support.

Hence every row in $T$ misses at most one column. Send any $2$ independent coordinates to opposite extremes in the same way. One resulting extreme has size $2$ and the other has size $2$ or $3$, even if some nonbasis coordinates lie strictly beyond a chosen end. Both extremes meet all rows in $T$. The geometric observation gives $M\le5$, the final contradiction.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:nine}
Let $A(N)$ be the affine upper bound of \cite{comm1}. For every $N\ge2$ a commuting $C^1$ submanifold satisfies
$$k\le g+(N-g)-\min\left\{\left\lceil\frac{N-g}{2}\right\rceil,4\right\} \le \max\{N-4,A(N)\}.$$
Consequently $k\le A(N)$ for $N\le9$, and the maximum at order $9$ is $6$.
\end{theorem}
\end{samepage}
\begin{proof}
Apply Lemma~\ref{lem:paired} with all $N-g$ residual columns and use $k\le g+d$. The first bound is the maximum of $N-4$ and $\lfloor(N+g)/2\rfloor$. Lemma~\ref{lem:minimal-column} gives the second. For $N=9$ the signed construction of \cite{comm1} has $6$ independent phases. The program \texttt{check.py} runs \texttt{smooth.py} to check the construction through side $8$ and test the preceding integer estimates in finite cases.
\end{proof}

\subsection*{Further tests for sparse spectra}

The ordered levels and the $2$nd derivatives of the phases give complementary obstructions. We state them in a form that can be checked on a particular simultaneous eigenbasis.

\begin{samepage}
\begin{proposition}\label{prop:sparse-tests}
Suppose $N\ge2$. Let $b$ be the largest number of zero entries in a row of $V$, and let $e$ count the columns with at least one zero. Then
$$k\le\left\lfloor\frac{N}{2}\right\rfloor+\min(2b,e).$$
Form a graph on spectral indices by joining $a,b'$ if $2$ distinct rows of $V$ have exactly $\{a,b'\}$ as their common nonzero indices. Then $k$ is also bounded by the number of connected components, including isolated vertices. Finally, at least $2k-N$ columns of $V$ satisfy $N|V_{ia}|^2\in\mathbb Z$ for every $i$.
\end{proposition}
\end{samepage}

\begin{proof}
Use the same cut as in Theorem~\ref{thm:smooth-dense}. The prefix estimate misses at most $b$ levels in the chosen row, and the suffix estimate misses at most $b$ in its own row. The $2$ lists are disjoint, and each missed level uses at least one column having a zero. This proves the first estimate, also when a single crossing level is set aside. For an edge, one entry of $U$ is $c z_a+d z_{b'}$ with $cd\ne0$. Its modulus is fixed, so $z_a/z_{b'}$ has at most $2$ values. On a connected patch one coordinate per component determines all spectral phases. Finally, among $s$ levels on $N$ spectral indices at least $2s-N$ are singletons. For each of these the integrality follows from the row counts in Lemma~\ref{lem:ordered-levels}.
\end{proof}

\subsection*{A bound from groups of physical indices}

There is also a direct test that is sharp at every square order for a class of sparse eigenbases. It uses one constraint for each pair of groups, with a correction when the same spectral column occurs in several constraints.

\begin{samepage}
\begin{proposition}\label{prop:groups}
Partition the physical indices into $q\ge2$ nonempty groups. Write $T_a$ for the set of groups on which $v_a$ is nonzero. For unordered pairs of distinct groups choose weights $\lambda_{ij}\ge0$ such that
$$\sum_{\{i,j\}\subset T_a}\lambda_{ij}\le1\qquad\text{for every }a.$$
Then $k\le N-\sum_{i<j}\lambda_{ij}$. In particular if $|T_a|\le t$ for all $a$, $t\ge2$, then $k\le N-\lceil q(q-1)/(t(t-1))\rceil$. For $N=m^2$, if there is a partition into $m$ groups with each spectral column meeting at most $2$ groups, the smooth bound is $m(m+1)/2$, sharp in this class.
\end{proposition}
\end{samepage}
\begin{proof}
Take a spectral transcendence basis among the $z_a$ as in Lemma~\ref{lem:ordered-levels}, and let $C$ be the complementary indices. For each pair $i,j$ choose a physical site $u$ in group $i$ and $v$ in group $j$. Put $b_a=V_{ua}\overline{V_{va}}$. Some $b_a$ is nonzero since $U_{uv}\ne0$, and at least $2$ are nonzero since $\sum b_a=0$. Thus
$$\left(\sum_a b_a z_a\right)\left(\sum_a\bar b_a z_a^{-1}\right)-\frac1N=0$$
is a nontrivial Laurent relation over $K$, as the off-diagonal monomials are distinct. Some $a\in C$ with $b_a\ne0$ must occur. This $T_a$ contains the pair. Summing the weight constraints over $C$ gives $\sum_{i<j}\lambda_{ij}\le |C|\le N-k$. Uniform weights $1/\binom t2$ give the second assertion. For sharpness the construction with $\varepsilon=-1$ in \cite{comm1} has a simultaneous basis of diagonal modes and sums and differences of swapped modes. Each meets at most $2$ first-index groups.
\end{proof}

What happens at equality? The count of pairs leaves open the possibility of a nonlinear family with the same dimension. The estimates on the first few moving phases rule this out. The groups in the next result can have different sizes.

\begin{samepage}
\begin{theorem}\label{thm:groupsequality}
Let $N=m^2$, and suppose that the sites are partitioned into $m$ groups in such a way that each column of the common eigenbasis meets at most $2$ groups. If the dimension of a commuting manifold is $m(m+1)/2$, then there are $m$ minimal columns. All the other columns come in pairs, one pair for each pair of groups. After numbering the spectral projections accordingly the manifold is contained in the torus
$$U=\sum_{i=1}^m x_iP_i+\sum_{i<j}y_{ij}(P_{ij}^+-P_{ij}^-),\qquad x_i,y_{ij}\in\mathbb T,$$
where all the parameters can vary independently and the coefficient matrices have disjoint supports. In particular this is an affine family, and setting all parameters equal to $1$ gives a Hermitian point with diagonal $1/m$.
\end{theorem}
\end{samepage}
\begin{proof}
The assertion is clear for $m=1$. Otherwise choose a point of transcendence degree at least $N-\binom m2$ as in Lemma~\ref{lem:ordered-levels}. For each pair $i,j$ let $B_{ij}$ consist of the columns meeting both groups. These sets are disjoint, and the proof of Proposition~\ref{prop:groups} gives a nontrivial equation in each set separately. Thus each set loses exactly one degree and the remaining coordinates are free. Indeed the losses already add up to the total loss, in any order of adjoining the sets.

A column outside the sets must be minimal. Otherwise fixing all the other phases would leave it free, contrary to Lemma~\ref{lem:remove}. In a set $B_{ij}$ let $M$ count the nonminimal columns. After fixing the other sets, the ungrouped coordinates and the minimal phases, these $M$ coordinates have degree at least $M-1$. Lemma~\ref{lem:paired} gives $M\le2$. Thus at most $2\binom m2=N-m$ columns are nonminimal. There are at most $m$ minimal columns, so equality holds throughout. Their disjoint supports of size $m$ cover the sites.

Fix a pair $i,j$. The block between these groups uses only the columns in $B_{ij}$. Choose a cell there on which the first of its $2$ nonminimal projections has nonzero entry. If the cell lies in a minimal square, the minimal term alone gives the entry of $U$, by Lemma~\ref{lem:minimal-column}. The $2$ remaining terms must cancel. Otherwise their sum has modulus $1/m$, and both coefficients are nonzero since the sum of all the spectral projections is the identity. In either case the ratio of the $2$ eigenvalues takes only finitely many values.

On each connected component the ratios are thus constant. The remaining $m+\binom m2$ phase coordinates range over an open subset of their torus by the inverse function theorem. At each cell we have a linear combination of these phases of constant modulus. Comparing the mixed Fourier coefficients shows that just one coefficient can be nonzero. This also proves flatness on the entire torus. Every diagonal cell already belongs to a minimal square. Hence for each pair the combination $P_{ij}^++cP_{ij}^-$ has zero diagonal, where $c$ is its eigenvalue ratio. Taking the trace gives $1+c=0$. This determines the same torus for all components and proves the assertion.
\end{proof}

Thus the simultaneous eigenbasis alone can force an extremal manifold into an affine torus even when no special member of the manifold has been prescribed. In the opposite direction, Proposition~\ref{prop:herm} needed only one special member and put no condition on the common eigenbasis.
For $m=4$, the equality theorem requires $4$ minimal directions and $6$ pairs on the remaining $12$ directions. The original partition does not have to consist of the $4$ minimal supports. Its role is simply to ensure that no eigenvector can enter the equations attached to $2$ different pairs of groups.

There is also a useful way of reading this result backwards. A family of dimension $11$ in order $16$ would have to escape every such partition. It would also have to avoid all the Hermitian points considered in Section 1. We now show that these $2$ escape routes cannot produce an extra dimension, even for an arbitrary simultaneous eigenbasis.

\section{The smooth maximum at order 16}\label{sec:sixteen}

We prove directly that $d(N)\le N-6$ for $N\ge16$, with equality at $N=16$. A second proof by conditional dimension will follow in Section 8. The product estimate developed here will also be useful in Section 6.

We work with the residual spectral vector of Lemma~\ref{lem:remove} and the same countable field $K$. For a set $A$ of residual indices put
$$d_A=\operatorname{trdeg}_K K(z_a:a\in A),\qquad c_A=|A|-d_A.$$
Write $M=N-g$, $d=d_I$ and $c=M-d$ for the residual system. In the next few lemmas suppose towards a contradiction that $N\ge16$ and $k\ge N-5$. Then $c\le5$ and $M\ge N-\sqrt N\ge12$. By adjoining $A$ first and using Lemma~\ref{lem:paired} on the complement,
$$c_A+\min\left\{\left\lceil\frac{M-|A|}{2}\right\rceil,4\right\}\le5.$$
In particular $c_A\ge |A|/2$ is impossible for $|A|\ge3$.

The proof proceeds in $3$ steps. For $N=16$ we have to rule out $11$ independent parameters. If a minimal column occurs then on its $4\times 4$ square the other spectral terms must add up to zero. This already gives too many linear equations. Next, the $2$ extreme levels force each physical row to meet at least $N-6$ spectral columns. Finally, the product inequality improves this to $N-4$, so that opposite ends of the ordered basis require $6$ distinct coordinates outside it.

\subsection*{The residual equations}
\begin{samepage}
\begin{lemma}\label{lem:s16delete}
Under these assumptions there are no minimal columns.
\end{lemma}
\end{samepage}
\begin{proof}
Suppose a minimal support $T$ is present. For each residual index $a$ write $u_a=v_a|_T$. These vectors span a subspace of dimension $\sqrt N-1$, since their frame operator is the identity on $T$ minus the minimal projection. The vanishing of the residual matrix on $T^2$ gives
$$\sum_{a\in I} z_a u_a u_a^*=0 .$$
Let $R\subset K^I$ be the row space of these linear equations, of rank $r=\dim_K\operatorname{span}\{u_a u_a^*\}\ge\sqrt N-1\ge3$. The rank lower bound follows by taking $\sqrt N-1$ independent vectors and using congruence to map them to coordinate vectors. Taking the adjoint of the displayed equation replaces each $z_a$ by $z_a^{-1}$ and leaves each $u_au_a^*$ unchanged. We thus have the same system for the phases and their reciprocals. The derivative of the second system brings in the diagonal factors $-z_a^{-2}$.

First suppose $r\ge4$. Work over $L=K(z_a:a\in I)$ and put $D=\operatorname{diag}(z_a^{-2})$. Differentiating both systems over $K$ gives
$$R_L+R_LD\ \subset\ \{w:\textstyle\sum_a w_a\,dz_a=0\},\qquad s:=\dim_L(R_L\cap R_LD)\ge2r-c\ge3,$$
where the subscript denotes extension of scalars. Here the differential space in characteristic zero has dimension equal to the transcendence degree, as is seen by taking a transcendence basis and extending differentiation through the remaining separable algebraic extension.

Why does a large intersection cause trouble? An equation in the intersection has $2$ descriptions. Comparing the coefficients in the $2$ descriptions recovers the squares of all phases occurring in it. We give the dimension count explicitly.

Let $A$ be the union of the supports in this intersection, and $r_A$ the dimension of the subspace of $R$ supported on $A$. Its scalar extension consists of precisely the vectors of $R_L$ supported there, by linear elimination. The restricted systems therefore have combined differential rank $2r_A-s$ and $c_A\ge2r_A-s$. Conversely take a generic vector $w$ in the intersection, using $s$ indeterminate coefficients in a basis over $K(z_a:a\in A)$, possible by the restricted description. Every coordinate on $A$ is nonzero. Both $w$ and $wD^{-1}$ belong to the extension of a fixed $r_A$-dimensional $K$-space. Together they give $z_a^2$ for every $a\in A$ by division, and after adjoining the square roots they recover the indeterminate coefficients by linear elimination. Hence
$$d_A+s\le2r_A.$$
It follows that $c_A\ge d_A$ with $|A|\ge s\ge3$, contradicting the deficit inequality.

We are left with $r=3$, forcing $N=16$. After the same congruence the $3$ independent outer products span the diagonal matrices on their $3$ coordinates. Each nonzero $u_a$ thus lies along one of $3$ lines. This gives $3$ disjoint groups, each satisfying a linear equation $\sum_{a\in B} b_a z_a=0$ with all $b_a$ positive in $K$, and the corresponding equation in the inverses. Every group has size at least $2$. A pair costs one unit of deficit. A group of size at least $3$ costs at least $2$, since the $2$ differential rows are independent unless all squared ratios are one, in which case its transcendence degree is at most one. These lower bounds add for disjoint groups by subadditivity of transcendence degree. $2$ pairs contradict the deficit inequality on their union. Thus there is one pair and $2$ larger groups, using the entire deficit of $5$. No other coordinates can remain by the deficit inequality at the start of this section. Each larger group has size at most $4$ by adjoining the other $2$ first and applying Lemma~\ref{lem:paired}. This would give $M\le10$, impossible.
\end{proof}

\subsection*{The supports of the 2 ends}

\begin{samepage}
\begin{lemma}\label{lem:s16extreme}
For $N\ge16$ with no minimal columns, consider a largest or smallest level, using the inverse adjoint at the smaller end. Suppose its leading matrix $X$ has rank $r=2$ or $3$ and every row it meets also sees a spectral column outside that level. For rank $2$ it meets at most $\lfloor 2N/3\rfloor$ rows and for rank $3$ at most $N-2$.
\end{lemma}
\end{samepage}
\begin{proof}
Let $P$ be the level projection. The support $T$ of the level consists of the $t$ nonzero rows, equivalently columns, of $X$. By Lemma~\ref{lem:ordered-levels} the degrees $b_i=NP_{ii}$ are integers summing to $Nr$, with $b_i<N$. The conjugate transpose of any nonzero row lies in the range of $P$. Its coordinate support $J$ therefore satisfies $\sum_{j\in J}b_j\ge N$ by the projection trace estimate. In particular $b_i\ge2$ on $T$.

If $r=2$ and $t>2N/3$, some degree is $2$, yet the sum of any $2$ degrees is at most $2N-2(t-2)<N$. Suppose $r=3$ and $t\ge N-1$. Some row has degree $2$, since otherwise the minimum degree is $3$ and any $3$ degrees sum to at most $3N-3(t-3)\le12<N$. The $2$ neighbors of a degree-$2$ row have total degree at least $N$. The remaining $t-2$ sites have at most $2N-2(t-2)\le6$ degrees in excess of $2$. Thus at least $t-8\ge N-9$ rows have degree $2$. They are proportional, for otherwise $2$ independent vectors in the range of $P$ would be supported on at most $4$ sites of total degree at most $3N-2(t-4)\le N+10<2N$.

Let $A$ be this set of $a\ge N-9\ge7$ rows. The corresponding rows of the spectral frame on the level are proportional, since all leading coefficients are nonzero. Their projection trace is at most one, giving $2a\le N$. The columns of $X$ indexed by $A$ are likewise proportional. Thus the rows in $A$ have the same $2$ neighbors $B$, and the columns in $A$ have the same $2$ neighbors $C$. Both $B,C$ are disjoint from $A$, since a nonzero entry of $X$ on $A^2$ would fill that square.

The submatrix with rows $T\setminus(A\cup C)$ and columns $T\setminus(A\cup B)$ has rank at most one. Indeed bordering a minor of this submatrix by a row of $A$, a row of $C$, a column of $A$ and a column of $B$ multiplies its determinant, up to sign, by $2$ nonzero entries, by expansion along the added row and column of $A$. All rows and columns of the submatrix are nonzero since their degrees exceed $2$ and they have no neighbors in $A$. Thus this submatrix is full. Counting also the $2$ strips incident to $A$ gives
$$3N\ge 4a+(t-a-2)^2\ge 2N+\left(\frac N2-3\right)^2>3N,$$
a contradiction. Indeed the middle expression decreases in $a$ for $a\le N/2$, $t\ge N-1$, and $(N/2-3)^2>N$ for $N\ge16$.
\end{proof}

\begin{samepage}
\begin{lemma}\label{lem:s16rowtwo}
Every physical row meets at least $N-6$ columns.
\end{lemma}
\end{samepage}
\begin{proof}
By Lemma~\ref{lem:remove} and the deficit inequality at the start of this section, a row meeting at least $3$ columns costs at least $2$ units of deficit, so it misses at most $6$ columns. Suppose a row meets only $2$. Adjoin its $2$ coordinates first, leaving $N-2$ of conditional deficit at most $4$. Every other row sees at least one of these $N-2$ columns, for otherwise the $2$ rows span the coordinate plane of the initial pair, making all entries of $U$ from those rows to the other $N-2$ zero. In fact each of these $N-1$ rows sees at least $N-6$ of the remaining columns. Indeed adjoining $1$ or $2$ costs at least one and would leave at least $N-4$ of deficit at least $4$. Adjoining at least $3$ costs $2$ or more, so at most $4$ could remain unseen by Lemma~\ref{lem:paired}.

Among these $N-2$ columns at least $2$ meet more than $2N/3$ rows, since
$$(N-1)(N-6)>(N-1)+(N-3)\left\lfloor\frac{2N}{3}\right\rfloor .$$
At $N=16$ this reads $150>145$. For $N\ge17$ the difference is at least $(N^2-18N+21)/3>0$. These $2$ coordinates are independent over the fixed field, since otherwise adjoining the pair would leave $N-4$ coordinates of conditional deficit at most $3$. Extend them to a transcendence basis of the $N-2$ coordinates, and send them to opposite extremes with all other basis levels distinct and strictly between, and the fixed coordinates also strictly between. Choose at least $2$ positive and $2$ negative interior powers, possible since there are at least $N-8$ interior basis coordinates.

Each end needs at least $2$ nonbasis coordinates at or beyond its chosen coordinate. With only one, it would have to tie the chosen one by local uniqueness, giving a rank-$2$ level meeting more than $2N/3$ rows, contrary to Lemma~\ref{lem:s16extreme}. Thus each end uses exactly $2$. These $2$ cannot both go strictly beyond the chosen coordinate. They would have to tie in a rank-$2$ extreme, and some row meeting the chosen column but missing that extreme would have a unique local extreme at the chosen coordinate. Nor can just one go strictly beyond. Thus both ends are triples. Each of the $N-1$ rows misses at most $4$ of the $N-2$ columns. A row missing the upper triple therefore misses at most one further column and sees a positive interior power, so its largest level would be locally unique. The corresponding argument with negative powers applies at the lower end. Thus both extreme triples meet all $N-1$ rows, contrary to Lemma~\ref{lem:s16extreme}.
\end{proof}

\subsection*{The product inequality on a single row}

We use a local form of the $2$nd derivative argument. Its relevance here is that one row with too few spectral constraints would have to repeat individual eigenvalues among its entries. On the circle the logarithmic derivative is simply a phase velocity times $i$. For example, differentiating $f_j=U_{ij}$ and dividing by $f_j$ gives
$$\frac{\dot f_j}{f_j}=\sum_{a:V_{ia}\ne0}\frac{V_{ia}\overline{V_{ja}}z_a}{f_j}\frac{\dot z_a}{z_a}.$$
Thus relative changes on the row are linear combinations of the relative changes of the eigenvalues. We shall use the same calculation with formal derivatives in the independent coordinates. This keeps the ranks of all projections at the same vector. Enlarge $K$ to its algebraic closure in $\mathbb C$ throughout. This does not change any transcendence degrees and preserves closure under conjugation.

\begin{samepage}
\begin{lemma}\label{lem:row-product}
Fix a physical row $i$ of a flat unitary and write $A=\{a:V_{ia}\ne0\}$, $r=|A|$, $d=d_A$ and $p_a=|V_{ia}|^2$. Let $D$ be the dimension over $K$ of the linear span of the numbers $z_a$, $a\in A$. There is a partition of the $r$ spectral indices and the $N$ physical entries of the row into $h$ common parts. Denote their spectral and physical sides by $A_b,J_b$. Both sides of each part are nonempty, and
$$|J_b|=N\sum_{a\in A_b}p_a,\qquad 2\sum_{b=1}^h d_{A_b}-h\le 2D-d.$$
If $A_b=\{a\}$, then $U_{ij}/z_a$ belongs to $K$ for every $j\in J_b$.
\end{lemma}
\end{samepage}

\begin{proof}
Put $f_j=U_{ij}$ and let $F=K(z_a:a\in A)$. In the space $F^{r+N}$ let $W$ be the $F$-span of the normalized coordinate vectors obtained as follows. Expand $(z,f)$ in any $K$-basis of the span of its entries. Divide each of the $D$ coefficient vectors, coordinate by coordinate, by $(z,f)$. The resulting vectors form a basis for $W$ since $f_j=\sum_{a\in A} V_{ia}\overline{V_{ja}}z_a$. In particular $W$ contains the all-ones vector $\mathbb I$. Write $\overline W$ for the conjugate subspace. Conjugation preserves $F$ since $\bar z_a=1/z_a$.

Choose a maximal list of algebraically independent phases. Partial differentiation with respect to any of them extends uniquely to the remaining phases by implicit differentiation of their minimal polynomials. Let $L$ be the $F$-span of the resulting vectors of logarithmic derivatives of $(z,f)$. Equivalently we allow all $K$-derivations of $F$ into itself. It has dimension $d$ and projects to dimension $d_B$ on each spectral subset $B$, by separability in characteristic zero. It is contained in $W$ by differentiating the expansion. The conjugate coordinates are the reciprocals times fixed nonzero constants since $f_j\bar f_j=1/N$. Thus $L$ is stable under conjugation and lies also in $\overline W$. If $x\in L$ is given by the derivation $\partial$, a $2$nd derivative gives
$$x^2+\partial x\in W,\qquad x^2-\partial x\in\overline W.$$
Here the second identity uses the same derivation on the reciprocal coordinates. Consequently $L^2\subset W+\overline W$ by polarization. Put $L_+=L+F\mathbb I$. Then $L_+^2\subset W+\overline W$ as well and $\dim L_+^2\le2D-d$.

We now split the coordinates into the smallest groups on which these products can be studied separately. A set of coordinates can be separated precisely when replacing all other coordinates by zero sends $L_+^2$ into itself. This is multiplication by an indicator function. More generally the algebra of coordinatewise multipliers preserving $L_+^2$ contains the constants. It consists of all functions constant on the parts of a partition. Indeed, declare coordinates equivalent when all multipliers agree there. Over the infinite field $F$ one linear combination separates the resulting classes, and polynomial interpolation gives all the class indicators. Each indicator belongs to $L_+^2$, which contains $\mathbb I$. Projection to each part gives a space $(L_+|_b)^2$ whose multiplier algebra consists only of constants, since a multiplier there could otherwise be extended by zero. Hence the product theorem of Mirandola and Z\'emor \cite{mz} gives
$$2D-d\ge\dim L_+^2=\sum_b\dim (L_+|_b)^2 \ge \sum_b(2\dim(L_+|_b)-1)\ge 2\sum_b d_{A_b}-h.$$
The addition of the constants makes this argument valid even if scalar multiplication was not among the given deformations.

Every $(x,y)\in W$ satisfies
$$y_j=\sum_{a\in A}\frac{V_{ia}\overline{V_{ja}}z_a}{f_j}x_a,\qquad \sum_j y_j=N\sum_{a\in A}p_a x_a .$$
For the second equality substitute $1/f_j=N\bar f_j$ and use column orthogonality of $V$. This last linear identity holds on $W+\overline W$, so applying it to each part indicator proves the count and excludes empty sides. If $A_b=\{a\}$, apply it to the restriction to this part of $(v-v_a\mathbb I)\overline{(v-v_a\mathbb I)}$ for $v\in L$. This vector belongs to $L_+^2$ before and after restriction by the indicator. Its spectral side vanishes. The sum of the squared moduli on the physical side is therefore zero. Thus $\partial\log(f_j/z_a)=0$ for all derivations, where the notation means the logarithmic derivative. The ratio is algebraic over $K$ by separability, hence belongs to $K$.
\end{proof}

\begin{samepage}
\begin{lemma}\label{lem:row-ten}
If $N\ge16$ and $k\ge N-5$, every physical row meets at least $N-4$ spectral columns.
\end{lemma}
\end{samepage}
\begin{proof}
By Lemma~\ref{lem:s16rowtwo} it remains to exclude $r=N-6,N-5$. For such a row $d=r-2$ by Lemma~\ref{lem:remove} and the deficit inequality at the start of this section. Every subset of at most $r-3$ of its coordinates is independent. Otherwise adjoining that subset first would cost at least one, and the remaining $3$ or more columns of the row would cost at least $2$ more by Lemma~\ref{lem:remove}.

The partition in Lemma~\ref{lem:row-product} has $h\ge3d-2D\ge r-6\ge4$ by subadditivity of transcendence degree. Each $A_b$ therefore has size at most $r-3$ and is independent. The sharper inequality of that lemma now gives
$$h\ge 2r-2D+d=r-2+2(r-D).$$
If $D=r$, at least $2h-r\ge r-4$ parts have just one spectral index. A physical cell in any such part would be a constant multiple of a single $z_a$. Linear independence forces that row and column label to share just one spectral index in $V$. $2$ distinct unitary rows cannot have just one common index by orthogonality, and a diagonal cell uses all $r$ indices. This excludes $D=r$.

We must have $D=r-1$ and $h=r$. Every physical entry thus has the form $f_j=\eta_j z_{\alpha(j)}$ with $|\eta_j|=1/\sqrt N$. Write $a=\alpha(i)$. Since $f_i=\sum_b p_b z_b$, the unique relation up to scalar has coefficient vector $p-\eta_i e_a$. For $j\ne i$ the row of coefficients $(V_{ib}\overline{V_{jb}})_{b\in A}$ sums to zero. Comparing its relation with that of $f_i$ gives
$$(V_{ib}\overline{V_{jb}})_{b\in A} =\eta_j\left(e_{\alpha(j)}-\frac{p-\eta_i e_a}{1-\eta_i}\right).$$
Each $Np_b$ is a positive integer and these integers sum to $N$. At least $2r-N\ge N-12\ge4$ of them are one. Choose such a $b\ne a$ and take the unique $j$ assigned to $b$. Then $j\ne i$, $|V_{ib}|=1/\sqrt N$, and
$$|V_{jb}|\ \ge\ 1-\frac{1}{N-\sqrt N}\ge\frac{11}{12}.$$
But $|U_{jj}|=1/\sqrt N$ and $U_{jj}=\sum_\ell |V_{j\ell}|^2z_\ell$ imply $2|V_{jb}|^2-1\le1/\sqrt N\le1/4$. This contradicts $(11/12)^2>5/8$.
\end{proof}

\begin{samepage}
\begin{lemma}\label{lem:s16finish}
If $N\ge16$ and every row of $V$ meets at least $N-4$ columns then $k\le N-6$.
\end{lemma}
\end{samepage}
\begin{proof}
Suppose $k\ge N-5$. By Lemma~\ref{lem:s16delete} no minimal column is present. At least $3$ columns meet more than $2N/3$ rows, since $N(N-4)>2N+(N-2)\cdot2N/3$. Of any $3$ such columns $2$ have algebraically independent spectral coordinates by the deficit inequality at the start of this section. Extend those $2$ coordinates to a transcendence basis of size $d\ge N-5\ge11$. Give the basis coordinates distinct magnitude levels by Lemma~\ref{lem:ordered-levels}, placing the $2$ selected ones first and last.

Consider the $5$ highest basis levels and all levels above or between them. This segment meets every row, as no row misses more than $4$ columns. It must contain at least $3$ nonbasis coordinates. To see this, the highest basis coordinate needs at least $2$ nonbasis coordinates at or above its own level. With none, it would be a unique extreme. With one, it would have to tie it, forming a rank-$2$ extreme on more than $2N/3$ rows, impossible by Lemma~\ref{lem:s16extreme}. If the segment contained only $2$ nonbasis coordinates, both strictly above the highest basis coordinate, they would have to tie, and their rank-$2$ extreme would miss some row seeing the highest basis coordinate. The latter would then be locally unique. Just one strictly above is also impossible. Hence both must tie the highest basis coordinate. This extreme triple misses at least one row by Lemma~\ref{lem:s16extreme}. That row sees a basis coordinate in the segment below the triple, which again gives a locally unique extreme.

Applying the same argument in the reverse order gives at least $3$ nonbasis coordinates in the segment of the $5$ lowest basis levels and below. These segments are disjoint, contradicting $N-d\le5$.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:sixteen}
Every $C^1$ submanifold of pairwise commuting complex Hadamard matrices of order $N\ge16$ has real dimension at most $N-6$. In particular $d(16)=10$, with the scalar direction included.
\end{theorem}
\end{samepage}
\begin{proof}
Dimension at least $N-5$ would imply the row bound of Lemma~\ref{lem:row-ten}, which is incompatible with Lemma~\ref{lem:s16finish}. For $N=16$ the signed construction of \cite{comm1} has $4\cdot5/2=10$ independent parameters.
\end{proof}
\section{Conditional dimension and small sets of moving phases}\label{sec:conditional}

Fix a flat unitary $U=V\operatorname{diag}(z_a)V^*$ and a set $J$ of eigenvalues. We keep all eigenvalues outside $J$ fixed. The difference of any $2$ resulting matrices is a linear combination of $v_av_a^*$ for $a\in J$. In particular, if $T$ is the union of the supports of these columns, changes can occur only in the square $T\times T$. We want a dimension estimate using the zeros of $V$ on these rows.

As in Lemma~\ref{lem:paired}, take a countable algebraically closed subfield of $\mathbb C$ containing the entries of $V$ and stable under conjugation. After adjoining any coordinates we again take the algebraic closure.

\subsection*{A conditional cut bound on common supports}
Choose a maximal algebraically independent list of the remaining phases. In the auxiliary matrices we shall make some of these phases large and the others small. We call them red and blue respectively. A row $i$ sees a chosen phase $z_a$ when $V_{ia}\ne0$. If all the columns have the same support, every active row sees the entire list, even if the absolute values of its entries vary.

\begin{samepage}
\begin{proposition}\label{prop:commonconditional}
Condition on all coordinates outside a set $J$ of $M\ge1$ spectral labels. Put $T=\bigcup_{a\in J}\operatorname{supp}v_a$. Color the $d$ chosen independent phases in $J$ red or blue. If every row in $T$ sees at least $l\ge1$ red and $m\ge1$ blue basis coordinates, then
$$M\ge l+m+2\min(l,m)+2\,\mathbf{1}_{\{l\ne m\}} .$$
For nonminimal columns with common support this gives $d\le\lfloor M/2\rfloor$. For nonminimal columns in general, if each row of $T$ misses at most $b$ coordinates of some fixed basis, then $d\le\lfloor M/2\rfloor+2b$.
\end{proposition}
\end{samepage}
\begin{proof}
In Lemma~\ref{lem:ordered-levels} fix the outside coordinates and send the red and blue basis coordinates to distinct positive and negative powers of $n$, respectively, up to bounded factors. Include the constant scale when extracting the subsequence. Write $P,Q$ for the spectral indices strictly above and below this scale, and $E,F$ for the corresponding disjoint sets of cells. These cells all lie in $T^2$, since entries outside it are fixed. Put
$$p_i=\sum_{a\in P}|V_{ia}|^2,\qquad q_i=\sum_{a\in Q}|V_{ia}|^2, \qquad \alpha=\min_{i\in T}p_i,\qquad \beta=\min_{i\in T}q_i,\qquad t=|T|.$$
We have $N(p_i+q_i)\le t$ by the row counts. Applying Proposition~\ref{prop:smooth-cuts} to a row $i$ attaining $\alpha$ gives
$$l\le\sum_{j:(i,j)\in E}p_j \le\min\{\alpha(t-N\beta),\ |P|-\alpha(t-N\alpha)\}.$$
Indeed the $N\alpha$ summands are at most $t/N-\beta$ each, and the omitted $t-N\alpha$ summands are at least $\alpha$ each. At the opposite end,
$$m\le\min\{\beta(t-N\alpha),\ |Q|-\beta(t-N\beta)\}.$$
After exchanging the colors if necessary, assume $\alpha\le\beta$. Both $\alpha(t-N\alpha)$ and $\beta(t-N\beta)$ are at least $\alpha(t-N\beta)\ge l$, strictly so if $\alpha<\beta$. Hence $M\ge |P|+|Q|\ge l+m+2l$, with $2$ extra units if $\alpha<\beta$, since the $2$ integer differences $|P|-l$ and $|Q|-m$ are then both strictly greater than $l$. For $\alpha=\beta$ both losses are at least $\max(l,m)$. Integrality now gives the stated estimate.

For the last assertion split the basis as evenly as possible, taking $l=\lfloor d/2\rfloor-b$, $m=\lceil d/2\rceil-b$. If $l\ge1$ the estimate gives $M\ge 2d-4b$. If $l<1$ then $d\le 2b+1$, which suffices when $b\ge1$ since $M\ge d$. When $b=0$ and $d=1$ the only problematic case would be $M=1$, excluded by Lemma~\ref{lem:minimal-column} on sending this coordinate alone to infinity. The common support case is $b=0$. The argument applies unchanged to conditioning within the residual vector of Lemma~\ref{lem:remove}, since the deleted cells contribute to neither moving end.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:sharpbalance}
In the setting of Proposition~\ref{prop:commonconditional}, suppose every active row meets at least $l$ selected labels of each color. Then either $M\ge4l+2$ or $M=4l$ and the number $q$ of active rows satisfies $q^2=4Nl$. In particular $M=4l+1$ is impossible.
\end{proposition}
\end{samepage}
\begin{proof}
Suppose $M\le4l+1$. Write $a,b$ for the $2$ minimum cell counts, interchanging the colors to make $a\le b$. The proof of Proposition~\ref{prop:commonconditional} gives
$$Nl\le a(q-b),\qquad N(|P|-l)\ge a(q-a),\qquad N(|Q|-l)\ge b(q-b).$$
If $a<b$ both quantities on the right in the last $2$ inequalities are strictly greater than $Nl$, so $|P|+|Q|\ge4l+2$. Thus $a=b$, and one side, say $P$, has size exactly $2l$. Hence $a(q-a)=Nl$.

The row counts of the $2$ colors sum to at most $q$ at each site, so $a\le q/2$. Suppose $a<q/2$. All counts on the first side are between $a$ and $q-a$. A row of minimum count must point to $a$ columns of maximum count in the first cut by Proposition~\ref{prop:smooth-cuts}. As the sum is $2Nl=2a(q-a)$, exactly $a$ sites have maximum count and all others have minimum count. All minimum rows point to all maximum sites. Every maximum row must point to all minimum sites, since the same column counts hold and the maximum columns are already full. In the opposite cut a maximum site of the first cut has count exactly $a$ and can only point to the other maximum sites or itself. The trace inequality there would give $Nl\le a^2$, contradicting $Nl=a(q-a)$. Thus $q=2a$ and $q^2=4Nl$. The compression to the $q$ active sites has squared Hilbert-Schmidt norm $q^2/N$ and acts isometrically on the $M$ orthonormal columns. Hence $M\le4l$, giving equality.
\end{proof}

\subsection*{Small sets of moving coordinates}

We work with the residual vector of Lemma~\ref{lem:remove}, using an algebraically closed countable field $K$ containing the entries of $V$ and their conjugates. Fix any set of residual coordinates, and denote by $F$ the algebraic closure in $\mathbb C$ of the field they generate over $K$. This field is stable under conjugation. Call a coordinate moving if it is transcendental over $F$. In the next $2$ results the pairwise independence hypothesis is over $K$, before this conditioning.

\begin{samepage}
\begin{lemma}\label{lem:geom-pair}
A row cannot meet just $2$ moving columns if their spectral coordinates are algebraically independent over $K$.
\end{lemma}
\end{samepage}
\begin{proof}
Let these columns be $a,b$ and the row be $i$. Send $z_a$ to infinity by embeddings fixing $F$, passing to a subsequence as in Lemma~\ref{lem:ordered-levels}. The absence of a locally unique extreme forces $z_b$ to have the same level. The leading row is a linear combination with nonzero coefficients of $v_a^*$ and $v_b^*$. It is nonzero somewhere on the intersection of their supports, since otherwise the $2$ vectors would be proportional there, contrary to orthogonality and $V_{ia}V_{ib}\ne0$. At such a cell the inverse entry tends to zero. Its frozen contribution must therefore vanish, and so must the conjugate contribution in the original row. The cell is outside the deleted squares. Its squared modulus gives
$$|\alpha z_a+\beta z_b|^2=\frac1N,\qquad \alpha,\beta\in K^\times .$$
Divide inside the modulus by $z_b$. The point $u=z_a/z_b$ lies on the unit circle and satisfies $|\alpha u+\beta|=1/\sqrt N$. These $2$ circles have distinct centers, so at most $2$ values are possible. Equivalently, on substituting $\bar u=u^{-1}$ and clearing the denominator we obtain a nonzero quadratic equation over $K$. This contradicts independence.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:geom-triple}
Suppose there are exactly $3$ moving residual coordinates in the entire matrix, pairwise algebraically independent over $K$. Then $N=4m^2$ for some integer $m$. The $3$ columns have a common support of size $4m$ and, up to column phases, are of the form
$$(a_i),\qquad (x_i a_i),\qquad (y_i a_i)$$
on that support, with $|a_i|=1/\sqrt{4m}$ and each of the $4$ sign pairs $(x_i,y_i)\in\{1,-1\}^2$ occurring $m$ times.
\end{proposition}
\end{samepage}
\begin{proof}
Denote the $3$ vectors by $a,b,c$ and use $z_a,z_b,z_c$ as their spectral coordinates. By Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair}, a row meeting one of the $3$ meets all of them. Denote the common support by $T$. Write the residual matrix as
$$R+z_a aa^*+z_b bb^*+z_c cc^* ,$$
where $R$ is frozen. Both $R$ and $R^*$ kill $a,b,c$.

\smallskip\noindent\emph{At most $2$ coordinates diverge.}
Suppose all $3$ tend to infinity along embeddings fixing $F$. The union $E$ of the diverging entry levels has $3N$ cells. The frozen inverse contribution is zero there, so $R$ vanishes there. The sum of the $3$ moving terms at the original vector has squared Hilbert-Schmidt norm $3$, already attained on $E$. Thus it vanishes off $E$. The $3$ phases are linearly independent over $K$. Indeed a $3$-term linear relation would give a fixed modulus for a $2$-term sum, contradicting pairwise independence. Consequently $E=T^2$.

This would make the $3$-term sum flat on $T^2$. Write $u,v$ for members of $\{a,b,c\}$ and $w_{uv}=(u_i\overline{v_i})_{i\in T}$. Writing $\mathbb I$ for the all-ones matrix on $T$, we obtain by expanding the squared moduli
$$\sum_{u\ne v}\frac{z_u}{z_v}w_{uv}w_{uv}^* =\frac1N\mathbb I -\sum_u w_{uu}w_{uu}^* .$$
Choose new embeddings fixing just $K$ so that $z_a/z_b$ tends to infinity. After passing to a subsequence, the largest and smallest of the $3$ magnitude levels are distinct. Dividing by a largest ratio and taking limits leaves either one nonzero matrix or $2$ with nonzero coefficients. In the second case the $2$ ordered pairs have the same numerator or the same denominator. Their vectors $w_{uv}$ cannot be proportional because the common factor is nonzero everywhere on $T$ and the other $2$ vectors are orthogonal. Neither cancellation is possible.

\smallskip\noindent\emph{$2$ different extreme pairs.}
Now send one moving coordinate to infinity fixing $F$. $2$ must tie at the top, and the third has a finite nonzero limit by the preceding paragraph and the exclusion of a unique smallest level. Repeating with the third coordinate gives a different pair. Relabel so that the pairs are $a,b$ and $a,c$, and let $D_c,D_b$ be the reciprocal conjugates of the respective finite nonzero limits of $z_c,z_b$.

For the first degeneration the largest level has support $E_{ab}$, the support of $X=\lambda aa^*+\mu bb^*$ with $\lambda\mu\ne0$. At these cells the inverse entry tends to zero. Hence
$$(R+D_c cc^*)|_{E_{ab}}=0,\qquad (R+D_b bb^*)|_{E_{ac}}=0,$$
where the second identity comes from the degeneration with $a,c$ at the top.

Set $x_i=b_i/a_i$, $y_i=c_i/a_i$ for $i\in T$. Within $T^2$ the zeros in row $i$ of $X$ consist of the single class $x_j=f(x_i)$ determined by $\lambda+\mu x_i\overline{x_j}=0$. Such a class must exist because $R+D_c cc^*$ sends $c$ to $D_c c$, nonzero throughout $T$. The map $f$ is injective, hence permutes the classes. The compression of $R+D_c cc^*$ to $T$ is therefore confined to rectangles matching these classes bijectively. It kills $a$, so it kills each restriction of $a$ to an $x$-class separately. Its adjoint sends $c$ to $\overline{D_c}c$, yielding
$$\sum_{i:x_i=x}|a_i|^2y_i=0 .$$
The other pair gives a permutation $g$ of the $y$-classes and $\sum_{i:y_i=y}|a_i|^2x_i=0$.

\smallskip\noindent\emph{The $4$ classes.}
Each $x$ occurs with at least $2$ values of $y$ and conversely. Fix an occupied pair $(x_i,y_i)$. For every $j$ with $x_j\ne f(x_i)$ and $y_j\ne g(y_i)$ the $2$ expressions for $R_{ij}$ agree. Thus $x_j/y_j$ is constant on this set of $j$. Every class $x'\ne f(x_i)$ consequently has at most one neighbour $y'\ne g(y_i)$. It must have exactly $2$ neighbours, one of them $g(y_i)$. For any fixed $x'$ and any $y$, choose an index $i$ with $y_i=y$ and $f(x_i)\ne x'$, possible because $y$ has $2$ or more neighbours. This shows that every $g(y)$ is a neighbour of $x'$. Hence there are exactly $2$ values of $y$, and by symmetry exactly $2$ of $x$, with all combinations present.

With probability weights $|a_i|^2$, the conditional means just obtained show that $x$ and $y$ are independent. Indeed the $2$ values of $y$ have a unique mixture of mean zero, the same in each $x$-class. After multiplying $b,c$ by phases we may take the $2$ values of each variable to be real and of opposite signs. Both variables have $2$nd moment one. Thus the $4$ vectors $a,b,c,e$, where $e_i=x_i y_i a_i$ on $T$ and zero elsewhere, are orthonormal. They span the restrictions of $a$ to the $4$ classes. If $Q$ is the projection onto their span, $QRQ=\delta ee^*$ for a scalar $\delta$. Compression by $Q$ preserves vanishing on $E_{ab}$ and $E_{ac}$ since both are unions of rectangles of the $4$ classes. Thus
$$\delta x_i x_j=-D_c\quad ((i,j)\in E_{ab}).$$
If $E_{ab}$ pairs equal $x$-classes, both squares $x_i^2$ are therefore equal. If it pairs different classes, $X$ vanishes on equal classes, so $\lambda+\mu x_i^2=0$ gives the same conclusion. Hence $x_i=\pm1$ and likewise $y_i=\pm1$.

Finally, the row counts in both extreme matrices equal $2N|a_i|^2$. In the first they depend only on $x_i$ and in the second only on $y_i$. As all combinations occur, they are constant. Writing $t=|T|$ gives $|a_i|^2=1/t$. The $2$ signs of each variable are equiprobable, so each row count is $t/2$. Thus $t^2=4N$ and by independence each of the $4$ classes has size $m=t/4$, giving $N=4m^2$.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:conditional-four}
Suppose $4$ residual spectral coordinates are pairwise algebraically independent over $K$. After fixing all other residual coordinates, their conditional transcendence degree is at most one.
\end{proposition}
\end{samepage}
\begin{proof}
Suppose the conditional degree is at least $2$. Every pair is independent over the fixed field. Otherwise adjoining it would leave at most $2$ moving columns, impossible by Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair}. Any row meeting the $4$ sees all $4$, since a row meeting just $1$, $2$ or $3$ would now violate the conditional row bound in Lemma~\ref{lem:remove}. By Lemma~\ref{lem:paired} the degree is $2$. Send $2$ independent coordinates to opposite extremes with the fixed coordinates strictly between. The other $2$ must tie them, one at each end.

Let $T$ be the common support. The geometric observation in Lemma~\ref{lem:paired} for $2$ extreme pairs shows that their supports fill $T^2$, with $|T|^2=4N$. Recall that the line classes in that argument form $2$ blocks $A,B$ and the $2$ supports are the union of the diagonal squares and the union of the off-diagonal rectangles. Since each support has $2N$ cells, $|A|=|B|=\sqrt N$. The original compression $U_{T,T}$ has squared Hilbert-Schmidt norm $4$ and already acts isometrically on the $4$ orthonormal columns. It therefore equals the sum of the $4$ spectral terms on $T^2$.

Label by $1,2$ the pair whose extreme matrix is block diagonal, and by $3,4$ the pair with an off-diagonal extreme matrix. The $2$-dimensional range of the former has an orthonormal basis $u_A,u_B$ supported on the individual blocks, since both diagonal blocks have rank $1$. Similarly the latter range has an orthonormal basis $w_A,w_B$ on the individual blocks, since both off-diagonal blocks have rank $1$. All $4$ vectors have constant modulus on their supports by the extreme row counts, which give projection diagonal $1/\sqrt N$ throughout $T$ for each pair.

On the second range the extreme matrix in the $w$ basis has zero diagonal and both off-diagonal entries nonzero. Each of its $2$ distinct eigenlines therefore has equal squared mass on $A$ and $B$ by normality. In the first range let $\lambda$ be the squared mass of $v_1$ on $A$. The diagonal blocks of the original compression are
$$U_{D,D}=H_D u_Du_D^*+L w_Dw_D^*\qquad (D=A,B),$$
where
$$L=\frac{z_3+z_4}{2},\qquad H_A=\lambda z_1+(1-\lambda)z_2,\qquad H_B=(1-\lambda)z_1+\lambda z_2 .$$
Taking squared Hilbert-Schmidt norms and using $u_D\perp w_D$ gives $|H_D|^2+|L|^2=1$. A diagonal entry gives $|H_D+L|=1$, hence $\operatorname{Re}\left(H_D\bar L\right)=0$. Since $L\ne0$, we have
$$0=\operatorname{Im}\left(H_A\overline{H_B}\right)=(2\lambda-1)\operatorname{Im}\left(z_1\bar z_2\right).$$
Independence forces $\lambda=1/2$. Put $H=H_A=H_B$. The $2$ unit complex numbers with midpoint $H\ne0$ are $H\pm L$, since $L$ is perpendicular to $H$ and $|L|^2=1-|H|^2$. Likewise the $2$ with midpoint $L$ are $L\pm H$. Thus one spectral coordinate of the first pair equals a coordinate of the other, a contradiction.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:obstruction}
Suppose a set of residual variables violates the conditional half-dimension bound and is inclusion-minimal with this property. It has at least $9$ labels. Over the field fixing the complement, every nonempty subset $A$ has transcendence degree greater than $|A|/2$. Every active row sees at least $5$ of the labels. Fixing all but any $4$ leaves at most one parameter. If $N$ is not $4$ times a square, fixing all but any $3$ leaves none.
\end{corollary}
\end{samepage}
\begin{proof}
The first statement follows from Lemma~\ref{lem:paired}. For the second, adjoin $A$ first. The conditional degree of the remainder is at most half its size by minimality. The row assertion follows from Lemma~\ref{lem:remove}. In particular every pair is independent over the original field. Apply Proposition~\ref{prop:conditional-four} for $4$ labels. For $3$, Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair} exclude $1$ or $2$ moving labels and Proposition~\ref{prop:geom-triple} excludes $3$ at the indicated orders.
\end{proof}

\subsection*{An integrality test for all orders}

The property of having degree greater than half on every nonempty subset will be called the \emph{strict half property}. A single application of the ordered levels detects all nonintegral weights simultaneously.

For example, if $N|V_{ia}|^2$ is not an integer, the column $a$ cannot occur alone at its level, since the total weight of that level in row $i$ counts entries. At least one other column there must also have nonintegral weight. We exploit the freedom to put independent phases at different levels.

\begin{samepage}
\begin{lemma}\label{lem:strictintegral}
Fix all labels outside a set $J$. Suppose every nonempty $B\subset J$ has degree strictly greater than $|B|/2$ over this fixed field. Then $N|V_{ia}|^2$ is integral for every $i$ and every $a\in J$.
\end{lemma}
\end{samepage}
\begin{proof}
Let $B$ consist of the labels of $J$ having a nonintegral weight in some row. If it is nonempty, select more than $|B|/2$ algebraically independent members of $B$. Extend to a transcendence basis of the vector, and assign the basis coordinates distinct positive exponents as in Lemma~\ref{lem:ordered-levels}. The selected levels all lie above the fixed scale. At least one contains exactly one member of $B$, since otherwise they contain more than $|B|$ members in all. For that level the total weight is integral in every row by Lemma~\ref{lem:ordered-levels}. Subtracting the weights of the labels outside $B$ proves integrality of the remaining label in every row, a contradiction.
\end{proof}

In particular, if all but at most $12$ nonminimal columns have a nonintegral weight somewhere, the conditional half bound holds for every residual set. Indeed, any inclusion-minimal violation would require at least $13$ entirely integral columns by the $12$-label estimate proved below. More generally the same argument applies if the columns with integral weights all have a common support, by Proposition~\ref{prop:commonconditional}.

\subsection*{A local obstruction from pairs of leading labels}

\begin{samepage}
\begin{lemma}\label{lem:cost2support}
In a set of nonminimal labels with the strict half property at order $N$, let row $i$ see $r\ge4$ labels $A$ of degree $r-2$ over the field fixing the exterior of the set. Then
$$(r-2)h\le r\left\lfloor\frac{N}{2}\right\rfloor$$
where $h$ is the number of rows seeing at least $2$ of $A$.
\end{lemma}
\end{samepage}
\begin{proof}
Every $r-2$ labels of $A$ are independent by Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair}. Every row seeing at least $2$ sees at least $r-1$, since otherwise the cell of row $i$ at that site would have fixed modulus with $2$ or more independent terms and a constant. Put $k_a=N|V_{ia}|^2$ and let $s_a$ count sites seeing only $a$ of $A$. We have $\sum_a(k_a-s_a)\le h$ by summing the squared row norm of the moving contribution. Indeed it vanishes outside the sites seeing $A$, and the frozen contribution alone exhausts the modulus there.

Choose $r-2$ labels of $A$ in a basis, giving one positive highest and one negative lowest exponent among the chosen ones. The $2$ omitted labels in $A$ must tie the $2$ ends locally, one each, by Lemma~\ref{lem:remove}. Call a pair admissible if realized at the top of row $i$. Each label has at most one forbidden partner, by choosing any other $2$ as the omitted labels and putting this label first.

More generally whenever the top local level in a row is a pair $a,b$ strictly above the fixed scale, its leading vector is a combination of $v_a^*,v_b^*$ with nonzero coefficients and has support $E$ of size $k_a+k_b$ by Lemma~\ref{lem:ordered-levels}. The same applies at the opposite end by reversal. The $2$ columns have total weight at most $N$ off $E$ by the projection trace. Outside $E$ every site seeing one must see both, contributing weight at least $2$ by Lemma~\ref{lem:strictintegral}. Thus, with $m_{ab}$ the number of sites missing both among the $q$ active rows,
$$k_a+k_b\ge q-m_{ab}-\left\lfloor\frac{N}{2}\right\rfloor.$$
In our case $q-m_{ab}=h+s_a+s_b$. Sum this inequality around a cycle through all $r$ labels using admissible edges. Such a cycle exists since the forbidden edges form a matching. Extend the matching to disjoint pairs leaving at most one isolated vertex, list the first endpoints followed by the corresponding second endpoints, then the isolated vertex if present. Each adjusted weight is counted twice, giving the result.
\end{proof}

\section{Counting singleton parts}\label{sec:growth}

A projection $P_a=v_av_a^*$ is supported on a square. A different picture emerges when we look at the entries of $U$ which are constant multiples of a single eigenvalue $z_a$. For a singleton part of the product partition these entries occupy exactly $N$ cells, and the sets of cells obtained for different singletons are disjoint. We will compare the $2$ pictures. First we need enough singletons, and an estimate for the rank of the differences between the corresponding matrices.

We work over a countable algebraically closed field $K\subset\mathbb C$ as in Lemma~\ref{lem:ordered-levels}. We can group the terms already fixed into one label zero with coefficient matrix $P_0$ equal to their sum, including their phases. Its weight $p_{i0}$ is the sum of their weights $p_{ia}=|V_{ia}|^2$. Multiply all phases, including the phase $1$ at zero if present, by the same unit scalar transcendental over the field of the original vector. This leaves all ratios unchanged and makes any one coordinate transcendental over their field.

Apply the product partition of Lemma~\ref{lem:row-product} to a collection of rows. For each part $b$ let $A_b$ be its spectral side, $n_b=|A_b|$ and $d_b$ the degree of its labels, meaning their transcendence degree over $K$. Call the part \emph{internal} if its assigned entries lie in the $K$-linear span of its own labels. The deficit of the entire list has $2$ sources, the deficits $n_b-d_b$ within the parts and the loss $t$ in passing from the separate degrees to the joint degree.

In the $4\times 4$ example the entry $U_{11}=x/2$ belongs to the part containing $x$. The entries $\pm y/2$ belong together since $y$ and $-y$ have identical logarithmic derivatives. Thus the spectral lists of the $3$ parts are $(x),(y,-y),(z)$. Taking $x,y,z$ independent, the middle part loses one parameter and putting the parts together costs nothing further. This gives $t=0$.

\begin{samepage}
\begin{lemma}\label{lem:rowcollection}
Suppose $l$ rows together see $n$ labels of degree $k$ and linear span of dimension $n-\ell$. Put $c=n-k$ and $t=\sum_b d_b-k$. The number of parts satisfies
$$h\ge n-3c+2\ell+2t.$$
At most $t$ parts fail to be internal. The latter assertion holds also for any subcollection whose entries lie in the span of its labels, with its own value of $t$.
\par\nopagebreak
For linearly independent labels without grouping one has $h\le l+t$, with $h=1$ if $t=0$. With a grouped label zero the upper bound becomes $l+t+1$. In either case an internal singleton other than zero must be a minimal column when the labels are linearly independent.
\end{lemma}
\end{samepage}

\begin{proof}
Use all the chosen entries at once in Lemma~\ref{lem:row-product}. For the normalized coefficient vectors $(x,y)$ the identity
$$\sum_j y_{ij}=N\sum_a p_{ia}x_a$$
holds separately on each chosen row. Grouping fixed terms just makes their normalized coordinates equal. The identity holds also for columns when all rows are chosen. Thus part $b$ has $N\sum_{a\in A_b}p_{ia}$ entries in row $i$. They are algebraic over the field of its labels. Indeed for any derivation killing these labels, apply the identity to the squared modulus of the logarithmic derivative restricted to the part. The right side vanishes, hence so does every summand on the left. The product inequality gives $2\sum_b d_b-h\le 2(n-\ell)-k$, as required.

To count the parts which fail to be internal, choose one spectral coordinate $y_b$ in each part and write $z_{A_b}=y_b X_b$. Consider the full collection or a subcollection as in the statement. In each of the $w$ parts which fail to be internal choose an offending entry $f_b$. Then
$$\operatorname{trdeg}_K K(X_b)=d_b-1,\qquad \phi_b=\frac{f_b}{y_b}\ \text{is algebraic over }K(X_b).$$
Indeed $y_b$ is transcendental over $K(X_b,\phi_b)$ by the common scaling. By choice, $\phi_b$ lies outside the $K$-span of the entries of $X_b$.

Put $e=\sum_b(d_b-1)-\operatorname{trdeg}_K K(X_b:b)$. From the $w$ parts retain a set $I$ of at least $w-e$ whose ratio vectors have additive degrees. Keep a part if it contributes its full degree over the ones already kept. Every rejection loses at least one degree even if all previous parts are adjoined.

The fields $K(X_b,\phi_b)$ for $b\in I$ are linearly disjoint as a family over $K$. Indeed the tensor product of their finitely generated coordinate rings over the algebraically closed field $K$ is a domain. For $2$ factors, express each of $2$ nonzero tensors using linearly independent second components. Evaluate the first ring at a common $K$-point where one chosen nonzero coefficient of each tensor stays nonzero, possible by the Nullstellensatz. The product stays nonzero in the second domain. Induction gives the assertion for several rings. The map to their compositum is injective since its image has full transcendence degree, and localization gives the assertion for the fields.

Now the entries in question have expressions
$$\phi_b y_b=\sum_j L_{bj}(X_j)y_j,\qquad b\in I,$$
with $K$-linear forms $L_{bj}$. The submatrix in the columns $I$ is invertible. In its determinant the term $\prod_{b\in I}\phi_b$ cannot cancel, as is seen by applying in each retained field a $K$-linear functional taking $\phi_b$ to one and all entries of $X_b$ to zero. The reference coordinates thus lose at least $|I|$ degrees over the field of the ratios, so $t\ge e+|I|\ge w$.

Suppose finally that the labels are linearly independent. On its assigned cells an internal part gives the entire entry by independence. In each chosen row these cells already account for its full squared norm $\sum_{a\in A_b}p_{ia}$, by orthogonality. Thus its contribution vanishes elsewhere, coefficient by coefficient. An internal part seen by a row through an ordinary label must therefore own the diagonal cell, giving at most $l$ such parts. A grouped label zero alone may give one more. For an ordinary singleton, equality of the projection and the assigned entries up to phase in one visible row forces constant modulus on the support of $v_a$, of size $\sqrt N$. Without grouping, if all parts are internal, each row sees only one part, and any $2$ rows share a label by flatness.
\end{proof}

\subsection*{The cost of an internal part}

\begin{samepage}
\begin{lemma}\label{lem:costoneinternal}
An internal part of deficit zero is a singleton. An internal part of deficit $1$ consists of $2$ proportional spectral coordinates.
\end{lemma}
\end{samepage}

\begin{proof}
Write $n,d,D$ for the size, degree and linear dimension of the spectral list of the part. On restricting the proof of Lemma~\ref{lem:row-product} to the part we have
$$2d-1\le\dim (L_+|_b)^2\le 2D-d.$$
Indeed derivations on its spectral field extend in characteristic zero, the assigned cells are in the same linear span, and the multiplier algebra here consists of constants. If $d=n$, each assigned entry is a multiple of one label by expanding its squared modulus as a Laurent polynomial. The logarithmic derivatives simply repeat the spectral values, so $2n-1\le n$.

Let $d=n-1$. Then $n\le4-2(n-D)$. If $D<n$ we get $n=2$ as claimed. Otherwise every pair is algebraically independent by common scaling, so $n\ge3$. Some cell uses several labels. Indeed if all cells repeat single labels up to constants, then $2n-3\le n$, forcing $n=3$ and the square space to consist of all functions constant on each label and its copies. This contradicts the trivial multiplier algebra. A sum of just $2$ terms is excluded by pairwise independence.

Normalize the assigned entries to modulus $1$. For a chosen sum $f=\sum_{i=1}^{s}x_i$, with $x_i=a_i z_i$, $a_i\in K^\times$, $s\ge3$, put $b_i=|a_i|$. In Laurent polynomial notation its modulus gives
$$P=\left(\sum_{i=1}^{s}x_i\right)\left(\sum_{i=1}^{s}\frac{b_i^2}{x_i}\right)-1=0 .$$
We first describe the possible irreducible factors of $P$. Write $A=\sum_{i>1}x_i$, $B=\sum_{i>1}b_i^2/x_i$, these sums ending at $s$. As a quadratic in $x_1$, the polynomial $x_1P$ has coefficients $B,AB+b_1^2-1,b_1^2 A$. Its discriminant is
$$\big(AB-(1+b_1)^2\big)\big(AB-(1-b_1)^2\big).$$
For $C=\sum_{i>2}x_i$, $D'=\sum_{i>2}b_i^2/x_i$, each factor $AB-u$ multiplied by $x_2$ is a quadratic in $x_2$ with nonzero constant term and discriminant
$$(CD'+b_2^2-u)^2-4b_2^2CD'.$$
The $2$ quadratics have no common root. When $s\ge4$, $CD'$ is nonconstant and both discriminants are nonzero. When $s=3$, both can vanish only if $\{(1+b_1)^2,(1-b_1)^2\}=\{(b_2+b_3)^2,(b_2-b_3)^2\}$. This gives the multiset $\{b_1,b_2,b_3\}=\{1,b,b\}$ for some $b>0$. In this exceptional case reorder so that $b_1=1$, $b_2=b_3=b$. Then
$$x_1x_2x_3 P=(x_2+x_3)R,\qquad R=b^2 x_1(x_1+x_2+x_3)+x_2x_3 .$$
The linear factor cannot vanish by pairwise independence and neither can $R$ if $b=1$, when it splits as $(x_1+x_2)(x_1+x_3)$. For $b\ne1$ the polynomial $R$ is irreducible since it is linear in $x_3$ with relatively prime coefficients. Outside this exceptional configuration the first discriminant is not a square over the rational function field in the remaining variables. The coefficients of $x_1P$ are relatively prime. Indeed a common divisor would require $b_1=1$ and a common factor of $A,B$, which is impossible for $s\ge4$ by substituting $x_2=-C$ and using $CD'\ne b_2^2$, and for $s=3$ gives exactly the exceptional case. This proves the asserted irreducibility.

The spectral vector of the part has codimension one in its torus. Its prime ideal is therefore generated by $P$ in the irreducible case, or by $R$ in the exceptional case. Apply this classification to every other cell involving several terms. The irreducible generators obtained must agree up to scalar and Laurent monomial. In the ordinary case their exponent sets, up to translation, are the ordered differences $e_i-e_j$ for distinct active labels, possibly with the origin included. Each active variable has width $2$. In the exceptional case the widths are $2,1,1$, so the $2$ cases cannot mix and the distinguished variable of width $2$ is fixed. Within either case the widths and minimal exponents now determine the same active variables and zero translation. For the ordinary case the off-diagonal coefficients then give proportional linear forms since there are at least $3$ terms. For the exceptional case the coefficients of $z_1^2,z_1z_2,z_1z_3$ give the same conclusion directly. Thus every assigned cell is a constant multiple of $f$ or of a spectral coordinate.

There is a short way to finish using the tangent hyperplane. Write $u_i=\partial z_i/z_i$, $u_f=\partial f/f$ for any derivation. Apply the row sum identity of Lemma~\ref{lem:row-product} to the logarithmic derivatives and their squares restricted to this part, summing over the rows. Subtract the copies of the single labels. With $m>0$ the number of copies of $f$ we obtain constants $\gamma_i\in K$ satisfying
$$m u_f=\sum_i\gamma_i u_i,\qquad m u_f^2=\sum_i\gamma_i u_i^2,\qquad \sum_i\gamma_i=m.$$
The last identity follows by counting cells. If only one coefficient were nonzero, the corresponding $f/z_i$ would belong to $K$, against linear independence. Thus the nonzero quadratic form
$$m\sum_i\gamma_i u_i^2-\left(\sum_i\gamma_i u_i\right)^2$$
vanishes on the hyperplane of logarithmic derivatives, of dimension $n-1$. Its defining linear form divides this quadratic, so the hyperplane is defined over $K$ since $K$ is algebraically closed.

For every constant vector $w$ in this hyperplane the derivation $\sum_i w_i z_i\partial_{z_i}$ preserves the prime ideal of the spectral vector. Choose its generator to be a polynomial with no common monomial factor. Its derivative is a polynomial multiple of it by coprimality with each variable, hence a constant multiple by degree. Thus all exponents of the generator have the same scalar product with every such $w$. They lie on an affine line, impossible for either $P$ or $R$ above.
\end{proof}

\subsection*{Conditioning and rank}

An equation $\sum_a c_a z_a=b$ on phases gives $2$ real equations. Are both effective? For $z_1+z_2=0$ we lose just one parameter, since $z_2=-z_1$. Here the pair itself has degree exactly half its size. We shall rule out this phenomenon by requiring that every nonempty sublist have degree strictly greater than half its size over the base field. We call this the strict half property.

\begin{samepage}
\begin{lemma}\label{lem:ranktwice}
On a list of phases with the strict half property, affine equations of coefficient rank $r$ over the base field force deficit at least $2r$.
\end{lemma}
\end{samepage}

\begin{proof}
Let $R$ be the space of coefficient rows over $K$, $F=K(z_a:a\in J)$ the field of the list and $D=\operatorname{diag}(z_a^{-2})$. Differentiating the equations and their conjugates gives the $2$ spaces $R_F$ and $\overline R_F D$ of differential relations, with subscripts denoting extension of scalars. Suppose their intersection has dimension $w>0$, with union of supports $H$. Let $r_H$ be the dimension of the subspace of $R$ supported on $H$. Linear elimination commutes with extension of scalars, so the $2$ restricted spaces give at least $2r_H-w$ units of deficit on $H$.

Take a generic vector $b$ in the intersection, using $w$ independent indeterminates in a basis over $K(z_a:a\in H)$, possible by the restricted description. The vectors $b,bD^{-1}$ belong to extensions of fixed spaces of dimension $r_H$ each. Their ratios give all $z_a^2$ on $H$, and after adjoining square roots they recover the indeterminates by linear elimination. Thus the degree on $H$ is at most $2r_H-w$, hence at most its deficit, a contradiction. The $2$ spaces of differential relations are therefore disjoint.
\end{proof}

Fix $M$ spectral labels, of degree $d$ over the field fixing their complement, and write $c=M-d$. We make $2$ successive selections. The first is on the given list. The second takes place among the singletons after the partition, over a larger field.

First adjoin any nonempty subset of deficit at least half its size, take the algebraic closure and repeat until the remaining list has the strict half property. If this removes $p$ labels at total deficit $u$, the tower rule gives
$$p\le2u,\qquad m=M-p,\qquad C=c-u,$$
where $m,C$ are the remaining size and deficit. For $m>0$ group the fixed terms and scale as at the start of the section. With $\delta=1$ if zero occurs and $\delta=0$ otherwise, the $n=m+\delta$ scaled labels have deficit at most $C$. Indeed scaling increases the degree by one if the scalar itself occurs, and otherwise cannot decrease it. Each pair is independent, by the strict half property before scaling and the transcendence of the scalar over the ratios.

Use the partition on all rows, with $h,t,\ell$ as in Lemma~\ref{lem:rowcollection}. Let $J_0$ consist of the ordinary singleton labels, excluding zero. For $a\in J_0$ the matrix $Y_a$ equal to $U/z_a$ on the assigned cells and zero elsewhere has entries in $K$ by Lemma~\ref{lem:row-product}. We call it the mask of $a$. Its $N$ nonzero entries have modulus $1/\sqrt N$, with $Np_{ia}$ in both row and column $i$. The masks have disjoint supports.

Thus replacing $z_a$ by $w_a$ in the diagonalization changes the matrix by $(w_a-z_a)P_a$. Replacing $z_a$ by $w_a$ on the assigned entries changes it by $(w_a-z_a)Y_a$. The first operation preserves unitarity and the second preserves the moduli of all entries. The discrepancy for several simultaneous changes is
$$\sum_{a\in J_0}(w_a-z_a)(P_a-Y_a).$$
Vanishing of this sum gives a genuine commuting Hadamard deformation. This is why we count independent differences $P_a-Y_a$.

Now fix all labels outside $J_0$ and repeat the selection on $J_0$. Write $v$ for the deficit spent at this second step, $J$ for the surviving set, $s=|J|$ and
$$r=\dim\operatorname{span}\{P_a-Y_a:a\in J\}$$
for the rank of the discrepancies on $J$.

\begin{samepage}
\begin{lemma}\label{lem:splitblock}
We have $\ell\ge r$ and $t\ge v+2r$. At most $t-v-2r$ parts outside $J_0$ fail to be internal. In particular the estimate
$$s\ge m-\frac72 C+7r\ge M-\frac72 c+7r$$
holds for the number of surviving singletons.
\end{lemma}
\end{samepage}

\begin{proof}
Before the second selection consider the $2$ isometries $P,Y$ from $\mathbb C^{J_0}$ to the Hilbert-Schmidt space given by the columns $P_a,Y_a$. Equality of norms gives
$$\ker(P-Y)=\ker(I-Y^*P).$$
Indeed, if $Y^*Px=x$ then $\|Px-Yx\|^2=2\|x\|^2-2\operatorname{Re}(x^*Y^*Px)=0$. The converse follows from $Y^*Y=I$. The rows on the right are restrictions of linear relations on the full spectral list by $\langle U,Y_a\rangle=z_a$. Thus every row of $P-Y$ also extends to a relation over $K$. Restricting further to $J$ gives $\ell\ge r$. Outside the singleton cells the masks vanish, so subtracting such a relation expresses each of the other entries in terms of the labels outside $J_0$ alone.

Write $t'$ for the degree loss between the parts outside $J_0$. Each singleton has degree $1$. Thus $t-t'$ is precisely the deficit of $J_0$ after fixing the exterior. After the second selection we have $r$ independent affine equations on $J$, whence $t-t'\ge v+2r$ by Lemma~\ref{lem:ranktwice}. By Lemma~\ref{lem:rowcollection} at most $t'$ of the exterior parts fail to be internal.

There were at most $s+2v$ ordinary singletons. Every internal nonsingleton costs at least $2$ by pairwise independence and Lemma~\ref{lem:costoneinternal}. The deficits within parts sum to at most $C-t$. Counting the part containing zero separately if needed gives
$$n-3C+2\ell+2t\le h\le \delta+s+2v+(t-v-2r)+\frac{C-t}{2}.$$
Hence $s\ge m-7C/2+2\ell+3t/2+2r-v$. Use $\ell\ge r$, $t\ge v+2r$ and $p\le 2u$ to finish.
\end{proof}

\section{The 3/4 bound}\label{sec:uniform}

We now have many singleton parts if the dimension is large. To estimate their number, compare a row of $P_a$ with the same row of $Y_a$. Up to normalization the former is an eigenvector of the transposed matrix, whereas the latter is supported on just $N|V_{ia}|^2$ coordinates. For a flat unitary $T$ and a unit vector $y$ on $b$ coordinates we have
$$|y^*Ty|\le\frac{\|y\|_1^2}{\sqrt N}\le\frac b{\sqrt N}.$$
An eigenvector gives modulus $1$ on the left. If $b<\sqrt N$, this is impossible. A trace estimate will let us use the same observation for many vectors at once, allowing for the rank $r$ of their differences.

Keep $M,d,c$ as above and let $q$ be the number of rows meeting the original $M$ labels. We take $M>0$, so $1\le M\le q\le N$ by orthogonality. Put $\varepsilon=0$ if all $M$ columns are nonminimal and $\varepsilon=1$ otherwise. If the first selection leaves nothing, then $c\ge M/2$ and the estimates below hold directly. Otherwise order the $s$ surviving singletons by increasing support size, writing
$$T_j=\operatorname{supp}v_j,\qquad h_j=|T_j|,\qquad x_j=\frac{\sqrt N}{h_j}\le1.$$
The last inequality follows from Lemma~\ref{lem:minimal-column}. Mark $j$ if $P_j-Y_j$ is outside the span of the preceding differences. There are $r$ marks, forming a set $B_0$. Among the first $b$ labels their differences span all the differences there.

\begin{samepage}
\begin{lemma}\label{lem:trace}
With the above notation we have
$$\sum_{a=1}^s(1-x_a)\le4r.$$
More precisely, for any set of visible singletons on a given row $i$, if $k_i$ is their number and $r_i$ the dimension of the span of their discrepancy rows, then
$$k_i\le \sqrt N\sum_a |V_{ia}|^2+4r_i,$$
where the sum is over the indicated labels only.
\end{lemma}
\end{samepage}

\begin{proof}
Put $p_{ia}=|V_{ia}|^2$. Transpose the $i$th rows of $P_a,Y_a$ and divide each by $\sqrt{p_{ia}}$ to obtain columns $f_a,y_a$ of $2$ isometries $F,Y$. Indeed $f_a$ is a phase multiple of $\overline{v_a}$, and the $y_a$ have disjoint supports of sizes $Np_{ia}$. With $T=U^t$ and $Z=\operatorname{diag}(z_a)$ on these labels we have $TF=FZ$. Here $U$ is the actual flat unitary after the common scaling. Thus $\operatorname{rank}(F-Y)=r_i$. In particular the squared distances of the normalized rows
$$e_{ia}=\frac{\|(P_a-Y_a)(i,\cdot)\|_2^2}{p_{ia}}$$
sum to at most $4r_i$, since $F-Y$ has operator norm at most $2$.

The operator
$$B=FZF^*-YZY^*=(F-Y)ZF^*+YZ(F-Y)^*$$
has rank at most $2r_i$ and operator norm at most $2$. Its trace norm is therefore at most $4r_i$. Pairing with $T$ gives
$$\left|k_i-\operatorname{Tr}(Z^*Y^*TY)\right|=|\operatorname{Tr}(B^*T)|\le4r_i.$$
Flatness and Cauchy-Schwarz give $|y_a^*Ty_a|\le\|y_a\|_1^2/\sqrt N\le\sqrt N p_{ia}$, which proves the row estimate.

Apply the row estimate to the visible labels among $1,\ldots,b$. The restricted marked rows span the discrepancy rows, so that $r_i$ is at most the number of marks visible there. Summing over the rows gives
$$\sum_{a\le b}(h_a-\sqrt N)\le 4\sum_{\substack{a\le b\\a\in B_0}}h_a.$$
Weight the successive differences by the decreasing numbers $1/h_a$ and sum by parts. Since $|B_0|=r$, this gives the assertion.
\end{proof}

A related estimate controls an individual eigenvector. Let $Q$ project onto the orthogonal complement of the kernel of the map with columns $P_j-Y_j$ and put $t=\sqrt{Q_{jj}}$, $b=\sqrt{1-Q_{jj}}$. If $b\ge t$, the mass $\mu$ of $v_j$ on any $l$ sites satisfies
$$(b+t)\mu\le t+\frac{bl}{\sqrt N}.$$
Indeed $w=(I-Q)e_j/b$ has norm $1$, $w_j=b$ and $|w_k|\le t$ for $k\ne j$. Thus $\sum_k w_kP_k=\sum_k w_kY_k$ has entries of modulus at most $b/\sqrt N$. Test on the normalized restriction of $v_j$ to the sites when $\mu>0$. The absolute value of the quadratic form lies between $b\mu-t(1-\mu)$ by Bessel's inequality and $bl/\sqrt N$ by Cauchy-Schwarz.

\begin{samepage}
\begin{lemma}\label{lem:marked}
For the first $l$ labels let $b$ count the marks. We have
$$2vl-qv^2+(1-v)^2 b\le \varepsilon\frac qN+\sum_{\substack{j\le l\\j\in B_0}}\frac1{x_j^2}$$
for every $0\le v\le1$.
\end{lemma}
\end{samepage}

\begin{proof}
Let $E$ be the union of the squares $T_j^2$ of the marked labels among the first $l$, adding the $q$ active diagonal cells if $\varepsilon=1$. Outside $E$ each projection agrees with its mask since the marked differences span the rest. Each row $i$ meeting these $l$ labels has $i\in E_i=\{k:(i,k)\in E\}$. Indeed if $\varepsilon=0$ any visible label has a nonzero difference on this row. Equality there would force constant modulus on its support and $h_j=\sqrt N$. Thus a marked label meets the row.

Restrict the visible eigenvectors to $E_i$. They remain orthogonal, since outside $E_i$ $2$ nonzero coordinates at the same site would put $2$ masks on the same cell. Write $q_{ij}=\sum_{k\in E_i}p_{kj}>0$ for the mass of a visible vector there. Bessel's inequality at $i$ gives $\sum_j p_{ij}/q_{ij}\le1$ over the visible labels. Each marked label has $q_{ij}=1$ wherever visible. Thus after summing over rows the marked terms contribute $b$, leaving at most $q-b$ for the others.

For an unmarked label we can replace the unknown $q_{ij}$ by a common trial value $v$. Indeed, expanding $p_{ij}(q_{ij}-v)^2/q_{ij}\ge0$ gives $p_{ij}q_{ij}\ge2v p_{ij}-v^2p_{ij}/q_{ij}$. Sum over the unmarked labels, whose total mass is $l-b$. Keeping the marked terms exactly gives
$$b+2v(l-b)-v^2(q-b)\le\sum_{j\le l}\sum_{(i,k)\in E}|(P_j)_{ik}|^2
=\sum_{j\le l}\sum_{(i,k)\in E}|(Y_j)_{ik}|^2\le\frac{|E|}{N}.$$
The equality uses the equal Hilbert-Schmidt norms and agreement off $E$. Count the cells of the marked squares to conclude.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:asymptotic}\label{thm:tracefirst}
For any $M$ labels we have
$$M-d\ge\frac27\left[M-qG\left(\frac Mq\right)-3\varepsilon\frac qN\right],\qquad G(v)=\begin{cases}
v-3v^2 & 0\le v\le \frac1{12},\\
\frac1{24}\left[\frac32+\log(12v)\right]&\frac1{12}\le v\le1.
\end{cases}$$
In particular $d(N)\le16N/21+6/7$, with the additive term omitted at nonsquare orders.
\end{theorem}
\end{samepage}

\begin{proof}
Take $v=l/q$ and drop the marked term on the left in Lemma~\ref{lem:marked}. This bounds $l^2/q$. Summing by parts with decreasing weights $x_j^2$ gives
$$\sum_{j=1}^s\frac{2j-1}{q}x_j^2\le r+\varepsilon\frac qN.$$
The maximum of $x-6vx^2$ for $0\le x\le1$ is $1-6v$ up to $v=1/12$ and $1/(24v)$ thereafter. Its integral from zero to $v$ is $G(v)$. Integrate with $x=x_j$ over $[(j-1)/q,j/q]$ and sum. With Lemmas~\ref{lem:splitblock} and~\ref{lem:trace} this gives
$$M-\frac72 c+7r\le s\le 4r+3\left(r+\varepsilon\frac qN\right)+qG\left(\frac Mq\right).$$
Now $G(1)<1/6$ since $\log12<5/2$. Take $M=q=N$ and apply Lemma~\ref{lem:ordered-levels}.
\end{proof}

\subsection*{Keeping the marked terms}

The preceding proof discards the gain $(1-v)^2b$. It is largest when $v$ is small. We can retain it by allowing a weight depending on the support size.

The variable is $x=\sqrt N/|\operatorname{supp}v_j|$. A small support corresponds to a large $x$. We apply the estimate first to all columns with $x$ above a given threshold, and then integrate over the threshold. In this way a column contributes in proportion to $W(x)$, since $\int_0^x dW=W(x)$. The condition below ensures that the total contribution of each marked column stays within the estimate already obtained for its square of entries.

\begin{samepage}
\begin{lemma}\label{lem:weights}
Take $\lambda\ge1/4$, $a=1/(4\lambda)$ with $4+\lambda\le7(1-a/2)$. Let $W$ be continuous and piecewise smooth, equal to $x^2$ up to $a$ and satisfying $W'\ge2a$ thereafter. Put $v=1$ up to $a$, $v=2a/W'$ thereafter and $I=\int_a^1 dx/W'(x)$. Suppose that
$$\frac{W(x)}{x^2}-\int_0^x(1-v)^2\,dW\le1\qquad (0<x\le1).$$
Then
$$M-d\ge\frac27\left[M-\frac{q(\lambda a^2+aI)+\varepsilon\lambda W(1)\frac qN}{1-\frac a2}\right]$$
for the conditional deficit on the original list.
\end{lemma}
\end{samepage}

\begin{proof}
For $0\le u\le1$ take the labels with $x_j\ge u$ and use $v(u)$ in Lemma~\ref{lem:marked}. Integrate against $dW(u)$. Each mark contributes at most one by hypothesis, giving
$$\sum_{j=1}^s\int_0^{x_j}2v\,dW\le r+q(a^2+4a^2I)+\varepsilon W(1)\frac qN.$$
The function $x-\lambda\int_0^x2v\,dW$ equals $x-2\lambda x^2$ up to $a$ and stays constant at $a/2$ thereafter. Apply this bound $s$ times and use Lemma~\ref{lem:trace} to obtain
$$\left(1-\frac a2\right)s\le (4+\lambda)r+q(\lambda a^2+aI)+\varepsilon\lambda W(1)\frac qN.$$
The result follows by Lemma~\ref{lem:splitblock}.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:traceweighted}
For any $M$ labels we have
$$M-d\ge \frac27\left(M-\frac{15}{122}q\right)-\frac{3060593}{1967616}\varepsilon\frac qN.$$
In particular every commuting $C^1$ family of dimension $k$ in a fixed eigenbasis satisfies
$$k\le\frac{320}{427}N+\frac{3060593}{1967616}\varepsilon<\frac34N+\frac85\varepsilon,$$
where now $\varepsilon$ records the presence of a minimal column in this basis.
\end{theorem}
\end{samepage}

\begin{proof}
We first give a weight for Lemma~\ref{lem:weights}. The first term below alone satisfies the required inequality. The other terms use the gain from the marks to increase $W'$ and reduce $I$. Put
$$W(x)=x^2+\frac23 x(x-a)_+^3+\frac16(x-a)_+^4+\frac12 x^2(x-a)_+^4.$$
The hypothesis on $W(x)/x^2$ holds with equality up to $a$. Beyond $a$ the integrand $(1-v)^2W'(u)$ is $f(W'(u))$, where $f(y)=y-4a+4a^2/y$. Since $W'(u)\ge2u$ and $f$ is convex,
$$f(W'(u))\ge\frac{2(u-a)^2}{u}+ \left(1-\frac{a^2}{u^2}\right)(W'(u)-2u) \ge\frac{2(u-a)^2}{u}+2(u-a)^3 .$$
Indeed the derivative of the first extra term in $W$ is at least $2u(u-a)^2$. In the first fraction use $1/u\ge1/x+(x-u)/x^2$. Integration from $a$ to $x$ gives at least
$$\frac{2(x-a)^3}{3x}+\frac{(x-a)^4}{6x^2} +\frac{(x-a)^4}{2}=\frac{W(x)}{x^2}-1 .$$
Thus the hypothesis holds throughout.

Choose $\lambda=8/3$, giving $a=3/32$ and
$$\frac{4+\lambda}{1-\frac a2}=\frac{1280}{183}<7,\qquad W(1)=\frac{3060593}{1572864}.$$
If $I<1$, then $(\lambda a^2+aI)/(1-a/2)<15/122$. Substitution gives the stated deficit, and taking $M=q=N$ gives the dimension estimate by Lemma~\ref{lem:ordered-levels}.

We finish with an elementary verification of $I<1$. Set
$$u(x)=\frac{W'(x)}{2x}-1=(x-a)^2\left[1+\frac{2(x-a)}{3x}+x(x-a)+\frac{(x-a)^2}2\right].$$
This is increasing on $[a,1]$. On each of the $3$ intervals $[b,c]$ with successive endpoints $a,3/8,3/4,1$, put $l=u(b)$ and $h=u(c)$. From $(u-l)(h-u)\ge0$ we obtain
$$\frac1{W'(x)}\le\frac{1+l+h-u(x)}{2x(1+l)(1+h)}.$$
For clarity, write $u(x)=\sum_{j=-1}^4 u_jx^j$. The integral of the right side is
$$\frac{(1+l+h-u_0)\log\left(\frac cb\right)-\sum_{j\ne0} u_j\frac{c^j-b^j}{j}}{2(1+l)(1+h)}.$$
The logarithm coefficients are positive on all $3$ intervals. Using $\log2<0.6932$ and $\log(4/3)<0.2877$ gives respective upper bounds $0.677,0.262,0.060$, summing to $0.999$. Both logarithm bounds follow by substituting $t=1/3,1/7$ in
$$\log\frac{1+t}{1-t}\le 2\sum_{j=0}^5\frac{t^{2j+1}}{2j+1}+\frac{2t^{13}}{13(1-t^2)}.$$
The script \texttt{weighted.py} checks these rational comparisons and the final $2$ coefficients.
\end{proof}

For comparison, \texttt{prefix\_bound.py} and \texttt{leverage.py} test the same polynomial weight at $\lambda=7/4$ and $2$. The program \texttt{price.py} tests a piecewise quadratic alternative at $\lambda=2$. On a piece starting at $u\ge a$ with $W(x)=W(u)+b(x^2-u^2)$ and $b\ge1$, the derivative of the left side in Lemma~\ref{lem:weights}, multiplied by $x^3/2$, is
$$bu^2-W(u)-b x^2\left(x-\frac ab\right)^2.$$
It suffices to check nonpositivity at the left endpoint. These comparisons are independent of the proof above.

\begin{samepage}
\begin{corollary}\label{cor:36}
At order $36$ we have $21\le d(36)\le27$.
\end{corollary}
\end{samepage}

\begin{proof}
The symmetric construction of \cite{comm1} gives the lower bound. If the dimension were at least $28$, take a point of degree at least $28$ by Lemma~\ref{lem:ordered-levels}. Remove the $g$ minimal labels as in Lemma~\ref{lem:remove}. The $36-g$ remaining labels have deficit at most $8$. Apply Theorem~\ref{thm:traceweighted} to them with $\varepsilon=0$ and $q\le36$. This gives
$$28\ge36-g-\frac{540}{122},\qquad g\ge4,$$
where the second inequality uses the integrality of $g$.

Perform the first selection of the preceding section on these labels. At cost $u\le8$ it fixes $p\le2u$ labels. On some minimal square at most $\lfloor p/g\rfloor$ of the $5$ directions perpendicular to its minimal vector are missing from the span of the remaining restrictions. Indeed these missing spaces, extended by zero, are mutually orthogonal and lie in the span of the $p$ removed columns, since the minimal supports are disjoint.

The residual matrix vanishes on this square by Lemma~\ref{lem:remove}. Compression therefore gives affine equations of rank at least $5-\lfloor p/g\rfloor$ on the surviving phases, since independent restricted vectors give independent outer products. By the strict half property and Lemma~\ref{lem:ranktwice},
$$8-u\ge2\left(5-\left\lfloor\frac pg\right\rfloor\right),\qquad 2+u\le\frac{4u}{g}.$$
This contradicts $g\ge4$.
\end{proof}
\section{Opposite supports and conditional deficits}\label{sec:opposite}

\subsection*{Extreme matrices and their supports}

We first exclude a failure of the half bound on $9$ labels. The difficulty is that the $2$ extreme levels might each contain $3$ labels. We use a matching to locate a large class of proportional rows, then show that the $3$ intervening levels cannot fit between the $2$ extremes.

Here are the matrices to keep in mind. The largest terms of $U$ give a matrix $X=\sum_{a\in B} c_a v_av_a^*$ with $c_a\ne0$, and the largest terms of $(U^{-1})^*$ give another such matrix $Y$ from the smallest eigenvalues. The matrices have disjoint supports by the reciprocal identities. If $|B|=r$, then $X$ has rank $r$ and exactly $Nr$ nonzero entries. Thus a question about moving eigenvalues leads to a question about fitting $2$ low rank matrices into disjoint sets of entries.
\begin{samepage}
\begin{lemma}\label{lem:ranktwosplit}
Condition on the complement of $M>4$ nonminimal labels, and let $T$ be their set of active rows. In an ordered degeneration suppose that each row in $T$ sees at least one label strictly smaller than the fixed scale. Then a global leading pair above the fixed scale cannot meet every row of $T$. The assertion also holds with the ordering reversed.
\end{lemma}
\end{samepage}
\begin{proof}
Suppose the leading pair meets all $q=|T|$ sites. Since $q^2\ge MN>4N$, its matrix $X$ has $q^2-2N>q^2/2$ zeros in $T^2$. Group the rows of the $2$-column spectral frame by proportionality. By nonsingularity of the form, each row or column of $X$ vanishes on at most one class. Thus some class $C$ has size $n>q/2$. If $C^2$ were full, there would be at most $2n(q-n)\le q^2/2$ zeros. Hence $C^2$ vanishes and both strips between $C$ and $D=T\setminus C$ are full. Thus $n|D|\le N$ and $0<|D|<\sqrt N$.

The lowest level meeting $D$ lies below the fixed scale. All lower levels miss $D$, so reciprocity makes its leading inverse-adjoint combination zero on both strips. Being supported in $T^2$, it is block diagonal across $D$. Its range projection therefore has positive integral trace on $D$. By Lemma~\ref{lem:ordered-levels} at least $N$ cells of this level occur in rows of $D$, all in $D^2$ since the strips are already occupied. This contradicts $|D|^2<N$.
\end{proof}

A matching in $X$ is a choice of nonzero entries with no $2$ in the same row or column. A perfect matching uses every active row and column. For example, when it exists we can permute the columns to make the diagonal nonzero. We use this to bound the number of short rows.

\begin{samepage}
\begin{lemma}\label{lem:pivotmatch}
Let $X$ be an extreme matrix of rank $r$ meeting exactly $q$ sites. Let $b_i$ be its row degrees on these sites. For any matching $F$ of nonzero entries, with matched rows $I$, one has
$$\sum_{i\in I}\frac{1}{b_i}\le r.$$
Thus a perfect matching implies $q\le r\sqrt N$, with all $b_i=\sqrt N$ at equality.
\par\nopagebreak
In particular, suppose $X$ has rank $3$, meets at least $3\sqrt N$ sites and does not have a perfect matching. There is a proportionality class $A$ of spectral frame rows of size $a>\sqrt N$ with common degree $b<\sqrt N$. Put $B,B'$ for the common column neighbours of the rows in $A$ and row neighbours of the columns in $A$, respectively. They avoid $A$. The submatrix on rows outside $A\cup B'$ and columns outside $A\cup B$ within the active sites is full, and
$$ab\le N,\qquad 2ab+(q-a-b)^2\le3N$$
where $q$ is the number of active sites.
\end{lemma}
\end{samepage}
\begin{proof}
Order the columns uniformly at random. A matched row $i$ has probability $1/b_i$ of having its matched entry first among its nonzero entries. Keep the rows where this happens. Their first nonzero entries occur in distinct columns, so ordering the retained rows by these columns gives a triangular submatrix with nonzero diagonal. Thus at most $r$ rows are kept. Taking expectations gives the inequality. For a perfect matching use $q^2\le(\sum_i b_i)(\sum_i1/b_i)$ and $\sum_i b_i=Nr$.

In rank $3$, Hall's theorem \cite{hall} gives rows $R$ with neighbours $D$, $|D|<|R|$. Write $T$ for the active sites. The zero rectangle $R\times(T\setminus D)$ forces the $2$ frame ranks to sum to at most $3$ by nonsingularity of the diagonal form. One rank is one. Transposing if necessary, since $T\setminus D$ has neighbours in $T\setminus R$, we obtain a whole proportionality class $A$ of size $a$ and degree $b<a$. Row and column degrees agree, so $A^2$ vanishes and both strips to $B,B'$ are full. Projection trace gives $ab\le N$, hence $b<\sqrt N$.

If $T\setminus(A\cup B)$ is nonempty, the frame on $T\setminus B$ has rank exactly $2$. The rows of $A$ vanish against it, and it contains $A$ and another direction. Thus each row outside $A$ meets $T\setminus B$. Outside $A\cup B'$ it meets $T\setminus(A\cup B)$. Likewise every column of the stated submatrix is nonzero. Its rank is at most one by bordering with a row and column of $A$, a row of $B'$ and a column of $B$. Thus it is full. Counting gives the second inequality. If $s=\sqrt N-a\ge0$, $t=\sqrt N-b>0$, its left side is at least $3N+s^2+4st+t^2$, impossible.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:triplematching}
Fix the complementary phases of $9$ nonminimal labels and take an ordered degeneration with a leading triple above the fixed scale and an opposite triple below that scale, both meeting every active site. Suppose the level immediately following the leading triple is a singleton and is strictly above the fixed scale. Then at least one extreme lacks a perfect matching.
\end{corollary}
\end{samepage}
\begin{proof}
$2$ perfect matchings would give $q=3m$, $m=\sqrt N$, and all degrees $m$ by compression and Lemma~\ref{lem:pivotmatch}. In either extreme each row support has projection trace $1$, exhausted by the normalized conjugate row. Its frame vectors are therefore proportional. Each class has size at most $m$ by projection trace and every site occurs in a row support. Thus each extreme fills the rectangles of a permutation of $3$ classes of size $m$.

The partitions coincide up to relabelling. Indeed the $2$ permutations together take every occupied intersection of classes to an empty one by disjointness. The $3\times 3$ intersection table has at most $4$ positive entries. With all margins $m$, $2$ rows each exhaust one column, forcing the third.

Write $v$ for the next singleton column and $\sigma$ for the opposite permutation. The leading space is the orthogonal sum of $3$ lines on the classes. If $v_i\ne0$ in class $A$, the singleton level matrix vanishes on $\{i\}\times\sigma(A)$. By Lemma~\ref{lem:ordered-levels} it is a nonzero multiple of $vv^*$ plus a combination of leading projections. Thus $v|_{\sigma(A)}$ lies in the corresponding line, to which it is also orthogonal. The classes meeting $v$ are disjoint from their images, hence at most one. This contradicts nonminimality.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:ninehall}
Suppose $9$ nonminimal labels violate the conditional half bound. There is an ordered degeneration in which the $9$ labels, all strictly off the fixed scale, form $2$ extreme triples separated by $3$ singleton labels. Both triples meet every active site and every such site sees at least one singleton. At least one extreme has a proportionality class of more than $\sqrt N$ sites as in Lemma~\ref{lem:pivotmatch}.
\end{proposition}
\end{samepage}
\begin{proof}
Restore deleted minimal phases at one by Lemma~\ref{lem:remove}. Dropping any such phases from the conditioning field can only increase the degree. It is $5$ by Lemma~\ref{lem:paired}. By Corollary~\ref{cor:obstruction} we have the strict half property and each active row sees at least $5$ labels. $5$ would cost $2$ degrees there and at least $3$ on the remaining $4$. We choose a basis of $5$, designating $4$ as outer labels.

If a row sees exactly $6$ labels $G$, their degree is $4$ by the row bound and the conditional bound one on the remaining triple. Any $4$ in $G$ are independent, since fixing them precludes movement of the other $2$ in the row by Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair}. After fixing $G$ the other $3$ all move and have common support by the same exclusions. Every active row sees at least $3$ of $G$, hence at least $5$. Indeed $3$ or $4$ would give a cell between the rows with fixed modulus and several independent terms plus a constant, impossible by a mixed Laurent coefficient. Take any $4$ of $G$ as outer labels and one outside as fifth. A row missing $2$ or more labels misses the entire outside triple and sees all of $G$.

Otherwise all rows see at least $7$. If some row sees exactly $7$ labels $G$, they have degree $5$ and any $5$ are independent by the same $2$-label argument. Every active row sees at least $5$ of $G$, hence $6$ by the cell argument. Take $5$ of $G$ as basis. If all rows see at least $8$ take any basis.

In every case each row misses at most one outer label, and no outer label shares a proper support with another label. Indeed in the cases with $G$ its defining row separates $G$ from all other labels. Give the outer labels exponents $3,2,-1,-2$ and the fifth basis label exponent $1$. Every active row sees both signs. A leading pair has identical supports by exclusion of unique local extremes and misses a row by Lemma~\ref{lem:ranktwosplit}. It cannot contain the first basis label. If the pair lies strictly above it, a row missing the pair sees that first label by our construction. Another nonbasis label is then needed at or above its level to prevent a unique local maximum.

Thus each end requires at least $2$ nonbasis labels, with equality only for a triple containing the extreme basis label. This exhausts the $4$ available labels. Each triple meets every row, since a row missing $3$ sees all outer labels. Every row sees a singleton too, since $2$ singletons are outer labels. Now use $q^2\ge9N$ and Corollary~\ref{cor:triplematching} with Lemma~\ref{lem:pivotmatch}.
\end{proof}

\begin{samepage}
\begin{lemma}\label{lem:nestedHall}
Let $X,Y$ be opposite extreme triples on the same $q\ge3\sqrt N$ active sites with disjoint cell supports. Let $A$ be the large class for $X$ from Lemma~\ref{lem:pivotmatch}. Then the spectral frame of $Y$ restricted to $A$ has rank at least $2$.
\end{lemma}
\end{samepage}
\begin{proof}
Otherwise let $A_2\supseteq A$ be the complete proportionality class for $Y$, with size $a_2$ and degree $b_2$. As $a_2>\sqrt N$ and $a_2b_2\le N$, this class too has zero square. Use $B,B'$ as in Lemma~\ref{lem:pivotmatch} for $X$ and $B_2,B'_2$ for $Y$. We have $B\cap B_2=B'\cap B'_2=\emptyset$ by disjointness on the strips through $A$. The $2$ full complementary rectangles given by that lemma cannot intersect, so $q\le a_2+b+b_2$. Indeed if $q>a_2+b+b_2$, there is both a row and a column in common. In particular $d=q-a_2-b_2\le b<\sqrt N$.

The rectangle $B'_2\times B_2$ belongs to the full complementary rectangle of $X$, so vanishes for $Y$. The frame ranks there sum to at most $3$, so one equals one. Transpose if necessary to take it to be $B_2$. A conjugate row of $Y$ from $A_2$ gives a range vector supported exactly on $B_2$. Thus the projection trace on $B_2$ is exactly one, by its frame rank. Its total degree is $N$ and all degrees there are equal to $c=N/b_2\ge a_2>b_2$. The rows on $B_2$ are proportional, so if $B_2$ meets $B'_2$ then $B_2=B'_2$. In that case the square of $B_2$ vanishes. Removing its rows and columns leaves $3N-2N=N$ entries. But this remaining support lies in the square of size $d$, impossible.

Suppose instead that $B_2$ and $B'_2$ are disjoint. A unit range vector $u$ supported exactly on $B_2$ and one $w$ supported exactly on $B'_2$ are orthogonal. The common direction of the projections of the sites of $A_2$ is orthogonal to both, hence spans their orthogonal complement in the $3$-dimensional range. Every site outside $B_2\cup B'_2$ therefore belongs to $A_2$, so $q=a_2+2b_2$. The rows of $B_2$ avoid $A_2$ and have degree $c>b_2$, so at least one entry occurs on the square of $B_2$. This square is then full by proportionality. Every column of $B_2$ consequently has degree at least $a_2+b_2>2b_2$, whereas its row has degree at most $2b_2$. This contradiction completes the proof.
\end{proof}

\begin{samepage}
\begin{lemma}\label{lem:hallreduction}
In the setting of Lemma~\ref{lem:nestedHall}, one has $B=B'$ and $D=T\setminus(A\cup B)$ is a nonempty isolated block of $X$, with $|D|=\sqrt N$. The frame of $Y$ has rank $1$ on both $B,D$.
\end{lemma}
\end{samepage}
\begin{proof}
Put $D=T\setminus(A\cup B)$, $D'=T\setminus(A\cup B')$ and $d=|D|=|D'|$. By Lemma~\ref{lem:nestedHall} the frame of $Y$ on $A$ has rank at least $2$. Its rank on both $B$ and $B'$ is one by the $2$ vanishing strips. In particular $Y_{B',B}$ is full or zero.

First suppose $X_{B',B}$ vanishes. In this case the neighbour-set argument in the proof of Lemma~\ref{lem:nestedHall} applies to $X$ with the class $A$ itself. Indeed the vanishing rectangle for $X$ gives frame rank $1$ on at least one neighbour set. There too the disjoint alternative is impossible, so $B=B'$, and the trace calculation gives $d^2\ge N$. In fact $d^2=N$ since the square of $D$ is full.

Otherwise $Y_{B',B}=0$. The nonzero rows of $Y$ on $B'$ are confined to $D$ and its nonzero columns on $B$ to $D'$. Thus $d>0$. The zero rectangle $Y_{D',D}$ implies one of these $2$ site sets has frame rank $1$ in $Y$, say $D$ after transposition. Hence $Y_{B',D}$ is full. If $B'$ met $D$, all rows in $D$ would be proportional to that common row, so would have support exactly $D$. Equal row and column counts would isolate this full square of rank $1$, giving $d=\sqrt N$. But $Y_{D',D}=0$ would then force $D\cap D'=\emptyset$, hence $D\subset B'$ and $d\le b<\sqrt N$. We conclude $B'=B$.

In both cases $X_{D,D}$ is full, so the frame of $Y$ on $D$ has rank $1$. Its $2$ strips between $B$ and $D$ must both be full. Indeed each is full or zero, and if one is zero then both are zero by equal row and column counts and the vanishing strips between $A$ and $B$. This would isolate $B$ in $Y$, impossible since it carries a nonzero range vector but has projection trace at most $b^2/N<1$. Thus $X$ isolates $D$. Its full rank-one block on $D$ has projection trace $1$, giving $d=\sqrt N$.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:nineall}
For every $N$ the deficit in Lemma~\ref{lem:paired} satisfies
$$M-d\ \ge\ \min\left\{\left\lceil\frac{M}{2}\right\rceil,5\right\}.$$
In particular the conditional half bound holds through $10$ nonminimal labels.
\end{theorem}
\end{samepage}
\begin{proof}
By Lemma~\ref{lem:paired} and the tower rule it suffices to exclude $9$ labels of degree $5$. Take the triples $X,Y$ of Proposition~\ref{prop:ninehall}, reversing the order if necessary, and apply Lemma~\ref{lem:hallreduction}. Write $m=\sqrt N$, $a=|A|$, $b=|B|$, so $|D|=m$ and $a+b\ge2m$. If $Y$ filled $B^2$, the $2$ extremes would exhaust the rows of $B$ within $T$. Since all singletons are off the fixed scale, they cannot use cells outside $T^2$. The row counts would contradict the proposition. Thus $Y_{B,B}=0$ by proportionality.

In $Y$ each row and column on $B$ meets exactly $D$. The projection trace on $D$ is one by its frame rank and the existence of a range vector supported there. Hence the common degree on $D$ is $m$. Let $K,K'\subset A$ be the neighbours of its rows and columns within $A$, of size $m-b$ each. Put $H=A\setminus K$, $H'=A\setminus K'$.

Bordering with a row and column from each of $D,B$ gives $\operatorname{rank}Y_{A,A}\le1$, since the $2$ strips between $A,B$ vanish and the bordering block is invertible. Every row of $H'$ and column of $H$ is supported in $A$ and nonzero. Thus $Y$ fills $H'\times H$. These rows are proportional, so their total degree is at most $N$. Since $|H'|=|H|=a+b-m\ge m$, equality holds, $q=3m$ and the column bound likewise shows that this rectangle exhausts $Y_{A,A}$. The rows on $B\cup K'$ are proportional and supported on $D$. Their columns are proportional too by normality, so $K'=K$.

We now use the singleton levels in order from $X$. Since $q^2=9N$, the $9$ projections with their phases exhaust the squared Hilbert-Schmidt norm of the compression to $T$. The orthogonal frozen contribution thus vanishes there, also after applying any level functional.

We claim inductively that each singleton column $v$ vanishes on $D$ and restricts on $H$ to the line of the frame of $X$. Its level matrix on $T^2$ is a nonzero multiple of $vv^*$ plus a combination of projections from $X$ and preceding singletons. It vanishes on $H^2$ since $Y$ fills that square. The correction terms there are multiples of the projection onto the stated line by induction, proving the restriction on $H$.

The level matrix also vanishes on $D\times(B\cup K)$. Project on the left off the range of $X_{D,D}$. This kills every correction by isolation and induction, while $v|_D$ is already orthogonal to that range. Hence if $v|_D\ne0$, then $v$ vanishes on $B\cup K$. Orthogonality to the range of $X$ now forces $v|_H=0$, since its line is spanned by the restriction of a range vector vanishing on $D$. This confines $v$ to $D$, contrary to nonminimality. The induction contradicts visibility of a singleton at each site of $D$.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:elevenpattern}
Consider a set $J$ of $M\ge10$ nonminimal labels with complement fixed, with active sites $T$ and $q=|T|$. If each active row sees at least $7$ of them, $2$ opposite extreme triples strictly off the fixed scale cannot both meet every active site.
\par\nopagebreak
In particular suppose $11$ labels violate the conditional half bound and each active row misses at most one. Place a basis at the exponents $3,2,1,-1,-2,-3$. The $2$ extremes have sizes $3$ and $4$, in some order, and the $4$ intermediate labels occupy singleton levels.
\end{corollary}
\end{samepage}
\begin{proof}
Since $q^2\ge MN>9N$, a triple meeting all sites lacks a perfect matching by Lemma~\ref{lem:pivotmatch}. $2$ such triples yield the block of Lemma~\ref{lem:hallreduction}. At each active site $i$ we have $\sum_{a\in J}N|V_{ia}|^2\le q$, since the orthogonal frozen contribution already accounts for $(N-q)/N$ of the row norm squared outside $T$. If $Y$ fills $B^2$, the $2$ extreme degrees sum to $q$ on $B$, leaving at most $6$ visible labels. Otherwise $Y_{B,B}=0$ and the preceding proof up to $q=3\sqrt N$ uses only the $2$ triples, again impossible.

For $11$ labels the degree is $6$ by Theorem~\ref{thm:nineall}. Each row sees both signs and meets each extreme, of size at least $2$. Lemma~\ref{lem:ranktwosplit} excludes pairs. Each end uses at most one basis label, so the $5$ available nonbasis labels force sizes $3$ and $4$, leaving precisely the $4$ inner basis labels.
\end{proof}

\subsection*{Recovering a missing leading coefficient}

For $11$ labels we put several independent phases at the same scale. Instead of counting visible levels we count independent leading rows. A missing phase can still contribute if the visible limits determine it up to finitely many choices.

For example, suppose a row misses $z_a,z_b$. If another row involves $z_a$ and only phases already known, a diverging $z_a$ would be the sole largest term there. This is impossible for a nonminimal column. We first use this observation to bound the missing term, and then use the polynomial equations to show that only finitely many limiting values are possible. We can then repeat the argument for $z_b$.

\begin{samepage}
\begin{theorem}\label{thm:simultaneous}
Let $J$ consist of $M$ nonminimal spectral labels, with the complement fixed, and let $T$ be the set of active rows. Let $d$ be the conditional degree, and split some transcendence basis among the phases into $2$ sets $R,B$ whose sizes differ by at most one. Suppose each $i\in T$ misses at most one basis label of each color. For each color, say $R$, if $i$ misses a label of $R$, apply the following test.
\begin{itemize}
\item Start with all labels of $J$ missed by $i$, omitting those in $B$.
\item Whenever some physical row sees just one label in the current list, delete that label. Require that this procedure can delete the missed red basis label. It need not empty the list.
\end{itemize}
Apply the same test with $R$ and $B$ interchanged. Then
$$d\le\left\lfloor\frac{M}{2}\right\rfloor.$$
In particular this holds if every active row misses at most one label. For a row missing just $2$ labels, the tests are automatic if the $2$ labels have opposite colors or both lie outside the basis. If one lies outside the basis and the other belongs to it, distinct supports of the $2$ suffice.
\end{theorem}
\end{samepage}
\begin{proof}
The case $d\le1$ follows from Lemma~\ref{lem:paired}. Write $l=|R|$, $m=|B|$ and let $F$ be the algebraically closed field fixing the complement. We allow arbitrary positive $l,m$ until the last step. Restore deleted minimal phases at one. Use embeddings as in Lemma~\ref{lem:ordered-levels} with constants $c_a$ algebraically independent over $F$ and
$$z_a(n)=nc_a\quad(a\in R),\qquad z_a(n)=(nc_a)^{-1}\quad(a\in B).$$
Include $n,1,1/n$ among the reference scales. Write $U_n$ for the resulting matrices. After passing to a subsequence let $P,E$ consist of the labels and cells for which $z_a(n)/n,(U_n)_{ij}/n$ have nonzero or infinite limit. Define $Q,G$ similarly using $1/(nz_a(n)),(U_n^{-1})_{ji}/n$. These opposite cuts are disjoint by reciprocity and have the usual row and column counts. All their cells lie in $T^2$.

For the positive cut let
$$W=\left\{x\in\mathbb C^P:\sum_{a\in P}x_a P_a\text{ vanishes off }E\right\}.$$
This space is defined over $F$ and projects onto all red coordinates. Indeed $(z_a(n)/n)_{a\in P}$ satisfies its defining equations up to errors tending to zero, since all omitted terms tend to zero after division by $n$. A fixed linear right inverse on the image corrects the errors by $o(1)$. The projected space is a closed linear subspace, so it contains the limit $(c_a)_{a\in R}$. Any proper subspace defined over $F$ would impose a nonzero linear relation over $F$ on these constants. This proves surjectivity.

We record why the deletion test recovers missing limits. In any sequence of complex solutions of the reciprocal equations with fixed complement, let $t\to0$. If $tz_b$ stays bounded on all labels visible at $i$ and all blue labels, it stays bounded on each deleted label. Otherwise the first exception, along a subsequence, is the unique largest term in its witnessing row by a diverging factor. The row count then gives $N|V_{ja}|^2=|\operatorname{supp}v_a|$ there, impossible by Lemma~\ref{lem:minimal-column}.

Moreover, given finite limits on the visible and blue lists after rescaling, every limiting value of a rescaled deleted coordinate is algebraic over the field generated by these limits over $F$. Indeed take the closure of
$$\left\{(t,(tz_b)_{b\in D}):t\ne0,\ z\text{ solves the reciprocal equations with fixed complement}\right\},$$
where $D$ consists of the visible, blue and deleted labels. The set is constructible over $F$ by elimination. Its complex and Zariski closures agree, by decomposition into locally closed sets and Euclidean density of nonempty Zariski open sets in irreducible complex varieties. In the slice $t=0$ fix the visible and blue limits. Projection to any deleted coordinate gives a constructible subset of the line over their field. If infinite it is cofinite. Approximating slice points with that coordinate tending to infinity by actual solutions would contradict boundedness. Thus this set is finite, proving algebraicity.

Let $H$ be the labels in $P$ seen at $i$. We claim that $\dim W_H\ge l$ for the projection onto $H$. This is clear if all red labels occur. Otherwise, if the dimension were smaller, projection onto the $l-1$ visible red labels would be an isomorphism. By the $o(1)$ approximation, all visible limits at $t=1/n$ are now finite and in the field of these $l-1$ red constants. The blue limits vanish. The rescaled deleted labels have finite limits along a subsequence, so the missing red constant would be algebraic over the others, a contradiction.

The conjugate transposes of the rows at $i$ obtained from $W$ span a space of dimension $\dim W_H$, since $V_{ia}\ne0$ on $H$. They lie in the spectral space of $P$ and are supported on the neighbours in $E$. Projection trace and the same argument for column $i$ of the inverse give
$$l\le\sum_{j:(i,j)\in E}\sum_{a\in P}|V_{ja}|^2,\qquad m\le\sum_{j:(i,j)\in G}\sum_{a\in Q}|V_{ja}|^2.$$
For arbitrary positive $l,m$ the numerical argument of Proposition~\ref{prop:commonconditional} now gives
$$|P|+|Q|\ge l+m+2\min(l,m)+2\,\mathbf{1}_{\{l\ne m\}}.$$
For the balanced split this gives $M\ge |P|+|Q|\ge 2d$.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:skipone}
A simultaneous eigenbasis with at most one zero in each row gives the affine ceiling $A(N)$. If there are no minimal columns the upper bound is $\lfloor N/2\rfloor$. Any violation on $11$ nonminimal labels must have an active row seeing at most $9$. In particular the opposite ranks $3$ and $4$ in Corollary~\ref{cor:elevenpattern} cannot occur under its single-omission hypothesis.
\end{corollary}
\end{samepage}
\begin{proof}
For the dimension bound take a spectral point as in Lemma~\ref{lem:ordered-levels} and apply the theorem after removing the $g$ minimal columns by Lemma~\ref{lem:remove}. The resulting upper bound $g+\lfloor(N-g)/2\rfloor$ suffices by Lemma~\ref{lem:minimal-column}. The last assertions follow by applying the theorem to the $11$ labels themselves.
\end{proof}

\subsection*{2 omissions on 11 labels}

\begin{samepage}
\begin{proposition}\label{prop:twomissing}
If $11$ nonminimal labels violate the conditional half bound and each active row sees at least $9$, there are at least $2$ disjoint pairs of labels with identical proper supports within each pair. Moreover the union of all such pairs is algebraically dependent over the field fixing the complement of the $11$.
\end{proposition}
\end{samepage}
\begin{proof}
Write $J$ for the $11$ labels. Their degree is $6$ by Theorem~\ref{thm:nineall}. Repeated proper supports give disjoint pairs, since no row misses $3$ labels. If their union is independent, extend it to a basis. Use the scales of Theorem~\ref{thm:simultaneous} with $3$ labels of each color, splitting every pair. Each extreme has at least $3$ labels. Indeed every active row sees both signs, excluding a full pair by Lemma~\ref{lem:ranktwosplit}. Any other extreme pair would have identical proper supports by local uniqueness, yet its members have opposite colors. A singleton is likewise impossible.

Suppose along a subsequence some phase grows faster than $n$. The highest group uses at least $3$ of the $5$ nonbasis labels. Hence all reciprocal phases are $O(n)$, since otherwise $3$ more nonbasis labels would be needed. We vary one blue constant to make its label smaller than both other blue labels, keeping the highest group above the red scale.

Choose a highest label $h$ and put $s=1/z_h$. For complex solutions with fixed complement and $t\ne0$ take the closure of the graph in the coordinates
$$t,\quad s,\quad \frac st,\quad (sz_a)_{a\in J},\quad \left(\frac t{z_a}\right)_{a\in J},\quad (tz_a)_{a\in R}.$$
At the limit for $t=1/n$ the first $3$ coordinates vanish, $(sz_a)$ is supported exactly on the highest group, and $t/z_a$ vanishes there. The red and blue lists in their respective scales equal the chosen constants. Impose these zero and support conditions, and fix all but one of the $6$ constants. The free blue coordinate still ranges over a cofinite set by constructibility, since its original value is transcendental over the fixed data.

Let this coordinate tend to infinity in modulus and approximate each slice point by actual graph points as in Theorem~\ref{thm:simultaneous}, with errors tending to zero. Since $sz_h=1$ and $s/t\to0$, the new highest level stays above the red scale and inside the original highest group. The lowest level can contain only the varied blue label and at most $2$ nonbasis labels outside that group. After passing to a subsequence both colors still have their prescribed signs. Each extreme again has size at least $3$. The original highest group must therefore have size exactly $3$, leaving at most $2$ nonbasis labels for the opposite end. Hence both new extremes are triples, each meeting every site, contrary to Corollary~\ref{cor:elevenpattern}.

By reversal, both phases and reciprocals are thus $O(n)$ in the original construction. At any row all missed labels apart from blue ones are deletable, since $2$ with distinct supports can be separated by a row, and a repeated pair includes a blue label. The finite-limit argument of Theorem~\ref{thm:simultaneous} now works even with $2$ missing red labels. The visible limits generate a field over which all $3$ red constants are algebraic. Since the visible limits lie in $W_H$ with zeros elsewhere, $\dim W_H\ge3$. The reciprocal argument gives the other $3$ dimensions. The $2$ trace bounds imply $11\ge12$. This proves dependence, and one pair alone is independent by Corollary~\ref{cor:obstruction}.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:elevendense}
Suppose each active row meets at least $9$ of $11$ nonminimal labels. Their conditional transcendence degree is at most $5$.
\end{theorem}
\end{samepage}
\begin{proof}
Suppose the degree is $6$, the largest possibility by Theorem~\ref{thm:nineall}. Join the $2$ missed labels of each row with $2$ omissions. Repeated proper supports give isolated edges, called paired. By Proposition~\ref{prop:twomissing} at least $2$ edges are paired and the union of the paired edges is dependent.

Discard any $2$ disjoint edges. The $7$ remaining labels $C$ have degree $6$. Indeed after fixing $C$, the row missing either edge sees only the other among the $4$ discarded labels, which therefore cannot move by Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair} and pairwise independence before conditioning.

Any $6$ of $C$ are independent. Otherwise the seventh is transcendental over them. The cell between the $2$ rows is an affine form in $C$ with every variable coefficient nonzero. Its fixed modulus forces the affine form on the first $6$ to vanish by taking the Laurent coefficient of the seventh. Those $6$ have degree $5$, hence any $5$ are independent by this linear relation. Solving for the sixth and imposing unit modulus gives a nonzero mixed Laurent coefficient, impossible.

We can now choose $6$ independent labels, $3$ of each color, with no monochromatic edge and each paired edge either split or avoided. This suffices for Theorem~\ref{thm:simultaneous}.

With $5$ or $4$ paired edges discard $2$ and take the other pairs, filling any $2$ vacancies with single labels of opposite colors. With $3$ pairs, if $2$ single labels form an edge, discard it and one pair and proceed as before. Otherwise discard $2$ pairs and take the remaining pair and $4$ single labels.

With $2$ pairs the $7$ single labels cannot contain disjoint edges, since discarding them would make the $4$ paired labels independent. Thus the remaining edges lie in a star or triangle. Indeed an edge avoiding the common vertex of $2$ intersecting edges must join their other endpoints and forces a triangle. Discard both pairs and omit the star center or a vertex of the triangle, or any vertex if there are no edges. At most one edge remains among the $6$ chosen labels, so the coloring exists.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:eightmiss}
In any violation on $11$ labels, a row seeing exactly $8$ forces $N=4m^2$ for an integer $m$, and the $3$ missed columns have the common support and sign structure of Proposition~\ref{prop:geom-triple}.
\end{corollary}
\end{samepage}
\begin{proof}
Let $A$ be the $8$ visible labels. If they have degree $6$, any $6$ are independent since fixing them precludes movement of the last $2$ by Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair}. Each active row sees at least $5$ labels by Corollary~\ref{cor:obstruction}, hence at least $2$ of $A$ and therefore at least $7$. Indeed $2$ to $6$ give a nonzero mixed Laurent coefficient in the squared modulus of the cell between the rows. Color $6$ of $A$ evenly. The defining row of $A$ deletes any missed basis label in one step, contradicting Theorem~\ref{thm:simultaneous}.

Thus $A$ has degree at most $5$. After fixing $A$ all $3$ others must move, since $1$ or $2$ cannot. Apply Proposition~\ref{prop:geom-triple}.
\end{proof}

\subsection*{A neutral scale and the remaining supports}

We can also leave some basis phases at the fixed scale. This lets us use just $5$ independent labels in a row of smaller support.

\begin{samepage}
\begin{lemma}\label{neutral}
Let $J$ have $M$ residual labels, with the complement fixed over $F$, and let $A$ be precisely the labels of $J$ seen in one row. Suppose every active row misses at most one member of $A$. Select $l+m$ independent phases in $A$, with $l,m\ge1$. If $s$ further phases extend the selection to a transcendence basis of $J$, then
$$M-s\ge l+m+2\min(l,m)+2\,\mathbf{1}_{\{l\ne m\}}.$$
When $l=m$, either $M-s\ge4l+2$ or $s=0$, $M=4l$ and $q^2=4Nl$, where $q$ counts the active rows.
\end{lemma}
\end{samepage}
\begin{proof}
Fix the $s$ extra basis phases, then use the $2$ cuts of Theorem~\ref{thm:simultaneous} with $l$ red and $m$ blue labels. All active sites remain active. Each misses at most one label of $A$, and the defining row of $A$ deletes it immediately, regardless of omissions outside $A$. Thus the $2$ visible dimensions are at least $l,m$. The inequality for arbitrary sizes in that proof applies, with $|P|+|Q|\le M-s$.

For $l=m$ and $M-s\le4l+1$, Proposition~\ref{prop:sharpbalance} up to its final compression uses only these trace bounds, the row and column counts, disjointness and $|P|+|Q|\le4l+1$. Thus $q^2=4Nl$. The original compression contains all $M$ orthonormal eigenvectors, so $4l+s\le M\le q^2/N=4l$.
\end{proof}

\begin{samepage}
\begin{lemma}\label{smallsix}
For $5$ or $6$ residual labels pairwise independent over the original field $K$, the conditional degree after fixing the other labels is at most $1$ or $2$, respectively.
\end{lemma}
\end{samepage}
\begin{proof}
Suppose first that $5$ labels have degree at least $2$. All move by Proposition~\ref{prop:conditional-four}. Each active row sees at least $3$ by Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair}. $3$ have degree at most one in that row and fixing them leaves no movement on the other $2$. Thus each row sees at least $4$.

$6$ labels of degree at least $3$ likewise all move by the preceding case. Seeing $3$ gives at most one degree there and one on the remaining $3$ by Lemma~\ref{lem:paired}. Seeing $4$ gives at most $2$ there and none on the remaining pair. Hence each row sees at least $5$.

In either case take $A$ from a row of minimum visibility. Its degree is the full degree, respectively $2$ or $3$ by Lemma~\ref{lem:paired}, since at most one label remains. Apply Lemma~\ref{neutral} with $s=0$. The split $1,1$ excludes $5$ and the split $1,2$ requires at least $7$.
\end{proof}

\begin{samepage}
\begin{lemma}\label{modulusrow}
Let $k\ge4$ phases have degree $k-1$ over an algebraically closed conjugation-stable field $F\subset\mathbb C$. If $2$ affine forms over $F$ in them with every variable coefficient nonzero have prescribed positive squared moduli in $F$, the entire affine forms are proportional.
\end{lemma}
\end{samepage}
\begin{proof}
Normalize the forms to modulus $1$ and multiply both by an indeterminate $y$, extending conjugation by $\bar y=1/y$. The $k+1$ coordinates $y,yz_1,\ldots,yz_k$ have degree $k$, and each resulting linear form uses at least $4$ of them. Thus the irreducible case of the Laurent polynomial calculation in Lemma~\ref{lem:costoneinternal} applies. Both modulus equations generate the same height-one prime ideal. Their exponent widths give identical active sets, including the presence or absence of $y$, and comparison of the mixed coefficients gives proportionality as there. Moreover every proper subset of the original phases is independent. A relation omitting one phase would homogenize to a nonzero Laurent polynomial of width zero in that variable. This is impossible since the generator has width $2$ there and widths add under multiplication.
\end{proof}

\begin{samepage}
\begin{theorem}\label{elevenall}
For any number $M$ of residual labels in any order, with conditional degree $d$ over the field fixing the remaining labels,
$$M-d\ge\min\left\{\left\lceil\frac{M}{2}\right\rceil,6\right\}.$$
In particular the conditional half bound holds through $12$ labels.
\end{theorem}
\end{samepage}
\begin{proof}
By Theorem~\ref{thm:nineall} and the tower rule we need only exclude $11$ labels $J$ of degree $6$. They are pairwise independent and each active row sees at least $5$ by Corollary~\ref{cor:obstruction}. $5$ or $6$ visible labels give at most $3$ or $4$ degrees by Lemma~\ref{lem:remove}, with at most $2$ or one remaining by Lemma~\ref{smallsix}. $9$ or more in every row are excluded by Theorem~\ref{thm:elevendense}.

Suppose a row sees exactly $7$ labels $A$. They have degree $5$ by Lemma~\ref{lem:remove} and Proposition~\ref{prop:conditional-four}. Any $5$ are independent since the last $2$ cannot move after fixing them. Each active row sees at least $3$ of $A$, hence $6$ by the mixed Laurent coefficient in the cell between the rows. As before we can restore minimal phases at one on deleted squares. Lemma~\ref{neutral} with $l=2,m=3,s=1$ gives $10\ge11$, impossible.

For a row seeing $8$ labels $A$ the remaining triple $B$ has common support $T$ of size $2\sqrt N$ by Corollary~\ref{cor:eightmiss}. The degree of $A$ is $5$ by its proof and Lemma~\ref{lem:paired}. Every active row outside $T$ sees exactly $A$. If every row in $T$ misses at most one of $A$, the same neutral argument applies.

Otherwise let a row $v$ in $T$ miss $C\subset A$ of size $2$ or $3$ and see $D=A\setminus C$, $k=|D|$. Fixing $D$ leaves degree at most $|C|-2$ on $C$ by the $2$-label exclusion or the row bound in a row seeing just $A$. Then $B$ contributes at most one. Thus $D$ has degree at least $6-(|C|-2)-1=k-1$. Each cell between $v$ and an active row outside $T$ has fixed modulus and precisely the variable terms of $D$, forcing equality.

By Lemma~\ref{modulusrow} these affine forms are proportional. Dividing by the nonzero factors from row $v$ shows that the $D$ columns restricted outside $T$ have rank at most one. So do their images under the original flat unitary, by the eigenvector property. The $2$ restriction kernels intersect in dimension at least $k-2$. On this intersection and the $3$ orthogonal $B$ columns the compression to $T$ is isometric. Its squared Hilbert-Schmidt norm would be at least $k+1$, whereas $|T|^2/N=4$.
\end{proof}

\begin{samepage}
\begin{corollary}
If at most $12$ residual columns have integral weights in every row, the conditional half bound holds on every subset. Any inclusion-minimal failure in general has odd size at least $13$.
\end{corollary}
\end{samepage}
\begin{proof}
Apply Lemma~\ref{lem:strictintegral} to a minimal failure, and observe that fixing one coordinate costs at most one degree.
\end{proof}

The conditional estimate gives a second proof of Theorem~\ref{thm:sixteen}. It uses the product estimate of Lemma~\ref{lem:row-product} but requires no separate analysis of order $16$.

\begin{samepage}
\begin{corollary}\label{cor:through}
We have $d(N)\le A(N)$ for $N\le12$ and $d(N)\le N-6$ for $N\ge11$.
\end{corollary}
\end{samepage}
\begin{proof}
Apply Theorem~\ref{elevenall} to the $N-g$ residual columns. By Lemmas~\ref{lem:minimal-column} and~\ref{lem:remove},
$$d(N)\le \max\left\{\left\lfloor\frac{N+g}{2}\right\rfloor,N-6\right\}\le\max\{A(N),N-6\}$$
using a basis of a family of maximal dimension. For $N\le12$ the first term suffices. For $N\ge11$ we have $A(N)\le N-6$, since the first square in this range is $16$.
\end{proof}

\section{The conditional half bound for 13 phases}\label{sec:thirteen}

We now reach the first open case. With $13$ phases a counterexample has degree $7$, and the least number of labels seen in an active row will turn out to be either $6$ or $10$. Both possibilities force a square order. We first treat dense rows by the $2$ scales of Theorem~\ref{thm:simultaneous}. For sparser rows the useful information comes from the cells joining $2$ different rows.

Throughout, $F$ is the algebraically closed conjugation-stable field fixing the exterior, $T_a=\operatorname{supp}v_a$, and $q$ counts active sites, so $q^2\ge MN$ for $M$ labels. A violation means failure of the conditional half bound. For a minimal violation we repeatedly use Corollary~\ref{cor:obstruction}. Every nonempty subset has degree strictly above half its size over $F$. After further conditioning a row cannot see just $1$ or $2$ moving labels by Lemmas~\ref{lem:remove} and~\ref{lem:geom-pair}. In particular a row of size $r$ and degree $r-2$ has any $r-2$ labels independent. We restore the minimal phases at one whenever using the modulus of a cell.

\subsection*{2 omissions}

Call $2$ labels paired if they have the same proper support on the active sites. With at most $2$ omissions in each row, these pairs are disjoint.

We can read the pairs directly from the zero pattern of $V$. Join $a$ to $b$ when some active row is zero in columns $a,b$. If the $2$ columns have the same proper support, every zero of one is a zero of the other, so this edge stands alone. The extra assumption on the colors below lets us recover a missing phase from one of the other rows whenever just one of these $2$ columns has been selected.

\begin{samepage}
\begin{lemma}\label{lem:oneextra}
Suppose $4l+1$ nonminimal labels, $l\ge2$, have conditional degree $2l+1$, with at most $2$ omissions per active row. Color a basis with $l$ red and $l+1$ blue labels, giving every paired red label a blue mate and making no pair entirely blue. Then some row misses $2$ red labels $a,b$ with $|T_a^2\cup T_b^2|\le(2l+1)N$.
\end{lemma}
\end{samepage}
\begin{proof}
Use the cuts $P,Q$ and cells $E,G$ of Theorem~\ref{thm:simultaneous}. On either side with $k$ selected labels each visible projection has dimension at least $k-1$. Indeed only a double omission of that color needs proof. The $2$ supports differ. If all phases divided by the scale $n$ stay bounded, the dimension is even at least $k$. Fix the visible limits in the zero slice. The omitted labels are successively deletable, starting at a site separating them. Thus each has only finitely many possible limits, since an infinite constructible image would allow unbounded values, contradicting deletion by approximation. The visible degree is therefore at least $k$. In the unbounded case normalization at the highest scale gives an extra vector vanishing on all selected labels, necessarily visible. This proves the bound, using reciprocal phases on the blue side.

A single red omission costs nothing by Theorem~\ref{thm:simultaneous}, since a second omission either has different support or is its blue mate. The visible dimensions are thus at least $l-1,l$ for red and blue. By Proposition~\ref{prop:sharpbalance} some red dimension drops to $l-1$. This requires $2$ missing red labels and the extra vector above. The full space has dimension at least $l+1$, so the kernel of projection contains the entire missed coordinate plane. Thus $E$ contains both support squares.

By Proposition~\ref{prop:commonconditional} both integer losses $|P|-(l-1),|Q|-l$ are at least $l$, since for unequal minimum counts they strictly exceed $l-1$. Hence $|Q|\ge2l$ and $|E|=N|P|\le(2l+1)N$.
\end{proof}

This leaves little freedom in choosing the red labels.

\begin{samepage}
\begin{corollary}\label{cor:twoolarge}
With $4l+1$ nonminimal labels, $l\ge2$, at most $2$ omissions per active row and no repeated proper supports, the degree is at most $2l$ if $l-1$ independent labels have support size above $\sqrt{(2l+1)N}$.
\end{corollary}
\end{samepage}
\begin{proof}
Otherwise complete these labels to a basis. Color them and one more red, take $l+1$ blue and keep the remaining basis values fixed. Lemma~\ref{lem:oneextra} still applies, since its projection and cell counts use only the selected phases and the upper bound $4l+1$ on the total size.
\end{proof}

At $13$ labels an averaging argument handles repetitions too.

\begin{samepage}
\begin{theorem}\label{thm:thirteendense}
In every order, $13$ nonminimal labels have conditional degree at most $6$ if every active row meets at least $11$ of them.
\end{theorem}
\end{samepage}
\begin{proof}
A violation is minimal of degree $7$ by Theorem~\ref{elevenall}. Draw an edge for each $2$-element missed set. The $p\le6$ pairs are isolated edges. Call all other labels singles. Deleting any edge or $2$ disjoint edges preserves degree. Indeed on fixing the rest a row missing one edge sees just the other among these $4$, so neither of its labels can move. A lone edge cannot move either.

For $p=0$ count the zeros of the $q$ by $13$ matrix of active rows. Each row has at most $2$ zeros, while a column of support at most $\sqrt{7N}$ has at least $q(1-\sqrt{7/13})$, since $q^2\ge13N$. Thus at most $7$ columns have such a small support. Apply Corollary~\ref{cor:twoolarge} to $2$ of the others.

If $3$ pairs are jointly independent, split them between the colors and complete by one blue label. No $2$ reds can be missed together, contradicting Lemma~\ref{lem:oneextra}. If $2$ pairs are independent but no $3$, each further pair adds at most one degree. Some single adds a degree, since otherwise deleting up to $2$ further pairs leaves degree at most $4+\max(0,p-4)\le6$. Split the first $2$ pairs, take this single red and complete by blue. No full blue pair is possible by hypothesis, giving the same contradiction.

Otherwise fix a pair $L$ and split it. Over $L$ the singles have degree at least $5-\max(0,p-3)$ by deleting up to $2$ other pairs, each contributing at most one. Hence $p\le5$. Any $2$ singles independent over $L$ can be taken red in an arbitrary completion by blue. They must therefore form an edge with union of support squares of size at most $7N$.

For $p=5$ deleting this edge and another pair leaves degree at most $2+3+1=6$. For $p=4$ the $5$ singles have degree at least $4$ over $L$. If $2$ were dependent, $2$ among the other $3$ would be independent and form an edge. Delete that edge and a pair other than $L$, leaving degree at most $2+2+2=6$. For $p\le3$ choose $5$ independent singles over $L$.

Thus among $5$ singles every pair satisfies the union bound. Retain any $3$ visible at each site. For $2$ independent uniform sites the number $C$ retained at both lies between $1$ and $3$ with $E(C)\ge9/5$ by Cauchy-Schwarz. At least
$$10-\binom{5-C}{2}\ge4+\frac52(C-1)$$
of the $10$ unions cover this ordered pair of sites. Their sizes sum to at least $6q^2\ge78N$, exceeding $70N$.
\end{proof}

Without repetitions there is no restriction on the number of phases.

\begin{samepage}
\begin{theorem}\label{thm:twogeneral}
For any number of nonminimal labels the conditional half bound holds with at most $2$ omissions per active row and no repeated proper support. Thus a simultaneous eigenbasis with at most $2$ zeros per row gives the affine ceiling if no $2$ columns have the same proper support.
\end{theorem}
\end{samepage}
\begin{proof}
Both hypotheses persist on a minimal violation. Its size $M\ge13$ is odd and its degree $(M+1)/2$ by fixing one label. For $M=4l+1$, at most $7$ supports have size at most $\sqrt{(2l+1)N}$ by the same omission count. The other $\ge4l-6$ labels have degree at least $2l-2$, contradicting Corollary~\ref{cor:twoolarge}.

For $M=4l-1$ select $l$ of each color in a basis. By the proof of Lemma~\ref{lem:oneextra} both visible dimensions are at least $l-1$. Some color attains $l-1$ by Proposition~\ref{prop:commonconditional}, putting $2$ support squares in its cut. Both cannot do so, since the opposite pairs would have disjoint unions of supports, forcing each site to see both members of just one pair, a repetition. Thus the other dimension is everywhere at least $l$ and the same integer losses give a monochromatic pair with
$$|T_a^2\cup T_b^2|\le(2l-1)N<\frac{q^2}{2}.$$
Thus both supports are short, of size below $q/\sqrt2$.

Counting omissions shows that at most $6$ supports are short. If the others had degree at least $2l-2$, we could choose a basis with at most one short label per color. Thus by strict half there are exactly $6$ short labels and the others have degree $2l-3$. Over the latter the $6$ have degree $3$, with at most one constant since adjoining any $2$ raises the degree. They contain at least $5$ independent pairs. Indeed take a basis of $3$, then each of at least $2$ further moving labels is independent of some basis member.

For any $2$ short supports of relative sizes $x,y$, the $4$ other short labels already cost more than $4q(1-1/\sqrt2)$ omissions, so $x+y>4(1-1/\sqrt2)>7/6$. If the union bound holds, $|T_a\cap T_b|^2/q^2>x^2+y^2-1/2$. Thus the fraction of sites missing both exceeds
$$1-x-y+\sqrt{\frac{(x+y)^2-1}{2}}>\frac14,$$
by monotonicity on $[7/6,\sqrt2]$. At most $3$ pairs qualify, since their missed sets are disjoint. Choose an independent pair failing the bound, extend to $3$ independent short labels and add a basis of the others. Color the chosen pair alike and the third oppositely, a contradiction. Removing minimal labels by Lemma~\ref{lem:remove} gives the assertion for eigenbases.
\end{proof}

\subsection*{Rows seeing 5 labels}

The next rank calculation turns a local shortage of parameters into a support estimate. We often use the following compression count. Suppose $b$ spectral columns are supported on $T$ and $a$ others have rank at most $h$ off $T$. Their images under $U$ also have rank at most $h$ there. Intersecting the $2$ kernels gives $a-2h$ further directions on which compression to $T$ is isometric, so
$$\frac{|T|^2}{N}\ge b+a-2h,$$
where the left hand side is the squared Hilbert-Schmidt norm of the compression.

\begin{samepage}
\begin{lemma}\label{lem:fivevisible}
In a conditioned set of nonminimal labels let $G$ consist of $5$ labels of degree $3$, any $3$ independent. Suppose every active row sees at least $4$ of $G$. On the nonempty set $D$ of active rows seeing only labels from $G$, assume all $5$ occur. Then their columns have rank $1$ on $D$.
\end{lemma}
\end{samepage}
\begin{proof}
Choose one red and $2$ blue in $G$, extending by neutral basis labels. In each row $i\in D$ the cuts of Lemma~\ref{neutral} have projected dimensions at least $1$ and $2$. Thus $P\cap G$ has at least $2$ labels by local nonuniqueness of the maximum, and $Q\cap G$ at least $3$. Indeed with only $2$ blue-side labels the projected space contains both coordinate vectors, so their $2$ columns are supported on the blue neighbours of $i$. They meet every active site, leaving no red neighbours.

Hence $P\cap G=\{a,b\}$ and the other $3$ columns have rank at most one on the red neighbours $E_i$, where $2$ independent combinations vanish. Now $E_i$ supports the leading row
$$\lambda V_{ia}v_a^*+\mu V_{ib}v_b^*$$
with fixed nonzero $\lambda,\mu$, since the $2$ phases must tie. Independent restrictions of $2$ rows $i,j\in D$ to $a,b$ would make $E_i\cup E_j$ cover all active sites, leaving rank at most $2$ for $3$ orthonormal columns. Hence $a,b$ are proportional on $D$. Every red choice needs a partner even after any $2$ others are taken blue. Every proportionality class thus has size at least $4$, proving the claim.
\end{proof}

We apply this first to $8$ labels, then to $7$.

\begin{samepage}
\begin{proposition}\label{prop:eightstrong}
$8$ residual labels pairwise independent over the original field have conditional degree at most $3$ unless the size $q$ of their combined support satisfies $q^2=8N$.
\end{proposition}
\end{samepage}
\begin{proof}
Suppose the degree is $4$, the maximum by Lemma~\ref{lem:paired}. Any pair remains independent since the other $6$ contribute at most $2$ by Lemma~\ref{smallsix}. Every active row sees at least $5$. One or $2$ are impossible, and $3$ or $4$ give degree at most $1$ or $2$, with at most one more by Lemma~\ref{smallsix} or Proposition~\ref{prop:conditional-four}.

If a minimum list $A$ has size at least $6$, it has degree $4$ by the local exclusions. Every active row sees all but at most one of $A$. Only size $6$ needs checking. Then any $4$ of $A$ are independent, and seeing exactly $4$ contradicts the mixed coefficient of the squared modulus of the cell joining the $2$ rows. Lemma~\ref{neutral} with $l=m=2,s=0$ gives $q^2=8N$.

Otherwise the minimum list $G$ has $5$ labels of degree $3$, any $3$ independent, since the remaining $3$ contribute at most one. Every active row sees at least $2$ of $G$, hence $4$ by the same mixed coefficient. After fixing $G$ the other $3$ all move on a common support $T$ with $|T|^2=4N$ by Proposition~\ref{prop:geom-triple}. The rank of $G$ off $T$ is one by Lemma~\ref{lem:fivevisible}, contradicting $4\ge3+5-2$ by compression.
\end{proof}

The exceptional support size gives a decoupling of phases.

\begin{samepage}
\begin{corollary}\label{cor:nofive}
In a violation on $13$ labels no active row sees exactly $5$.
\end{corollary}
\end{samepage}
\begin{proof}
Otherwise the visible $5$ $A$ and missed $8$ $B$ have successive degrees $3$ and $4$ by Lemmas~\ref{lem:remove} and~\ref{lem:paired}. On their support square $T^2$ the $8$ terms exhaust the squared compression norm $|T|^2/N=8$ by Proposition~\ref{prop:eightstrong}. Orthogonality forces the remaining sum to vanish there, while off $T^2$ only this sum contributes.

Thus the equations on $A$ for flatness with $B$ fixed are defined over $F$ alone. The solution set on $5$ circles projects onto a set with interior on $3$ independent coordinates. Indeed their real and imaginary parts have degree $3$ over the real part of $F$, since conjugation inverts phases, so semialgebraic cell decomposition gives full dimension. Choose there $3$ phases independent even over the countable field $F(B)$ and lift them. This contradicts Lemma~\ref{lem:paired} for $5$ labels.
\end{proof}

The $7$-label case also restricts how the missing pairs meet.

\begin{samepage}
\begin{proposition}\label{prop:sevenrestriction}
For $7$ residual phases pairwise independent over the original field and of conditional degree $3$, each active row sees at least $4$, with equality only at orders $4$ times a square. If the minimum is $5$, at most $2$ distinct missed pairs occur. On the rows missing each such pair the $7$ columns have rank $1$.
\end{proposition}
\end{samepage}
\begin{proof}
Every pair is independent over $F$ by Lemma~\ref{smallsix} on the other $5$. Thus $1$ or $2$ visible labels are impossible, and $3$ would leave degree at least $2$ on $4$, contradicting Proposition~\ref{prop:conditional-four}. $4$ leave $3$ moving labels, giving the order condition by Proposition~\ref{prop:geom-triple}.

For minimum $5$, each visible $5$ $G$ has degree $3$, any $3$ independent by the local exclusions. Each active row sees at least $3$ of $G$, hence $4$ by the mixed coefficient. Lemma~\ref{lem:fivevisible} gives rank $1$, and any $2$ missed pairs intersect. Choose one red and $2$ blue in $G$. Lemma~\ref{neutral} gives projected dimensions at least $1$ and $2$ everywhere, hence $|P|\ge3,|Q|\ge4$ by Proposition~\ref{prop:commonconditional}, both equalities. As in Lemma~\ref{lem:fivevisible}, every visible $5$ meets the cuts in at least $2$ and $3$ labels. Each missed pair thus splits between cuts. $3$ intersecting pairs would have a common label since a triangle cannot split. But the unshared members of the last $2$ pairs can be colored oppositely in the complement of the first, impossible.
\end{proof}

We can now list the cases still to be considered.

\begin{samepage}
\begin{corollary}\label{cor:thirteenresidue}
In a violation on $13$ nonminimal labels the minimum active row size $r$ belongs to $\{6,7,9,10\}$. A minimum list has degree $r-2$ for $r\le7$, $6$ for $r=9$ and $6$ or $7$ for $r=10$. Degree $6$ at $r=10$ requires $N$ $4$ times a square. At $r=9$ some active row misses at least $2$ of the $9$ and the other $4$ supports together have size at least $\sqrt{7N}$.
\end{corollary}
\end{samepage}
\begin{proof}
By Corollaries~\ref{cor:obstruction}, \ref{cor:nofive} and Theorem~\ref{thm:thirteendense}, $6\le r\le10$. For a minimum list $A$ the degree is at most $r-2$ and at least $r-2$ for $r\le8$, $6$ otherwise, by applying Lemmas~\ref{lem:paired}, \ref{smallsix} and Proposition~\ref{prop:conditional-four} to the remainder. For $r=10$ equality at $6$ leaves a moving triple as in Proposition~\ref{prop:geom-triple}.

If $r\ge8$ and $A$ has degree $r-2$, any $r-2$ are independent. Each active row sees at least $2r-13\ge3$ of $A$, hence $r-1$ by the mixed coefficient. Lemma~\ref{neutral} with $l=m=3,s=1$ excludes this, and also forces a double omission in $A$ when $r=9$.

In the latter case let $T$ support the other $4$ labels. A row missing at least $2$ of $A$ sees $k\ge5$ of them. These have degree $k-1$, by the cell modulus against a minimum row and the cost of at least $2$ for the remaining $9-k$ in that row. All active rows off $T$ see precisely $A$. Comparing their cells against the chosen row by Lemma~\ref{modulusrow} gives rank at most one for the $k$ columns off $T$. Hence $|T|^2/N\ge4+k-2\ge7$.
\end{proof}

\section{The remaining row sizes}

Suppose that $13$ residual phases have degree $7$. We are left with $4$ possibilities for the minimum number of phases visible in a row. At $6$ or $7$, the row itself has deficit $2$. We can then write down the linear relation responsible for this deficit and use it to exclude $7$. At $9$ or $10$ the useful information comes instead from the intersections of the sets which the rows miss. We shall exclude $9$ and obtain arithmetic restrictions on the other $2$ cases.

\subsection*{Rigidity at a row of deficit 2}

The cases $6$ and $7$ have the same local geometry. Fix row $i$ and form the rectangular matrix $H$ whose column $a$ is the transpose of row $i$ of $P_a$. Thus $Hz$ gives the contribution of the chosen eigenvalues to the row. We will show that $H$ is a sum of a rank $1$ matrix and a matrix whose columns have disjoint supports. The rank $1$ term gives a fixed vector when applied to $z$. The remaining term reads off a single eigenvalue at a time.

\begin{samepage}
\begin{theorem}\label{costtwostar}
Let row $i$ meet exactly $A$ in a conditioned list of nonminimal columns, with $r=|A|\ge6$, degree $r-2$ and any $r-2$ phases independent. There is a unique affine relation up to scale
$$\sum_{a\in A}\lambda_a z_a=L,\qquad L\in F,\qquad \lambda_a\in F\cap\mathbb R,\qquad\lambda_a\ne0,$$
with all but at most one coefficient of the same sign. There are disjoint groups $G_a$ of $k_a=N|V_{ia}|^2$ sites and coefficients in $F$ with
$$H_{ja}=V_{ia}\overline{V_{ja}}=\delta_j\lambda_a+y_{ja},\qquad \operatorname{supp}y_{\cdot a}=G_a.$$
On $G_a$ we have $|y_{ja}|=1/\sqrt N$, $U_{ij}=y_{ja}z_a$ and $U_{ji}=\overline{y_{ja}}z_a$.
\end{theorem}
\end{samepage}
\begin{proof}
Let $D$ consist of sites seeing at least $2$ of $A$, hence at least $r-1$ by the mixed coefficient. The $H$ columns remain orthogonal and nonzero there, since $i\in D$ and outside there are no cross terms.

Omit any $2$ labels, giving one remaining phase positive exponent and the others distinct negative exponents in Lemma~\ref{lem:ordered-levels}. They form a basis for $A$, extended by neutral labels. The omitted phases must tie the $2$ local extremes, one each. Thus the graph of realizable leading pairs lacks at most a matching. Fix one realization per edge $ab$. Its leading row combines columns $a,b$ of $H$ with nonzero coefficients and has support size $k_a+k_b$. It meets $D$ in a nonempty set $E_{ab}$ by orthogonality. Off $E_{ab}$ in $D$ the $2$ entries have a fixed nonzero ratio. On $E_{ab}$ the other $r-2$ columns have rank $1$, since the $r-3$ negative levels give independent combinations vanishing there by reverse triangularity.

For disjoint edges $ab,cd$ the sets $E_{ab},E_{cd}$ are disjoint. Indeed, on intersection the rank-one property implies mutual inclusion, hence equality. On this common set both proportionality rules agree on at least one nonzero entry since $r\ge6$. Thus the full rows are proportional, making the $2$ nonzero orthogonal leading combinations on $D$ proportional.

The prescribed ratios are consistent around triangles, by reading them on $E_{cd}$ for an edge disjoint from the triangle. Chords reduce all cycles to triangles except chordless squares, which any outside vertex triangulates since both diagonals are missing. Thus these ratios are $\lambda_a/\lambda_b$ for nonzero $\lambda_a\in F$. At any $j\in D$ edges on which $H_{ja}/\lambda_a$ and $H_{jb}/\lambda_b$ differ intersect pairwise. They cannot form a triangle, since an outside vertex would agree with at least $2$ of its vertices. Removing their common endpoint leaves a connected graph. Hence all normalized entries but possibly one equal some $\delta_j$.

Take $\delta_j=0$ off $D$. The remainders $y_{ja}$ have disjoint column supports $G_a$. Each edge has full leading support $G_a\cup G_b$, so $|G_a|+|G_b|=k_a+k_b$. Connectivity and a triangle give $|G_a|=k_a$. Every group meets $D$. Otherwise on its $k_a$ cells transcendence forces $|H_{ja}|=1/\sqrt N$, exhausting the squared norm $k_a/N$ despite $H_{ia}\ne0$.

Put $L=\sum_a\lambda_a z_a$. At $j\in G_a\cap D$ the cell is $y_{ja}z_a+\delta_j L+f_j$, with $f_j\in F$ and $\delta_j\ne0$. If $L$ were transcendental the modulus equation would make every $z_a$ algebraic over $F(L,\bar L)$, impossible. Hence $L\in F$ and transcendence gives the row formula. Conjugating coefficients gives the column formula and $\sum_a\bar\lambda_a z_a\in F$. No affine relation uses fewer than $r$ labels, since solving for one phase and imposing its modulus contradicts independence by the mixed coefficient. Elimination gives uniqueness, hence reality on normalizing one coefficient to one. The sign assertion follows from $H_{ia}>0$.
\end{proof}

The same relation controls every row with the same visible list.

\begin{samepage}
\begin{lemma}\label{rowsranktwo}
Under Theorem~\ref{costtwostar} the $A$ columns have rank $1$ on the rows seeing exactly $A$ within the conditioned list.
\end{lemma}
\end{samepage}
\begin{proof}
For $2$ such rows $i,i'$ the ratios $V_{ia}/V_{i'a}$ agree outside the $2$ possible exceptional positions at any $j\in D$, since the same $\lambda_a$ work. A zero of $V_{ja}$ is already exceptional in both descriptions. The common ratio is independent of $j$ since $2(r-2)>r$. $2$ different positions departing from this ratio would exhaust the exceptions at every $j$, although each group meets $D$. If only $c$ departs, choose $j\in G_a\cap D$, $a\ne c$, for row $i$. In row $i'$ the position $a$ stays exceptional while $c$ becomes exceptional too, impossible.
\end{proof}

We need $2$ elementary facts about affine forms. All moduli below are fixed over the base field.

\begin{samepage}
\begin{lemma}\label{affinesupport}
For $n\ge2$ pairwise independent phases of degree at least $n-1$, there is no affine relation. An affine form of fixed positive modulus with at least $3$ terms, counting the constant, forces degree $n-1$. Every other such form with at least $2$ terms is proportional to it.
\end{lemma}
\end{samepage}
\begin{proof}
A minimal affine relation costs at least $2$ degrees by solving for one phase and imposing its modulus. $2$ terms in a relation or a modulus equation are impossible by independence. For $3$ or more terms the modulus costs at least one degree. Homogenize by an independent common phase, including index zero. The resulting Laurent prime ideal has height one, and its generator divides each squared modulus equation. The factor calculation of Lemma~\ref{lem:costoneinternal} gives proportionality, including the $3$-term case, since independence excludes binomial factors.
\end{proof}

For the next argument write $C^*$ for conjugation of coefficients and inversion of variables.

\begin{samepage}
\begin{lemma}\label{quadraticclasses}
For independent phases $Z$, let $C$ be affine with at least $3$ terms including any constant. For $D\ne0,h>0$ in the base field, with $D$ possibly complex,
$$(C+Dz)\left(C^*+\frac{\bar D}{z}\right)=h^2$$
is irreducible quadratic over $F(Z)$ after clearing $z$. Equal quadratic extensions imply proportional forms $C$.
\end{lemma}
\end{samepage}
\begin{proof}
Homogenize using an extra variable $x_0$, replacing $Z_i$ by $x_i/x_0$ and multiplying $C$ by $x_0$. The discriminant
$$\Delta=(CC^*-(|D|+h)^2)(CC^*-(|D|-h)^2)$$
is square-free in the Laurent ring. Indeed write $C=A+b x_i$ at each occurring variable. Each $x_i(CC^*-u)$ for $u=(|D|\pm h)^2$ is quadratic with nonzero end coefficients and discriminant $(AA^*+|b|^2-u)^2-4|b|^2 AA^*\ne0$ since $AA^*$ is nonconstant. The quadratics have disjoint roots. This excludes repeated factors of positive width in any variable and proves nonsquareness.

Equal square classes thus give associate discriminants, proportional by symmetry of exponents about zero. Widths recover the same indices. For coefficients $c_i$ of $C$, the terms in $x_i^2/x_j^2$ and $x_i^2/(x_j x_k)$ have coefficients $c_i^2\bar c_j^2$ and $2c_i^2\bar c_j\bar c_k$ for distinct $i,j,k$, recovering every ratio.
\end{proof}

We treat both minimum sizes together. In a violation on $13$ labels choose a minimum row $i$ seeing $A$, with complement $B$. For $|A|=7$ its degree is $5$, and all $6$ of $B$ move over $A$ since $5$ could contribute at most one by Lemma~\ref{smallsix}. For $|A|=6$ its degree is $4$ and the $7$ of $B$ contribute $3$. Thus sites meeting $B$ see at least $3$ or $4$ of its members respectively, by the local exclusions or Proposition~\ref{prop:sevenrestriction}.

\begin{samepage}
\begin{lemma}\label{sixgroups}
Under these assumptions there cannot be $6$ labels $P\subset A$ with $\lambda_a=p_a=|V_{ia}|^2$ on $P$ after normalizing $\delta_i=1$ in Theorem~\ref{costtwostar}.
\end{lemma}
\end{samepage}
\begin{proof}
Put $Z=B\cup(A\setminus P)$, also denoting the $7$ corresponding phases. Expanding $V_{ja}\overline{V_{ka}}=\overline{H_{ja}}H_{ka}/p_a$ and replacing $\sum_{a\in P}p_a z_a$ by $L-\sum_{a\in A\setminus P}\lambda_a z_a$ gives an affine form $C_{jk}$ in $Z$ plus terms from the groups of $j,k$ in $P$. The coefficient of $b\in B$ is $V_{jb}\overline{V_{kb}}$. For distinct $a,b\in P$, $j\in G_a\cap D,k\in G_b\cap D$ we get
$$U_{jk}=C_{jk}+\overline{y_{ja}}\delta_k z_a+\overline{\delta_j}y_{kb}z_b.$$
Omit the last term if $k\in D$ is in no group of $P$. In $U_{jj}$ the coefficient of $z_a$ is $D_j=2\operatorname{Re}\left(\overline{y_{ja}}\delta_j\right)+|y_{ja}|^2/p_a$.

Call $a\in P$ moving if $z_a$ is transcendental over $F(Z)$. Fixing one moving $z_a$ makes every other $z_b$ algebraic by the displayed equation, whose constant term then cannot vanish. Thus $Z$ has degree $6$ or $7$.

\smallskip
\noindent\emph{Independent $Z$.} Each site meeting $B$ belongs to $D$, since otherwise its visible list would have deficit at most one. Its diagonal requires a group $a\in P$ with $D_j\ne0$, by independence. In a given group the diagonal forms are proportional by Lemma~\ref{affinesupport} on $Z,z_a$. Their $B$ supports thus coincide, and the cell between $2$ such sites, involving at least $3$ $B$ terms, is proportional too. Comparing coefficients gives proportional $B$ rows. Rank forces $|B|=6$ and all groups present.

Choose one such site per group. The diagonal quadratics in $z_a,z_b$ are irreducible by Lemma~\ref{quadraticclasses}. Equal extensions give proportional $C_{jj},C_{kk}$. Otherwise the roots interchange independently. Write the cross cell as $C+x z_a+y z_b$. Taking the alternating sum of its $4$ modulus equations with inverse phases, and dividing by the product of root differences, gives
$$\frac{x\bar y}{z_b z_b'}+\frac{y\bar x}{z_a z_a'}=0,$$
where primes denote the other roots. By the diagonal equations $z_a z_a'$ is a constant multiple of $C_{jj}/C_{jj}^*$ and similarly at $k$. Homogenized linear forms are irreducible in the Laurent ring and with at least $3$ terms cannot be associates of their reciprocal conjugates by their exponents. Thus again $C_{jj},C_{kk}$ are proportional. Writing $C_0$ for their common form up to scale, all $A$ phases are algebraic over $F(z_c,C_0,C_0^*)$ for $A\setminus P=\{c\}$, contradicting degree $5$.

\smallskip
\noindent\emph{Degree $6$, some $b\in P$ nonmoving.} At least one $a$ moves. For $j\in G_a\cap D,k\in G_b\cap D$, transcendence forces $C_{jk}=-\overline{\delta_j}y_{kb}z_b$. By pairwise independence this is neither constant nor monomial. It involves $B$, so both sites meet $B$. Since $1,Z$ are linearly independent by Lemma~\ref{affinesupport}, $C_{jj}\ne0$ and $D_j=0$. All these diagonal and cross forms are proportional by that lemma. Thus $b$ is unique and the moving groups on $D$ have a common $B$ support $W$ of size at least $3$. Comparing cross and diagonal coefficients on $W$ gives proportional rows there, including the rows in $G_b\cap D$. At a site of $D$ in no group of $P$, the $1$-group equation forces the affine term to vanish, hence its $W$ entries vanish. Thus the $W$ frame on $D$ has rank $1$.

A site off $D$ meeting $W$ sees $k$ of $B$ and at most one of $A$. Its $B$ list has degree at least $k-1$, so by the row deficit it sees one further label algebraic over that list, and both degrees equal $k-1$. This extra label must be $b$. Indeed if $A\setminus P=\{c\}$, minimality gives $k=6$ and $c$ is transcendental over $B$ since $Z$ has degree $6$. In both cases the full list has size $k+1\ge6$, any $k-1$ independent. Theorem~\ref{costtwostar} expresses $z_b$ affinely using all $k$ labels. By linear independence of $1,Z$ this is the cross expression already found, so those labels are exactly $W$. Lemma~\ref{rowsranktwo} gives only one further direction on $W$, impossible.

\smallskip
\noindent\emph{Degree $6$, all $6$ moving.} The same deficit argument puts every site meeting $B$ in $D$. Each diagonal there is a fixed-modulus form in $Z$ since any moving term vanishes. All are proportional and every such site meets all of $B$. Within a group the common cells likewise have no moving term, giving proportional $B$ rows as before. Sites outside all groups of $P$ also give at most one direction and cannot coexist with a group meeting $B$, by the $1$-group equation. Again $|B|=6$ and we can choose sites $j_a$ with independent $B$ rows, one per group.

Divide each cross cell by $\overline{\delta_{j_a}}\delta_{j_b}$, obtaining fixed positive moduli for
$$C'_{ab}+x_a z_a+\bar x_b z_b,\qquad x_a=\frac{\overline{y_{j_a a}}}{\overline{\delta_{j_a}}},\qquad
2\operatorname{Re}\left(x_a\right)=-\frac{|x_a|^2}{p_a}<0$$
by $D_{j_a}=0$. Send one moving phase to infinity over $F(Z)$ and extract limits on the Riemann sphere. The affine relation forces at least $2$ divergent phases $a,b$. If $z_d$ stays bounded, the reciprocal factors at $(a,d),(b,d)$ tend to zero. Thus $z_d$ has nonzero limit and $C'_{ad}=C'_{bd}$. Comparison on $B$ forces proportional rows at $a,b$, impossible. If all diverge, reciprocal factors tend to nonzero $\overline{C'_{ab}}$, so each $x_a z_a+\bar x_b z_b$ stays bounded. Comparing $2$ second indices makes all $\bar x_b z_b$ differ by bounded amounts. Hence $(x_a+\bar x_a)z_a$ stays bounded, again impossible.
\end{proof}

The diagonal of $H$ now settles both cases.

\begin{samepage}
\begin{theorem}\label{sevenclosed}
In a violation on $13$ nonminimal labels the minimum active row size cannot be $7$.
\end{theorem}
\end{samepage}
\begin{proof}
At most one of the $7$ diagonal coefficients differs from $p_a$ after normalization, contradicting Lemma~\ref{sixgroups}.
\end{proof}

For $6$ labels we get an arithmetic restriction.

\begin{samepage}
\begin{theorem}\label{sixsquare}
In a violation on $13$ labels with minimum row size $6$, $N$ is a square. Each minimum row has its diagonal in some $G_c$ of Theorem~\ref{costtwostar}, and its $7$ missed labels together meet at least $\sqrt{11N}$ sites.
\end{theorem}
\end{samepage}
\begin{proof}
Off the combined support $T$ of $B$ the $A$ frame has rank $1$ by Lemma~\ref{rowsranktwo}, giving $|T|^2/N\ge7+6-2$. Lemma~\ref{sixgroups} forces a diagonal exception $c$, so $\lambda_c=p_c\pm1/\sqrt N$ by reality. At $j\in D\cap G_a$, $a\ne c$, a third label $b$ gives $|V_{jb}|^2=|\delta_j|^2p_b$. Thus $|\delta_j|^2$ is positive rational by Lemma~\ref{lem:strictintegral}. Now
$$p_c|V_{jc}|^2=|\delta_j|^2\left(p_c\pm\frac1{\sqrt N}\right)^2$$
forces $\sqrt N$ rational since $p_c$ is positive rational.
\end{proof}

\subsection*{Intersections of missed sets}

Suppose now that a violation on $13$ labels has minimum row size at least $9$. Fix a row $i$ seeing $A$ of size $r=9$ or $10$ with complement $B$. For each active row $j$ put $D=\{a\in A:V_{ja}=0\}$. In the entry $U_{ij}$ the variable terms come precisely from $C=A\setminus D$, since the coefficient of $z_a$ is $V_{ia}\overline{V_{ja}}$. This is how the modulus of one entry can impose a relation on a smaller list of phases.

\begin{samepage}
\begin{lemma}\label{lem:missedlines}
Suppose $A$ has degree $r-3$. For each missed set $D$ of size at least $2$, $C=A\setminus D$ has degree $|C|-1$ and every proper subset is independent. The $A$ frame has rank $1$ on sites with this missed set. Distinct such sets meet in at most one label.
\end{lemma}
\end{samepage}
\begin{proof}
Here $|C|\ge r-4\ge5$. Its deficit is at least one by the cell modulus against $i$, and at most one since $D$ costs at least $2$ in row $i$ after adjoining $C$. Lemma~\ref{modulusrow} and its proof give the independence and rank assertions. $2$ distinct complements cost at least $2$ together by submodularity, since their intersection is independent. $2$ labels still omitted would cost $2$ more, impossible.
\end{proof}

We next show that the missed sets are small enough to use both colors again.

\begin{samepage}
\begin{theorem}\label{fewmissed}
Under Lemma~\ref{lem:missedlines}, every active site sees at least $r-2$ of $A$.
\end{theorem}
\end{samepage}
\begin{proof}
Suppose $k=|D|\in\{3,4\}$, $n=|C|\ge5$. Write
$$U_{ij}=R_j+\sum_{a\in D}H_{ja}z_a,\qquad
R_j=f_j+\sum_{b\in C}H_{jb}z_b,\qquad H_{ja}=V_{ia}\overline{V_{ja}},\quad f_j\in F.$$
Every active site sees some of $C$, so $R_j\ne0$ there by Lemma~\ref{affinesupport}. At a site missing $D$ it uses all of $C$ by Lemma~\ref{lem:missedlines}. Fix one such form $g$.

\smallskip
\noindent\emph{Leading pairs.} Over the algebraic closure $K$ of $F(z_C)$ the $D$ phases have degree $k-2$, any $k-2$ independent by the local exclusions. Send these to distinct positive powers of the scale. One omitted phase must tie the leader. The other has finite nonzero limit after extraction. It cannot tend to zero alone, and if all diverged then the reciprocal at a leading cell would tend to $\bar R_j\ne0$. Thus the graph of leading pairs on $D$ lacks at most a matching, by arbitrary choice of leader and omissions.

For each edge $ab$ fix a realization with leading row support $E_{ab}$. Off it $H_{\cdot a},H_{\cdot b}$ are proportional. On it the inverse limit vanishes, making $R_j$ a common multiple of $H_{jc}$ for the bounded label $c$. Hence the $C$ frame there has rank $1$ by linear independence of $1,z_C$.

\smallskip
\noindent\emph{An affine relation.} Remove the supports $E_{ab}$ of a spanning tree and the active sites missing all of $D$. The removed $C$ rows have rank at most $k<n$. On the remaining active sites the $D$ rows have form $\gamma_j(t_a)_{a\in D}$ with all factors nonzero in $F$. Put $P=\sum_{a\in D}t_a z_a$.

Then $P\in K$. Otherwise all circles $|P+R_j/\gamma_j|^2=1/(N|\gamma_j|^2)$ have the same center, since distinct circles over $K$ intersect only in algebraic points. Thus the remaining $C$ rows are $\gamma_j$ times one list, forcing $n\le k+1$, hence $n=5,k=4$. Equality makes this direction independent of the removed rows. A combination of the $C$ columns equal to $\gamma_j$ here and zero elsewhere would then contradict orthogonality to the $D$ columns.

All ratios of distinct $D$ phases are transcendental over $K$, by independence for $k=4$ and because the leading pairs separate any $2$ vertices for $k=3$. Hence $P\ne0$. Indeed a vanishing $3$-term sum fixes a ratio algebraically by taking moduli, and a vanishing $4$-term sum over $F$ costs $2$ degrees, contradicting strict half.

Eliminate one $D$ phase using $P$. The resulting affine form on the other $k-1$ phases has fixed modulus and full support including the constant. By Lemma~\ref{affinesupport}, each cell lies in $K$ or copies a $D$ phase up to a factor in $K$. For $k=3$ the same proof works since excluding binomial factors needs only transcendence of the phases and their ratios. Also the affine relation on $D$ is unique since the remaining phases and one are linearly independent.

At a copy of $z_a$ the $D$ coefficient list is therefore $\delta_j(t_b)+y_j e_a$ with $R_j+\delta_jP=0$. Both scalars lie in $F$ by comparison, and $\delta_j\ne0$. Such a copy occurs by the leading row construction, so $P$ is affine in $z_C$ over $F$. At a cell in $K$ the $D$ list is a multiple over $F$ of $(t_b)$, so the cell too is affine in $z_C$. Lemma~\ref{affinesupport} on $C$ now leaves only constants and copies of $z_A$ or $g$, with factors in $F$.

\smallskip
\noindent\emph{Differentiation.} Let $m_a$ count copies of $z_a$ minus $N|V_{ia}|^2$, and $m>0$ count copies of $g$. For any derivation over $F$, put $u_a=\partial z_a/z_a$, $v=\partial g/g$. Lemma~\ref{lem:row-product} gives
$$\sum_{a\in A}m_a u_a+mv=0,\qquad
\sum_{a\in A}m_a u_a^2+mv^2=0.$$
By Lemma~\ref{lem:ordered-levels}, $m_a+m_b=0$ on each leading edge, whose support consists exactly of copies of its endpoints. Thus the $D$ coefficients vanish or alternate on a connected bipartite graph. In the latter case restrict to derivations over $K$. For $3$ vertices the identities give $u_1=u_2+u_3$ and $u_1^2=u_2^2+u_3^2$, impossible since both latter phases move. For $4$ vertices the graph contains a $4$-cycle. Equal sums and sums of squares make the $2$ derivative pairs coincide up to permutation. One equality must hold identically since finitely many proper linear subspaces cannot cover the derivations, contradicting the transcendental ratios.

On the remaining $n+1$ coordinates the derivatives have rank $n-1$. By polarization the diagonal quadratic form vanishing there has rank at most $4$, so at most $3$ coefficients on $C$ survive. Their derivatives can be prescribed independently. Eliminating $v$, the mixed terms allow at most one such coefficient, and one is necessary since $g$ is nonconstant. Its square term forces coefficient $-m$, hence $g/z_b\in F$ for that label, contrary to linear independence of $1,z_C$.
\end{proof}

There is a useful consequence of the rank assertion in Lemma~\ref{lem:missedlines}. If a cut contains both support squares of $2$ labels seen in a reference row of degree $r-3$, its opposite neighbours there must miss both. They have the same missed set by the lemma. The reference frame on them has rank at most one, so the opposite visible projection has dimension at most one.

\begin{samepage}
\begin{theorem}\label{nineclosed}
In a violation on $13$ labels the minimum active row size cannot be $9$.
\end{theorem}
\end{samepage}
\begin{proof}
For $r=9$ the degree is $6$ by Corollary~\ref{cor:thirteenresidue}. At least $3$ of the $4$ $B$ labels move after adjoining $A$. Each site sees at least $7$ of $A$ by Theorem~\ref{fewmissed}. One seeing $7$ sees at least $2$ of $B$, hence $3$ moving ones. Seeing just $3$ would give a list of $10$ of degree $7$, since the $7$ of $A$ have degree $6$ by Lemma~\ref{lem:missedlines}. Theorem~\ref{fewmissed} then forbids $i$ to miss those $3$. Thus all $4$ occur.

Discard $2$ labels missed together in $A$, which exist by Corollary~\ref{cor:thirteenresidue}. The $7$ left have any $6$ independent. Within $A$ pairs of identical proper support are disjoint and never split by omission. Drop an unpaired label by parity, split the $6$ equally between colors with mates opposite, and complete by a neutral label of $B$.

Both visible dimensions are at least $3$. Indeed for at most one omission in $A$ use Lemma~\ref{neutral}. For $2$, no other label is missed. A single missing red is recovered by deletion, its mate if present being blue. With $2$ missing reds their supports differ, so by Lemma~\ref{lem:oneextra} a drop would put both support squares in the red cut. This contradicts the preceding rank observation at $i$, which sees $3$ blue labels. Reverse for blue. The final count of Lemma~\ref{neutral} with one neutral label gives the contradiction.
\end{proof}

\subsection*{Rows missing a triple}

Call the $3$ labels missed by a minimum row a triple. We first show that each is a moving triple after the other $10$ labels have been fixed.

\begin{samepage}
\begin{theorem}\label{thm:tenproper}
If the minimum is $10$, every minimum row has degree $6$. Thus $N=4m^2$ and every triple has the $4$-class form of Proposition~\ref{prop:geom-triple} on $4m$ sites.
\end{theorem}
\end{samepage}
\begin{proof}
Suppose some minimum row has degree $7$. Its triple meets every other triple by Theorem~\ref{fewmissed}. A degree-$6$ row would omit $3$ labels of identical support by Proposition~\ref{prop:geom-triple}, whose triple must equal or avoid every other triple, impossible. Thus all minimum rows have degree $7$ and the triples intersect pairwise. If $3$ labels have identical proper support, theirs is the sole triple. Otherwise pairs of identical proper support are disjoint.

\smallskip
\noindent\emph{The coloring criterion.} With $A,B$ as above choose a basis of $3$ red in $A$ and $4$ blue, at most one outside $A$. Require each paired red to have a blue mate. A triple touching red must touch blue unless some site sees just its unique red member among the $3$. For every triple containing at least $2$ blues require some minimum row seeing at least $2$ of its members. A class of $3$ identical proper supports, if present, will be left unselected.

We claim that both visible dimensions are at least $3$. On the red side a single missing red is recovered by deletion. Indeed discarding blues leaves at most $2$ omissions of distinct supports if one is red, except when the witnessing site deletes the red directly. $2$ missing reds are the only omissions left after dropping blues and have distinct supports. $3$ cannot be missed. As in Lemma~\ref{lem:oneextra}, a drop thus requires an extra highest vector and puts both support squares in the red cut. This contradicts the rank observation preceding Theorem~\ref{nineclosed} at $i$, seeing at least $3$ blues.

For blue, only a loss of $2$ or more dimensions matters. In the bounded reciprocal case fix the visible limits and one missed limit, choosing a member of any missed pair. The other at most $2$ omissions have distinct supports and are successively deletable, hence their limits algebraic over the fixed ones by the zero-slice argument. A whole unselected triple gives the full projection directly. Thus visible degree is at least $3$. In the unbounded case the extra vector gives full dimension at least $5$. A drop below $3$ requires a kernel containing the entire coordinate space of a missed triple, at least $2$ members blue. All $3$ support squares lie in the blue cut. Apply the same rank observation to the minimum row seeing $2$ members, using the red dimension just proved. Thus Proposition~\ref{prop:sharpbalance} gives a contradiction.

\smallskip
\noindent\emph{Constructing the coloring.} Draw an edge in $A$ for each triple meeting $B$ once. An edge meeting a paired vertex is exactly that pair. Discarding an edge or a pair leaves $8$ labels, any $7$ independent by Lemma~\ref{lem:missedlines} and Theorem~\ref{fewmissed}. To select from these $8$, count each pair as one block and each single as one. Choose a red from each of $3$ blocks, color their mates blue and complete to $7$ by blue. For choices entirely in $A$, row $i$ witnesses the blue condition and handles any triple meeting $B$ twice.

If there are no edges, discard a pair and proceed as above, or take any basis in $A$ if it has no pair. This includes the sole-triple case. For matching number one the graph apart from isolates is a triangle or star. For a triangle or at most $4$ leaves discard an edge and select the red blocks among the at least $5$ isolated vertices. With $5$ or more leaves all star vertices are unpaired. The leaves have degree at least $4$ after dropping an edge, so select $3$ independent over the center, color these red and the center blue and extend by blue in $A$.

For matching number $2$ fix disjoint edges $e_1,e_2$. Their triples have the same member $b$ in $B$. Discard $e_1$ and choose the red blocks among the $6$ vertices outside both. No edge joins $2$ reds. Each edge touching red meets just one chosen edge, say $e_1$, so its triple contains $b$ to meet the triple on $e_2$. The row missing $e_1$ and $b$ sees just its red member.

Finally $3$ disjoint edges have triples sharing some $b\in B$. Every triple contains $b$, since otherwise meeting these $3$ and $B$ needs $4$ labels. Discard an edge. If $3$ pairs remain, split them and complete by blue in $A$. Otherwise color $b$ blue and extend by $6$ of the $8$ remaining labels, possible since they have degree $7$. Reserve a blue from each pair touched, leaving at least $4$ free choices for $3$ reds. All triples meet blue, and for each triple one of the $3$ disjoint edges avoids both its members other than $b$. The row missing that edge and $b$ sees both.
\end{proof}

We give more detail on the possible repetitions before estimating the order. The following restrictions apply before using uniqueness of the triple.

\begin{samepage}
\begin{proposition}\label{tenpatterns}
With minimum $10$ there are at most $2$ triples. If there is only one and its phases are independent over $F$, the other $10$ labels split into $5$ pairs of identical proper supports. After adjoining the triple any $3$ pairs have degree $4$ and any $2$ have degree at most $3$. Before adjoining it no $3$ pairs are independent.
\end{proposition}
\end{samepage}
\begin{proof}
The sites missing a given triple number $q-2\sqrt N$, and these sets are disjoint. Since $q\ge\sqrt{13N}$ there are at most $2$.

Suppose the unique triple $B$ is independent, with support $T$. Over $B$ the $10$ labels $A$ have degree $4$, unchanged on dropping one missed edge or $2$ disjoint missed edges as in Theorem~\ref{thm:thirteendense}. Color one of $B$ red, $2$ blue and complete the basis with $2$ reds and $2$ blues in $A$, giving each paired red a blue mate.

The reds in $A$ must be missed together with union of support squares of size at most $7N$. Indeed off $T$ the red projection has dimension $3$ by deletion. The blue has dimension at least $3$. In the bounded reciprocal case fix the red limit at zero and one blue limit, recovering the last by deletion. Otherwise the extra highest vector is visible since all missed labels are selected. On $T$ at most $2$ labels of $A$ are missed. On the blue side even a repeated pair costs at most one dimension, by fixing one more limit in the bounded case or using the visible extra vector when both are selected blue. The red analysis of Lemma~\ref{lem:oneextra} now applies unchanged, proving the claim.

Thus $2$ pairs cannot be jointly independent over $B$, as their red members could never be missed together. If a pair has degree $2$, all singles are algebraic over it, since otherwise take this pair and an independent single, coloring one member and the single red. Each further pair contributes at most one. Deleting up to $2$ further pairs leaves degree at most $3$ unless there are $5$ pairs.

If all pairs have degree at most one, $5$ pairs are impossible on deleting $2$. With $4$ pairs the $2$ singles must be independent on deleting $2$ pairs. Take them red. Deleting their forced edge and one pair leaves degree at most $3$. With at most $3$ pairs there are $3$ independent singles, by deleting up to $2$ pairs. Any $2$ can be red. Sum their $3$ union sizes. Off $T$ all $3$ singles occur on active sites, and on $T$ retain one visible single per site. Writing $u=q-2\sqrt N$, ordered pairs off $T$ count $3$ times, mixed pairs at least twice and at least $4N/3$ pairs in $T^2$ with equal retained label count twice. Thus the sum is at least
$$3u^2+8u\sqrt N+\frac{8N}{3}>21N,$$
a contradiction.

Hence there are $5$ pairs and deleting any $2$ preserves degree $4$. If $3$ were independent before adjoining $B$, split them across colors and complete by one neutral member of $B$. Deletion recovers all selected omissions, contradicting Lemma~\ref{neutral} as in Theorem~\ref{nineclosed}.
\end{proof}

A final count uses the strips of a leading pair.

\begin{samepage}
\begin{theorem}\label{tenstrip}
With minimum $10$ there is exactly one triple, $q>4\sqrt N$ and $N\ge100$. In particular this case is impossible at order $36$.
\end{theorem}
\end{samepage}
\begin{proof}
Write $s=\sqrt N$, an even integer. Suppose $q\le4s$ or $s\le8$. Choose $3$ red and $4$ blue basis labels, each triple containing one blue and no red. Outside triples call an equal-support pair exceptional if missed at more than $2s/3$ sites. Split fully selected pairs and require an exceptional red to have a selected mate. At most one red may have support size $\le\sqrt7 s$.

\smallskip
\noindent\emph{Selection.} $2$ triples have supports covering the active sites, so $q\le4s$. Their overlap has size $4s-q<2s/3$. The $7$ other labels occur everywhere outside this overlap on active sites, hence each has support size at least $2q-4s>\sqrt7 s$. They have degree $5$. Indeed each triple adds one after fixing the other by Theorem~\ref{thm:tenproper}, and at most one over the $7$ alone by the row missing the other triple. Select $5$ independent among the $7$ and one member of each triple moving over the other $10$. Split complete pairs among the $5$ and take $3$ reds there.

For a unique triple the complementary $10$ have degree $6$. Their omissions occur on its $2s$ sites, at most $2$ per site. At most $2$ pairs are exceptional since their omission sets are disjoint. Discard one if present, preserving degree $6$ by the local exclusions in the defining row. At most $4$ labels have support size $\le\sqrt7 s$ by the omission budget $4s$ and $q\ge\sqrt{13}s$.

If no exceptional pair remains, at least $4$ retained labels have larger support. Choose $3$ independent among these by strict half and extend to $6$. Split complete pairs, all of larger support. The $3$ chosen labels give at least $2$ larger blocks counting a pair once, so we can take at least $2$ large reds and balance the colors. If an exceptional pair remains, all other retained labels have larger support, since fewer than $2s/3$ sites remain outside the $2$ exceptional omission sets on the triple support. Take any $6$ independent retained labels, split complete pairs and color a lone selected exceptional member blue, completing evenly. Finally add one moving member of the triple in blue.

\smallskip
\noindent\emph{The deficient projection.} At a triple omission $3$ of each color are visible. Elsewhere both dimensions are at least $2$ and $3$ respectively by Lemma~\ref{lem:oneextra}, since double omissions of one color have distinct supports. Its count gives at most $7N$ red cells, and some red projection drops to $2$ by Proposition~\ref{prop:sharpbalance}. $2$ missed reds would put both support squares in the cut, contrary to selection.

A single missed red requires an unselected mate by deletion. These $2$ can be made the sole highest pair with leading support in the red cut. Indeed no phase grows faster than the scale, since an extra highest vector would be visible, the missed red being selected and a lone highest label impossible. On the zero slice of Theorem~\ref{thm:simultaneous} fix the visible limits and the vanishing rescaled entries off the cut. The missed red limit is transcendental over the visible ones, which have degree at most $2$. Its possible values are cofinite. Approximation with this value tending to infinity forces the $2$ missed labels to tie at the top as claimed.

Let $m\le2s/3$ count their omissions and $h=q-m$ their common support size. Since $h\ge(\sqrt{13}-2/3)s>2s$, the rank-$2$ count of Lemma~\ref{lem:ranktwosplit} gives a proportionality class of size $h-r>h/2$ with both strips to the other $r$ sites in the red cut. Thus $r(h-r)\le N$, giving $r<2s/5$ by substitution, while integrality of both weights on a largest-class row gives $r\ge2$. Hence $h\le N/2+2$.

The minimum red count $a$ satisfies $a\ge2N/q$ by the trace bound. For each of the $r$ sites blue neighbours lie among the $m+r$ sites outside the class. The $r$ have blue counts at most $m+r$ and the others at most $q-a$. The blue trace bound gives
$$3N\le m(q-a)+r(m+r).$$
For $q\le4s$ the right side divided by $N$ is at most $(2/3)(4-1/2)+(2/5)(2/3+2/5)<3$. For $4\le s\le6$, $q\le N/2+2+2s/3\le4s$. Finally for $s=8,q>32$ we have $m\le5$, $28\le h\le34$, $q\le39$, $r=2$ and $a\ge4$, giving at most $5\cdot35+2\cdot7=189<192$. This proves both bounds and rules out $2$ triples.
\end{proof}

Combining all $4$ cases gives the desired nonsquare estimate.

\begin{samepage}
\begin{theorem}\label{nonsquare14}
At nonsquare orders the conditional degree of $M$ nonminimal phases satisfies
$$M-d\ge\min\left\{\left\lceil\frac{M}{2}\right\rceil,7\right\}.$$
In particular the conditional half bound holds through $14$ labels.
\end{theorem}
\end{samepage}
\begin{proof}
Through $12$ use Theorem~\ref{elevenall}. For $13$ the cases of Corollary~\ref{cor:thirteenresidue} are excluded by Theorems~\ref{sixsquare}, \ref{sevenclosed}, \ref{nineclosed} and~\ref{thm:tenproper}. For larger sets, adjoin all but $13$ labels first.
\end{proof}

At nonsquare orders no column is minimal, since its support would have size $\sqrt N$. Apply the theorem to all $N$ labels of a spectral vector chosen as in Lemma~\ref{lem:ordered-levels}. Its degree is at least the dimension of the family, so
$$d(N)\le\max\left\{\left\lfloor\frac{N}{2}\right\rfloor,N-7\right\}.$$
In particular $d(13)\le6$, $d(14)\le7$ and $d(N)\le N-7$ for every nonsquare $N\ge13$.

\section{Algebraic projections and torus symmetries}\label{sec:locus}

\subsection*{Recovering a missing phase over the complex numbers}

Can we reconstruct one eigenvalue from all the others? For a minimal column we can change its phase freely. For every other column we shall obtain a rational reconstruction formula away from an exceptional algebraic set, on each irreducible family separately.

As in Section 3, allow nonzero complex values of $z_a$ and put $U_z=\sum_a z_a P_a$. Let $\mathcal X$ consist of the solutions in $(\mathbb C^\times)^N$ of
$$(U_z)_{ij}(U_z^{-1})_{ji}=\frac1N\qquad (1\le i,j\le N).$$
In particular all entries are nonzero. We assume as before that the eigenbasis admits at least one flat unitary.

\begin{samepage}
\begin{proposition}\label{prop:birationaldelete}
Let $v_a$ be nonminimal. Among all pairs $z,w\in\mathcal X$ agreeing outside $a$, the ratios $z_a/w_a$ form a finite set. On any irreducible subvariety $X$ of $\mathcal X$, the forgotten coordinate $z_a$ is a rational function of the retained coordinates on a dense open subset. In other words, the projection is birational onto the closure of its image.
\end{proposition}
\end{samepage}
\begin{proof}
Write $T=\operatorname{supp}v_a$, $p_i=|V_{ia}|^2$, $b_{ij}=(P_a)_{ij}$. If $z_a\ne w_a$, then on $T^2$ the differences for $U$ and for its inverse give
$$(U_z)_{ij}-(U_w)_{ij}=b_{ij}(z_a-w_a),\qquad (U_z)_{ij}(U_w)_{ij}=\frac{z_aw_a}{N}\frac{b_{ij}}{\bar b_{ij}}.$$
Outside this square the entries agree. If the ratios took infinitely many values, on an irreducible component of the pair locus the ratio would be nonconstant. Work in its function field, adjoining $r=\sqrt{z_aw_a}$, and set $t=(z_a-w_a)/(2r)$. This is transcendental over $\mathbb C$. Put $c_{ij}=\sqrt N |b_{ij}|$ and $h_{ij}=\sqrt N |b_{ij}|(U_z)_{ij}/(b_{ij}r)$ on $T^2$. Its counterpart at $w$ is $h_{ij}^{-1}$, so
$$h_{ij}-h_{ij}^{-1}=2c_{ij}t,\qquad \frac{z_a}{r}-\frac r{z_a}=2t .$$
For any $i$ the reciprocal identity and column orthogonality give
$$\sum_j d\log (U_z)_{ij}=N\sum_b|V_{ib}|^2 d\log z_b .$$
Subtract the identity at $w$, then divide by $2$. The ratio of the $2$ entries is $h_{ij}^2$ and that of the changed spectral coordinates is $(z_a/r)^2$. For $i\in T$ differentiation of the preceding quadratic equations gives, with consistent choices of signs,
$$\sum_{j\in T}\frac{\pm c_{ij}}{\sqrt{1+c_{ij}^2 t^2}} =\frac{Np_i}{\sqrt{1+t^2}} .$$
The functions $(1+c^2t^2)^{-1/2}$ for distinct positive $c$ are linearly independent over $\mathbb C$. Indeed, continue a relation from a neighborhood of $0$ around a small loop about $\mathrm i/c$, returning along the same path. Only the term with this value of $c$ changes sign, because only its denominator has a square root branch point there. Subtracting the $2$ relations kills all the other terms. Thus at least $Np_i$ of the coefficients $c_{ij}$ must equal one. Since $\sum_{j\in T}c_{ij}^2=Np_i$ and none is zero, all equal one. This forces $v_a$ to be minimal.

The projection therefore has finite fibres. If its generic degree on $X$ were greater than $1$, separability would give a component of the off-diagonal pair locus dominating both copies of $X$. On this component the ratio is a constant different from one. The first $2$ identities in the proof then put $(U_z)_{ij}/z_a$ in a fixed set of at most $2$ values for each $(i,j)\in T^2$. By dominance and irreducibility this rational function is constant on $X$. It takes the same constant at $w$. Subtracting the $2$ entries gives $(U_z)_{ij}/z_a=b_{ij}$. Applying the product identity now gives $|b_{ij}|^2=1/N$ throughout $T^2$, again impossible.
\end{proof}

The same idea works for several missing eigenvalues when a triangular submatrix of $V$ lets us put them in order. The first chosen row involves only the first missing phase. Once it is known, the second row involves only one further unknown, and so on. We have to check that this procedure also controls exceptional values of the retained coordinates.

\begin{samepage}
\begin{theorem}\label{thm:triangulardelete}
Let $A$ consist of $r$ nonminimal labels $a_1,\ldots,a_r$ admitting rows $i_1,\ldots,i_r$ with $V_{i_k a_k}\ne0$ and $V_{i_k a_j}=0$ for $j>k$. On each closed irreducible subvariety $X$ of $\mathcal X$, projection forgetting $A$ is finite and birational onto its image.
\par\nopagebreak
In particular, suppose $J$ consists of $M>0$ nonminimal labels and all coordinates outside $J$ are fixed. If $A\subset J$ satisfies the row condition, the conditional degree is at most $M-r$. Equality implies that every moving spectral coordinate is a constant multiple of a single retained coordinate. In this case the conditional degree is at most $\lfloor M/2\rfloor$. If $M\ge2$, the $J$-coordinates are pairwise algebraically independent over the fixed field and $r>0$, the bound improves to $M-r-1$.
\end{theorem}
\end{samepage}
\begin{proof}
To see finiteness, put $X$ in the product of the retained torus and $r$ projective lines and take its closure. At any point of the closure, take a sequence in $X$ tending to it. The first missing coordinate tending to zero or infinity would be a unique extreme on its assigned row. All earlier labels are bounded away from zero and infinity, and the later ones are invisible. This is impossible by Lemma~\ref{lem:minimal-column}. More explicitly, the level calculation applies to this sequence of complex solutions, so a unique local extreme gives $N|V_{i_k a_k}|^2=|\operatorname{supp}v_{a_k}|$, contradicting the estimate from the original flat unitary. Thus the projection is proper and affine, hence finite \cite{stacks}.

For birationality repeat the proof of Proposition~\ref{prop:birationaldelete} on a component of the off-diagonal pair locus dominating both factors. Take the first changed coordinate $a_k$ and the row $i_k$. On this row no other changed label occurs. The same differential argument in this single row forces the ratio of the $2$ values to be constant. Indeed all $c_{i_k j}=1$ would force the same impossible equality as above. Dominance then gives $(U_z)_{i_k j}/z_{a_k}=(P_{a_k})_{i_k j}$ on its spectral support and hence $c_{i_k j}=1$, again impossible.

For the dimension claim use the algebraic locus of the vector over the algebraic closure of the field fixing the outside coordinates. It remains irreducible on extension to $\mathbb C$, since the field is algebraically closed. The chosen point is unitary. If the degree is $M-r$, the image is the entire retained torus. A finite birational map onto this normal torus is an isomorphism \cite{stacks}. Thus all spectral coordinates and all physical entries are units in a Laurent polynomial ring, hence Laurent monomials up to constants. Group the spectral terms with each exponent. Linear independence of the columns $P_b$ implies each group has a nonzero entry somewhere. A group consisting only of a single nonminimal label is impossible, since that term is the whole entry on its support and would have modulus $1/\sqrt N$ there at the original unitary point. Every retained variable therefore needs at least $2$ labels. If a nonconstant exponent other than a retained variable occurred, take the earliest missing coordinate $a_k$ in this exponent group. In row $i_k$ it is the only member of the group. The corresponding coefficient is an entire physical entry wherever nonzero in that row. This gives $N|V_{i_k a_k}|^2=|\operatorname{supp}v_{a_k}|$, impossible. Thus every moving label is a constant multiple of a retained variable. Pairwise independence excludes equality when $r>0$, since each missing coordinate would be either constant or proportional to a retained variable.
\end{proof}

\subsection*{A reduction to varieties of logarithmic general type}

A second way of measuring a family is by the dimension left after all its continuous monomial symmetries are removed. This gives a uniform class in which the conditional half bound holds, regardless of the number of labels.

Use the field of definition enlarged by all the fixed coordinates, algebraically closed in $\mathbb C$ and stable under conjugation. Let $X$ be the irreducible algebraic locus of the $M$ remaining phases in the complex torus, so that $d=\dim X$ is their conditional degree. We take the locus at a unitary point. In particular, every relation over the indicated field that holds on the locus can be evaluated at the original vector. Consider all lists of nonzero scalars $(u_a)$ for which $(z_a)\to(u_az_a)$ maps $X$ onto itself. The component containing the identity is a complex torus. Write $h$ for its dimension. For example, if common scalar multiplication preserves $X$, it accounts for one such dimension. The difference $d-h$ can be read as a familiar invariant in algebraic geometry, the logarithmic Kodaira dimension $\bar\kappa(X)$. Vojta's stabilizer formula \cite{vojta} gives
$$\bar\kappa(X)=d-h .$$
Here the ambient torus is $(\mathbb C^\times)^M$ and the deleted divisor is zero.

\begin{samepage}
\begin{theorem}\label{thm:loggeneral}
Suppose that at order $N$ the conditional half bound is known for all sets of fewer than $L$ nonminimal labels, where $L\ge3$. For an arbitrary set of $M$ nonminimal labels, either $d\le M/2$ or
$$\bar\kappa(X)\ge d-\frac M2+\frac{L-2}{2} .$$
In particular the half bound holds in all orders for $\bar\kappa(X)\le5$. At nonsquare orders it holds for $\bar\kappa(X)\le6$, by taking $L=15$ from Theorem~\ref{nonsquare14} and using integrality.
\end{theorem}
\end{samepage}
\begin{proof}
Write the connected stabilizer as an algebraic torus. Group the $M$ labels by their characters on this torus. Include the fixed contribution in the block of trivial character. If $h=0$, then $\bar\kappa(X)=d$ and any violation requires $M\ge L$, which suffices. Suppose $h>0$.

On multiplying the vector by an element of the stabilizer, every cell of $U$ and its reciprocal are Laurent polynomials in the torus parameters by the reciprocal identities. Units of a Laurent polynomial ring are monomials times constants. Hence in each cell exactly one character block contributes a nonzero term. This assertion holds at the original vector, and the contributing block has entry modulus $1/\sqrt N$. Each nontrivial character block contains at least $2$ labels. Indeed a singleton block would force its projection to have entry modulus $1/\sqrt N$ on its entire support, contradicting nonminimality.

For a block $B$, let $d_B$ be the degree of its variable labels over the field fixing only the original exterior. We claim that the conditional bounds can be applied with this same degree while the other blocks are frozen. To justify the claim, transfer the vector of $B$ to an independent copy over the enlarged field fixing the remaining blocks. More explicitly, choose $d_B$ independent coordinates of $B$. The unitary locus of their block, with the same zero entries and the same entry moduli as at the original point, is semialgebraic over the real part of the field of definition. Its projection to these $d_B$ circle factors contains an open set. Otherwise a polynomial over that field, nonzero on the torus, would vanish there by semialgebraic cell decomposition and quantifier elimination, contrary to independence. Choose a point of this open set algebraically independent over the countable field also containing the frozen blocks, and lift it in the block locus. The disjoint cell sets preserve flatness. Thus if $|B|<L$, we have $d_B\le |B|/2$. This argument allows a new vector for each block and does not presume independence of the original blocks.

Since $d\le\sum_B d_B$, a violation needs a block of size at least $L$. The nontrivial characters span a lattice of rank $h$ because the action is faithful. There are therefore at least $h$ nontrivial blocks. If the large block is nontrivial, $M\ge L+2(h-1)$. If it has trivial character, $M\ge L+2h$. Both give $d-h\ge d-M/2+(L-2)/2$, as claimed. Take $L=13$ by Theorem~\ref{elevenall}.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:loggeneral}
If the conditional half bound fails at a given order, take a witness of least size over all vectors for the fixed eigenbasis. Its connected stabilizer is either trivial or the scalar torus acting on all the moving labels. After quotienting by this stabilizer the locus is of logarithmic general type.
\end{corollary}
\end{samepage}
\begin{proof}
The same block argument precludes a proper block of excessive degree by minimality over all vectors. A nontrivial connected stabilizer must therefore act by just one nontrivial character on all the labels. Its image is the common scalar torus. The quotient has finite stabilizer and is of logarithmic general type by \cite{vojta}.
\end{proof}

\subsection*{The dimension problem}

For fixed $V$, the normalized flat matrices diagonal in $V$ constitute a compact semialgebraic subset of the spectral torus. The maximal $C^1$ dimension for this $V$ is its real semialgebraic dimension, by cell decomposition. Equivalently, for some choice of $k$ spectral coordinates the projection must contain a relatively open box of arcs, and this condition suffices for dimension at least $k$. Each arc can be specified by a strict distance inequality on a unit circle. Quantifying also over unitary $V$ gives a first-order decision problem over the reals for each $N,k$ by real quantifier elimination \cite{coste}. This does not give a formula uniform in $N$.

For circulant matrices, flatness is a Fourier biunimodularity problem, in the terminology of F\"uhr and Rzeszotnik \cite{fr}. In prime order Haagerup \cite{haag} gives finiteness up to scalars, whereas at order $m^2$ the construction of Bj\"orck and Saffari \cite{bs} gives a torus of dimension $m$. Theorem~\ref{thm:smooth-dense} applies without imposing a Fourier form on the eigenbasis. Requiring all matrices to commute with one prescribed Fourier matrix, as in \cite{eigen}, need not impose pairwise commutation within its multiple eigenspaces. The $2$ dimension questions are distinct.

The exact maxima obtained here and from the scalar circle are
$$\begin{array}{c|rrrrrrr}
N&1&2&3&4&8&9&16\\
\hline d(N)&1&1&1&3&4&6&10.
\end{array}$$
Corollary~\ref{cor:through} and Theorem~\ref{nonsquare14} give the affine upper bound through order $14$. At order $15$ we are left with $d(15)\le8$ and the question of excluding dimension $8$. The next paper treats order $25$. For order $36$ Corollary~\ref{cor:36} gives $21\le d(36)\le27$. The third paper improves the upper bound to $23$. At any square, a strict improvement on the affine construction would propagate to infinitely many squares by Theorem~\ref{thm:blocklift}.

A sufficient route to the affine bound in all orders is to improve Lemma~\ref{lem:paired} to a conditional deficit of $\lceil M/2\rceil$ for every residual set. Theorem~\ref{elevenall} proves this through $12$ labels in every order. A smallest failure has odd size, since fixing any one label in a violating set of even size leaves another violation. Thus the first unresolved size in general is $13$. Theorem~\ref{sevenclosed} reduces Corollary~\ref{cor:thirteenresidue} to minimum row sizes $6$, $9$ or $10$. At $6$ the order must be square by Theorem~\ref{sixsquare}. Theorem~\ref{nineclosed} excludes $9$. At $10$ Theorems~\ref{thm:tenproper} and~\ref{tenstrip} force a unique omitted triple on a common support and $N=4m^2\ge100$. Theorem~\ref{nonsquare14} moves the first possible failure in nonsquare order to $15$. For arbitrary sizes Theorem~\ref{thm:twogeneral} excludes $2$ omissions per row when no proper support is repeated. The companion paper on high dimensions proves the half bound through $14$ labels at order $25$. Lemma~\ref{lem:strictintegral} forces integral weights on such a witness, and Theorem~\ref{thm:loggeneral} requires logarithmic Kodaira dimension at least $6$. Proposition~\ref{prop:commonconditional} gives the full bound for common supports, and Theorem~\ref{thm:asymptotic} gives a uniform estimate with unequal supports. The linear loss of Theorem~\ref{thm:traceweighted} still falls short of the required coefficient $1/2$. At nonsquare orders the question of attaining the upper bound is separate.

\section{Computational checks}

The programs and reference outputs are available on the authors' GitHub pages and on Zenodo. From \texttt{code2-5-6} run \texttt{python3 check.py} with Python 3.10 or later, assertions enabled and a C++17 compiler. The optional \texttt{-{}-parallel} flag uses OpenMP. The program compiles the CPU programs in a temporary directory, reruns the CPU calculations and compares their outputs with the supplied reference files, including the archived CUDA counts. The file \texttt{checks.txt} records a serial run. The file \texttt{README.md} gives separate CUDA instructions.

For Sections 1 and~\ref{sec:smooth}, \texttt{smooth.py} checks the signed construction at $N=m^2$, $2\le m\le8$, by counting roots of unity. It also checks the integer estimates for the cuts and deficits in a finite range of orders. The script \texttt{lift.py} tests the block construction in $8$ orders.

For Proposition~\ref{prop:jets}, the archived run of \texttt{jet\_scan.cu} tested $2739025$ choices on an NVIDIA GeForce RTX 3050 6GB Laptop GPU by modular elimination. Deleting the last row and column preserves rank since both row and column sums vanish. The independent \texttt{jet\_verify.cpp} forms the coefficients by traces of signed projectors and reduces the full matrix on the CPU. The logs \texttt{jet\_cuda.txt} and \texttt{jet\_cpu.txt} agree in every bin. The test excludes dimension $11$ at a single real point in the specified bases.

For Proposition~\ref{prop:cycle}, \texttt{cycles25.cu} uses disjoint sets of displacement variables on the same GPU. The CPU check \texttt{cycles\_verify.cpp} reconstructs pairs of opposite frequencies and uses binary elimination. A system of equalities and zeros has the same nullity over any field. The $16$ histogram bins and first indices agree in \texttt{cycles\_cpu.txt} and \texttt{cycles\_cuda.txt}.

For Theorem~\ref{thm:traceweighted}, \texttt{weighted.py} checks the $3$ integral estimates and the resulting constants. The independent comparisons in \texttt{prefix\_bound.py}, \texttt{leverage.py} and \texttt{price.py} use rational arithmetic. The last uses $4096$ intervals and integer square roots.

For Proposition~\ref{prop:36blocks}, \texttt{cycle\_blocks.cu} and \texttt{blocks\_check.cpp} reproduce the histogram on the GPU and CPU. The executable for the latter also records each exceptional index. The graph and physical calculations use \texttt{blocks\_quadratic.py} and \texttt{physical\_check.cpp}, respectively. All outputs agree on the ranks and resulting bounds. The serial and parallel modes perform the same verification.

The $2$ searches preceding Proposition~\ref{prop:36blocks} illustrate the local tests. The enumeration and rank computations in that proposition are part of its proof. None of these searches enters the unrestricted dimension bounds.

\medskip
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{document}